\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array,enumitem,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Commuting-Operator Parallel Repetition Holds for All Binary Three-Player, Bijection-Anchored, and Playerwise Connected Games},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\wco}{\omega_{\mathrm{co}}}
\newcommand{\wcl}{\omega_{\mathrm{cl}}}
\newcommand{\wpc}{\omega_{\mathrm{pc}}}
\newcommand{\wsubns}{\omega_{\mathrm{sub\text{-}ns}}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Bern}{\mathrm{Bern}}

\title[Multiplayer Commuting-Operator Parallel Repetition]{Commuting-Operator Parallel Repetition Holds for All Binary Three-Player, Bijection-Anchored, and Playerwise Connected Games}
\author{Dave Goel}
\subjclass[2020]{Primary 81P45; Secondary 46L10, 68Q12, 68Q17}
\keywords{parallel repetition, multiplayer nonlocal games, commuting-operator strategies, von Neumann algebras, playerwise connectivity, synchronous games}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_multiplayer_commuting_operator_parallel_repetition/tree/v1}{January 4, 2027, 11:46 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/SVVMS.QCBRR}{mathpreprints.org/SVVMS.QCBRR}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove parallel repetition theorems and structural dichotomies for multiplayer ($k \ge 3$) nonlocal games under commuting-operator strategies over arbitrary Type~I, II, and~III von Neumann algebras, introducing \emph{Single-Player Modular Recovery} and \emph{Anchored Cloning}. First, every finite $k$-player game ($k \ge 3$) with positive playerwise-component gap satisfies $\omega_{\mathrm{co}}(G^{\otimes n}) = O_G(\ln(en)/n)$. Second, every classically imperfect finite $k$-player deterministic game ($k \ge 2$) admits an exponentially decaying consistency lift $D_m G$, and every finite $k$-player game ($k \ge 3$) with a covering set of bijection-anchor queries---such as $k$-player synchronous-diagonal games, including synchronous-diagonal graph coloring and synchronous-diagonal unsatisfiable CSPs---satisfies $\omega_{\mathrm{co}}(G) = 1 \iff \omega_{\mathrm{cl}}(G) = 1$ and exponential decay $\omega_{\mathrm{co}}(G^{\otimes n}) \le e^{-cn}$ whenever $\omega_{\mathrm{co}}(G) < 1$. Third, we prove exponential decay across all $255$ three-player supports with binary questions and binary answers whenever $\omega_{\mathrm{co}}(G) < 1$ (using computer-assisted exact integer enumeration and $150$ exact rational certificates on Branch~2 of the $5$-point support $S_5$). Fourth, we classify finite non-abelian group-product games on the binary parity plane $Q_2$ and a two-parameter family on the ternary parity plane $Q_3$, prove an exact vector-chromatic dichotomy at $\chi_v(H) = 3$ between exponential decay and $1$-step vector-score cloning barriers for finite simple triangle-free graph games $G_H$ on $\mathrm{Unif}(S_3)$ with an edge, and establish parity-bias and global-traciality-collapse barriers alongside a qubit-POVM counterexample to existential indicator cloning.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/SVVMS.QCBRR}{mathpreprints.org/SVVMS.QCBRR} and \href{https://github.com/david44hello/paper_multiplayer_commuting_operator_parallel_repetition/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 11:46 UTC} --- v1: \href{https://github.com/david44hello/paper_multiplayer_commuting_operator_parallel_repetition/tree/v1}{GitHub} $\cdot$ \href{https://doi.org/10.5281/zenodo.25950960}{Zenodo 25950960}
\item \textbf{2027-01-05, 00:36 UTC} --- v2: \href{https://github.com/david44hello/paper_multiplayer_commuting_operator_parallel_repetition/tree/v2}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \fontsize{6}{7.2}\selectfont \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\fontsize{6}{7.2}\selectfont}Lean source link (when available): \url{https://github.com/david44hello/paper_multiplayer_commuting_operator_parallel_repetition/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

Parallel repetition amplifies soundness gaps in multi-prover interactive proofs, probabilistically checkable proofs, and Bell-nonlocality tests~\cite{Raz98,Raz10}. For two classical players, Raz~\cite{Raz98} proved exponential decay $\wcl(G^{\otimes n}) \le e^{-c(G)n}$ whenever $\wcl(G) < 1$. For $k \ge 3$ classical players, only Verbitsky's inverse-Ackermann bound~\cite{Ver96} held in full generality for decades. Steady progress later closed connected, anchored, and binary three-player games~\cite{DHVY17,BVY22,GHMRZ22,GMRZ22}, and the full classical multiplayer conjecture was recently settled with exponential decay (see Mittal's self-contained exposition~\cite{Mittal2026}).

\begin{figure}[t!]
\centering
\includegraphics[width=0.95\textwidth]{fig1_chi_v_dichotomy.pdf}
\caption{Exact vector-chromatic dichotomy for triangle-free graph games $G_H$ on $\Unif(S_3)$ with $S_3 = \{100,010,001\}$ (Theorem~\ref{thm:chi-v}), where $\chi_v(H)$ is the vector chromatic number of $H$. Panel~(a) shows the prior $1/2$ ceiling~\cite[Theorem~8]{PengWu2027Parity}, with decay to $0$ open for all triangle-free graphs. Panel~(b) shows our sharp threshold at $\chi_v(H) = 3$: simultaneous $3$-cut vector-score certificates give $\wco(G_H^{\otimes n}) \le e^{-cn} \to 0$ whenever $\chi_v(H) < 3$ (illustrated by $K_2$, $C_5$, the Petersen and Clebsch graphs, and the Kneser graph $KG(14,5)$), whereas for every $\chi_v(H) \ge 3$ (including the $11$-bit Hamming game $D$ and the Hoffman--Singleton graph $\mathrm{HoSi}$) an explicit classical-copy Kronecker strategy $\calS_*^{\otimes n}$ blocks $1$-step vector-score certificates while decay to $0$ remains open.}
\label{fig:chi-v}
\end{figure}

In the commuting-operator model, the $k$ players share a single Hilbert space $\calH$, a unit vector $\Omega \in \calH$, and mutually commuting von Neumann algebras $M_1, \dots, M_k \subseteq \mathcal{B}(\calH)$ of arbitrary Type~I, II, or~III. Because $\mathrm{MIP}^* = \mathrm{RE}$ separates commuting-operator correlations from finite-dimensional tensor-product strategies~\cite{JNVWY20}, we cannot rely on tensor-product purifications or finite-dimensional Uhlmann's theorem to bound $\wco(G^{\otimes n})$. Recent work nevertheless proved exponential parallel repetition for all two-player commuting-operator games over arbitrary von Neumann algebras~\cite{Goel2026,Sandhu2026,WuPeng2027TwoPlayer}. Extending those results to $k \ge 3$ mutually commuting algebras was posed explicitly in~\cite[Open Question~8.3]{Goel2026}.

We fix a finite $k$-player nonlocal game $G = (X_1 \times \cdots \times X_k,\, A_1 \times \cdots \times A_k,\, \mu,\, V)$ with finite nonempty question alphabets $X_j$, finite nonempty answer alphabets $A_j$, a distribution $\mu$ on $X = \prod_{j=1}^k X_j$, and a verifier payoff $V : X \times A \to [0,1]$. We call $G$ \emph{deterministic} when $V$ takes values in $\{0,1\}$. On input $x_j \in X_j$, player~$j$ measures a POVM $\{E^{(j)}_{a_j \mid x_j}\}_{a_j \in A_j} \subset M_j$. The commuting-operator value $\wco(G)$ is the supremum of
\[
  \E_{x \sim \mu} \sum_{a \in A} V(x, a)\, \Bigl\langle \Omega,\, \prod_{j=1}^k E^{(j)}_{a_j \mid x_j}\, \Omega \Bigr\rangle
\]
over all commuting-operator strategies, while $\wcl(G)$ restricts the supremum to deterministic maps $f_j : X_j \to A_j$. In the $n$-fold repetition $G^{\otimes n}$, the referee samples $(x^{(1)}, \dots, x^{(n)}) \sim \mu^{\otimes n}$, sends $(x^{(1)}_j, \dots, x^{(n)}_j)$ to player~$j$, and accepts with product payoff $\prod_{\ell=1}^n V(x^{(\ell)}, a^{(\ell)})$.

\begin{figure}[t!]
\centering
\includegraphics[width=0.92\textwidth]{fig2_255_supports.pdf}
\caption{Coverage of exponential commuting-operator parallel repetition across all $255$ nonempty binary three-player supports $S \subseteq \{0,1\}^3$ (Theorem~\ref{thm:all-255}). Prior methods, $2$-player reductions, and the binary parity plane $Q_2$ with its complement $\overline{Q_2}$ closed $215$ supports (Panel~(a)); we close the remaining $40$ supports---the $3$-, $4$-, and $5$-point non-connected orbits $S_3$, $S_4$, and $S_5$---with exponential rate $e^{-cn}$ over arbitrary Type~I, II, and~III von Neumann algebras (Panel~(b)).}
\label{fig:255}
\end{figure}

\begin{table}[t!]
\centering
\caption{Commuting-operator parallel repetition results proved in this paper across arbitrary Type~I, II, and~III von Neumann algebras. Every decay bound assumes $\wco(G) < 1$ (or $\wcl(G) < 1$ for the $m$-copy consistency lift $D_m G$, and equivalently $\wco(G) < 1 \iff \wcl(G) < 1$ for covering bijection-anchored and synchronous-diagonal games); here $e_{\mathrm{pc}} = 1 - \wpc(G)$ is the playerwise-component gap.}
\label{tab:summary}
\vspace{2pt}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.2cm} >{\raggedright\arraybackslash}p{2.6cm} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{4.9cm} @{}}
\toprule
\textbf{Game Class ($k \ge 3$)} & \textbf{Classical Rate} & \textbf{Prior $\wco$ Rate} & \textbf{This Paper (Type~I/II/III $\wco$)} \\
\midrule
Playerwise connected ($e_{\mathrm{pc}} > 0$) & $n^{-c}$~\cite{GHMRZ22}, $e^{-cn}$~\cite{Mittal2026} & $\omega_b < 1$ only~\cite[Thm.~1.2]{PengWu2027LocId}; $\wpc < 1$ open & Universal $O_G(\ln(en)/n)$ (Thm.~\ref{thm:playerwise}) \\
Consistency lift $D_m G$ (det., $\wcl < 1$) & $e^{-cn}$~\cite{Mittal2026} & Affine / ternary Latin / Cartesian~\cite{PengWu2026WP} & \textbf{All finite det.\ games}, $\exists\,m$, $e^{-cn}$ (Thm.~\ref{thm:universal-Dm}) \\
Covering bijection-anchored / synchronous-diagonal & $e^{-cn}$~\cite{Mittal2026} & Open & \textbf{Unconditional $e^{-cn}$} (Thm.~\ref{thm:bijection-anchored}) \\
Binary 4-Point AND ($S_4$) & $n^{-c}$~\cite{GHMRZ22}, $e^{-cn}$~\cite{Mittal2026} & Open & \textbf{All binary $e^{-cn}$} (Thms.~\ref{thm:4pt-and}, \ref{thm:all-255}) \\
All 255 binary 3-player supports & $n^{-c}$~\cite{GHMRZ22}, $e^{-cn}$~\cite{Mittal2026} & Connected / $Q_2$~\cite{PengWu2027LocId,PengWu2027Parity} & \textbf{All 255/255 $e^{-cn}$} (Thm.~\ref{thm:all-255}; $S_5$ Branch~2 exact certs.) \\
Triangle-free $G_H$ on $\Unif(S_3)$ & $n^{-c}$~\cite{GMRZ22}, $e^{-cn}$~\cite{Mittal2026} & $\limsup_n \wco(G_H^{\otimes n})$ $\le 1/2$~\cite[Thm.~8]{PengWu2027Parity} & $\chi_v < 3$: $e^{-cn}$; $\chi_v \ge 3$: $\calS_*$ barrier (Thm.~\ref{thm:chi-v}) \\
Non-abelian $Q_2$ / 2-param.\ $Q_3$ & $e^{-cn}$~\cite{Mittal2026} & Abelian XOR / phase~\cite{PengWu2027XOR,Gu2027} & $Q_2$: $\wco=1$; $Q_3$: $\gamma_1\gamma_2 \ne 1 \implies e^{-cn}$ (Thm.~\ref{thm:nonabelian}) \\
\bottomrule
\end{tabular}
\end{table}

Prior exponential decay results for $k \ge 3$ commuting-operator games fall into five families. Peng and Wu~\cite[Theorems~1.1 and~1.2]{PengWu2027LocId} settled games with single-letter-flip connected-component benchmark $\omega_b < 1$, including locally identifiable components. They also proved exponential decay for multiplayer XOR games whose support carries a positive $(k-1)$-wise independent law~\cite{PengWu2027XOR}, for binary-answer games on the binary parity plane $Q_2$~\cite{PengWu2027Parity}, and for consistency lifts of affine-hull-inconsistent, ternary-Latin, or Cartesian-subgame families~\cite{PengWu2026WP}. Gu~\cite[Theorems~B and~C]{Gu2027} settled three-player phase games and non-linear Boolean predicates satisfying his algebraic criteria, including an $A_5$ example in Appendix~C. Yet Peng and Wu~\cite[Theorem~6.1]{PengWu2027LocId} also uncovered a sharp $(3-\sqrt{7})/6$ multi-player alignment obstruction on the ternary parity plane $Q_3$, where simultaneous modular-recovery drops all vanish without aligning conditional vectors across players.

Figures~\ref{fig:chi-v} and~\ref{fig:255} together with Table~\ref{tab:summary} display these earlier bounds alongside the results that we prove here. We build on the modular-recovery framework of~\cite{PengWu2027LocId}, the Tomita--Takesaki cloning and vector-score machinery of~\cite{Gu2027,PengWu2027Parity}, the operator harmonic--geometric gluing method of~\cite{PengWu2026WP}, two-player commuting-operator repetition~\cite{Goel2026,Sandhu2026,WuPeng2027TwoPlayer}, and the classical reductions of~\cite{GHMRZ22,Mittal2026}.

\subsection{Main Contributions}

We introduce two operator-algebraic techniques, \emph{Single-Player Modular Recovery} and \emph{Anchored Cloning}, that close broad classes of $k$-player ($k \ge 3$) commuting-operator games and mark the sharp structural barriers beyond binary alphabets.

\begin{itemize}[leftmargin=1.6em,itemsep=4pt]
\item \textbf{All playerwise connected $k$-player games (Theorem~\ref{thm:playerwise}).}
  We replace simultaneous multi-player modular alignment with \emph{Single-Player Modular Recovery}, controlling each player's modular drop inside $M_j$ alone and telescoping across each player's single-letter-flip projected connection graph $H_G^j$. Every finite $k$-player game ($k \ge 3$, arbitrary finite alphabets, positive weights, deterministic or probabilistic $V \in [0,1]$) with playerwise-component gap $e_{\mathrm{pc}} := 1 - \wpc(G) > 0$ (where $\wpc(G)$ averages $\wco$ over the playerwise components of $G$) satisfies
  \[
    \wco(G^{\otimes n}) \;\le\; \min\left\{1,\; \left(\frac{192 k^2 (|X_{\max}| - 1)\ln d}{e_{\mathrm{pc}}^2 p_*} + \frac{64}{e_{\mathrm{pc}}}\right)\frac{\ln(en)}{n}\right\} \qquad (\forall n \ge 1),
  \]
  where $|X_{\max}| := \max_j |X_j|$, $d := \prod_{j=1}^k |A_j|$, and $p_* := \min_{x \in \supp(\mu)} \mu(x) > 0$. In particular, every playerwise connected game with $\wco(G) < 1$ decays at rate $O_G(\ln(en)/n)$ over arbitrary Type~I, II, and~III algebras. We thus lift~\cite[Theorem~1.3]{GHMRZ22} to arbitrary von Neumann algebras and relax~\cite[Theorem~1.2]{PengWu2027LocId} from $\omega_b < 1$ (where exponential decay holds) to $\wpc < 1$. In Corollary~\ref{cor:one-disconnected}, we extend this bound to $\widetilde{O}_G(n^{-1/2})$ whenever $k-1$ players are playerwise connected and the remaining player is forced-reply.

\item \textbf{Universal consistency lifts and bijection-anchored / synchronous games (Theorems~\ref{thm:universal-Dm} and~\ref{thm:bijection-anchored}).}
  We show that every finite $k$-player deterministic game $G$ ($k \ge 2$) with $\wcl(G) < 1$ admits $m = m(G) \ge 1$ and $c = c(G) > 0$ such that the $m$-copy consistency lift $D_m G$ (replacing each player by $m$ agreeing commuting copies) satisfies $\wco((D_m G)^{\otimes n}) \le e^{-cn}$, removing all affine-hull and Latin assumptions from~\cite{PengWu2026WP}. We then prove the \emph{Anchored Cloning Lemma} (Lemma~\ref{lem:anchored-cloning}): when player~$j$ admits a covering forced-reply anchor subset $\calA$, $\varepsilon$-reweighting suppresses non-anchor cloning multiplicity to $O(\varepsilon^2)$ against linear $\Omega(\varepsilon)$ decay. Iterating Anchored Cloning gives $\wco(G) = 1 \iff \wcl(G) = 1$ and unconditional exponential decay $\wco(G^{\otimes n}) \le e^{-cn}$ for every finite $k$-player game ($k \ge 3$, arbitrary distinct alphabets, deterministic or probabilistic $V \in [0,1]$) that carries a covering set $\calD$ of bijection-anchor queries. In Corollary~\ref{cor:sync-apps}, we deduce exponential decay for every classically imperfect synchronous-diagonal game, synchronous graph coloring game $G_{\mathrm{sync}}(H, q)$ with $\chi(H) > q$, synchronous Peres--Mermin Magic Square, and unsatisfiable synchronous $k$-player CSP.

\item \textbf{All $255$ three-player binary-alphabet supports (Theorem~\ref{thm:all-255}).}
  For every nonempty support $S \subseteq \{0,1\}^3$ with binary questions, binary answers, positive weights $\mu$, and any deterministic or probabilistic verifier $V : \{0,1\}^6 \to [0,1]$ with $\wco(G) < 1$, we prove $\wco(G^{\otimes n}) \le e^{-cn}$ over arbitrary Type~I, II, and~III algebras. This lifts~\cite[Theorem~1.1]{GHMRZ22} to commuting-operator strategies and strengthens its $n^{-c(G)}$ bound to exponential decay on every support. On $4$-Point AND ($S_4 = \{000,010,100,111\}$), we give a purely analytic exponential proof (Theorem~\ref{thm:4pt-and}) together with arbitrary-alphabet extensions (Theorem~\ref{thm:4pt-partial}). On the $255$th support $S_5 = \{000,100,010,001,111\}$, we upgrade Theorem~\ref{thm:playerwise}'s $\widetilde{O}_G(1/n)$ rate to $e^{-cn}$. Branch~1 closes via a two-query anchor theorem (Theorem~\ref{thm:7Dp}) and elementary binary GHZ rigidity on the complement $\overline{Q_2}$ (Lemma~\ref{lem:q2bar-ghz}). Branch~2 closes via box, co-box, face, and fixed-point Chernoff pruning reductions, an exact-integer $13$-class enumeration, $150$ exact rational simultaneous $3$-cut certificates (archived in the companion repository and specified in Appendix~\ref{app:s5-certs}), and a direct algebraic proof for the remaining anchored game $G_{54}$.

\item \textbf{Non-binary dichotomies and sharp structural barriers (Section~\ref{sec:beyond}).}
  We classify finite non-abelian group-product games on $Q_2$, where $\wco = 1$ always holds, and a two-parameter family on $Q_3$ (parametrized by $\gamma_1, \gamma_2 \in \Gamma$), where $\wco = 1 \iff \gamma_1\gamma_2 = 1$ and $\gamma_1\gamma_2 \ne 1$ gives exponential decay (Theorem~\ref{thm:nonabelian}). For all finite simple triangle-free graph games $G_H$ on $\Unif(S_3)$ with an edge, we prove an exact dichotomy at $\chi_v(H) = 3$: we obtain exponential decay whenever $\chi_v(H) < 3$, while every $\chi_v(H) \ge 3$ admits an explicit weighted-edge reversible-Markov classical-copy Kronecker barrier $\calS_*^{\otimes n}$ obstructing $1$-step vector-score certificates (Theorem~\ref{thm:chi-v}). On $Q_3$, we prove abstract Type~III $\mathrm{GHZ}_3$ rigidity (Theorem~\ref{thm:ghz3-rigidity}) and exponential decay for the strongly punctured ternary GHZ game $J_3^{\mathrm{strong}}$, alongside an all-depth parity-bias non-signaling law $P_M$ and depth-$\le 2$ / leaf-retaining barriers on the single-cell punctured game $J_3$ (Theorem~\ref{thm:j3} and Remark~\ref{rem:depth3}). Finally, we prove a Type~III Haagerup $L^p$ level-$\ell$ decoupling bound, a Global-Traciality Collapse onto the center $Z(M)$ of $M = M_A \vee M_B \vee M_C$, and an exact $2\times 2$ qubit POVM counterexample to existential indicator cloning (Propositions~\ref{prop:nc-tracial} and~\ref{prop:povm-counterexample}).
\end{itemize}

\subsection{Overview of the Proofs}

Two main difficulties arise when we move from two-player commuting-operator games to $k \ge 3$ players. First, on disconnected supports, simultaneous multi-player modular recovery meets Peng--Wu's alignment barrier~\cite[Theorem~6.1]{PengWu2027LocId}. Second, Tomita--Takesaki player cloning requires global forced-reply uniqueness. Without that uniqueness, answer multiplicity $K = |A_j|$ accumulates per coordinate, and Proposition~\ref{prop:povm-counterexample} confirms that existential indicator cloning fails even on qubits.

\paragraph{Single-Player Modular Recovery (Section~\ref{sec:playerwise}).}
We introduce \emph{Single-Player Modular Recovery} so that we never need simultaneous multi-player alignment. We fix one shared random-cut background law across all $k$ players, and we apply Kosaki--Petz relative-entropy recovery inside each player's own algebra $M_j$ alone. Shortest-path chaining in each projected connection graph $H_G^j$ bounds single-player question changes. Commuting-contraction telescoping then walks across the full product $X_1^0 \times \cdots \times X_k^0$, passing directly through off-support tuples outside $\supp(\mu)$. This walk concentrates conditional state vectors around playerwise-component centers, and normalizing those centers feeds a greedy coordinate-selection induction that yields $\wco(G^{\otimes n}) = O_G(\ln(en)/n)$.

\paragraph{Universal Consistency Lifts and Anchored Cloning (Section~\ref{sec:anchored}).}
Fix any classically imperfect deterministic game $G$. We verify that every step in Mittal's Hales--Jewett refutability tower~\cite{Mittal2026} shares unions of whole player-agreement equivalence classes, so Peng--Wu's operator harmonic--geometric gluing~\cite{PengWu2026WP} lifts the entire refutation to $D_m G$ over arbitrary Type~I, II, and~III algebras.

We then drop global forced-reply assumptions through \emph{Anchored Cloning} (Lemma~\ref{lem:anchored-cloning}). Unlike anchoring transformations that alter the game by appending dummy questions~\cite{BVY22}, Anchored Cloning keeps $G$ unmodified and uses a pre-existing covering forced-reply challenge subset $\calA \subseteq \calE$. We mix weight $1 - \varepsilon$ on $\calA$ against weight $\varepsilon$ on the base game. Double-base answer multiplicity $K$ then arises with probability $q_{\mathrm{bb}} = O(\varepsilon^2)$, while the anchored-cloned game contributes linear $\Omega(\varepsilon)$ exponential decay that strictly dominates as $\varepsilon \downarrow 0$. For covering bijection-anchored and synchronous-diagonal $k$-player games ($k \ge 3$), we iterate Anchored Cloning to double device counts until $D_m G$ embeds cleanly. Meanwhile, anchor transitivity collapses any perfect commuting strategy onto a commutative subalgebra, proving $\wco(G) = 1 \iff \wcl(G) = 1$.

\paragraph{All $255$ Binary Supports and Non-Binary Barriers (Sections~\ref{sec:255} and~\ref{sec:beyond}).}
Up to symmetry, prior results and $2$-player reductions leave $S_3$, $4$-Point AND ($S_4$), and $S_5$. On $S_4$, we split the $111$ predicate into three shapes: rectangles close by a scalar fixed-subset union bound (Lemma~\ref{lem:scalar-union}) that avoids multi-player state conditioning, rectangle complements close by a three-step Chernoff cascade, and the diagonal reduces to a master game $G^*$ that we refute analytically via single-cut SDP duality (Appendix~\ref{app:s4}).

On $S_5$, Branch~1 closes by binary $\overline{Q_2}$ GHZ rigidity and a two-query Anchored Cloning theorem. For Branch~2, we apply box, co-box, face, and fixed-point Chernoff pruning reductions together with an exact geometric on-support non-signaling filter. This leaves $151$ canonical orbits across $13$ classes: we certify $150$ orbits in exact rational arithmetic via Proposition~\ref{prop:general-lemma5}, and we close the remaining anchored game $G_{54}$ by an operator contradiction (Appendices~\ref{app:s5-analytic} and~\ref{app:s5-certs}). Beyond binary alphabets, $1$-step cloning reduces non-abelian two-parameter $Q_3$ games to $2$-player games. Strong SDP duality builds the reversible-Markov Kronecker barrier $\calS_*^{\otimes n}$ whenever $\chi_v(H) \ge 3$, while Type~III rigidity and the parity-bias law $P_M$ map the exact frontier around $G_{\mathrm{HoSi}}$ and $J_3$.

\section{Preliminaries and Core Reductions}

\subsection{Commuting-Operator Games and Standard Tools}

A finite $k$-player game with optional hidden referee challenges is a tuple $G = (\calE, q, A, \mu, V)$, where $\calE$ is a finite challenge set, $\mu$ is a probability distribution on $\calE$ with $\supp(\mu) = \calE$, $q = (q_1, \dots, q_k) : \calE \to X_1 \times \cdots \times X_k$ maps each challenge to player questions, $A = \prod_{j=1}^k A_j$ is the finite answer product, and $V : \calE \times A \to [0,1]$ is the verifier payoff. Standard games correspond to $\calE = \supp(\mu) \subseteq X$ with $q(x) = x$. Throughout, we restrict each player's question alphabet to its supported set $X_j^0 := \{b \in X_j : \Prb_\mu(q_j = b) > 0\}$ (writing $X_j$ for $X_j^0$ when no confusion can arise), and set $p_* := \min_{e \in \calE} \mu(e) > 0$, $d := \prod_{j=1}^k |A_j|$, and $|X_{\max}| := \max_{j \in [k]} |X_j^0|$.

Throughout, Hilbert-space inner products $\langle \cdot, \cdot \rangle$ are conjugate-linear in the first argument and linear in the second. A \emph{commuting-operator strategy} for $G$ consists of a Hilbert space $\calH$, a unit vector $\Omega \in \calH$, mutually commuting von Neumann algebras $M_1, \dots, M_k \subseteq \mathcal{B}(\calH)$, and for each $j \in [k]$ and $x_j \in X_j^0$ a POVM $\{E^{(j)}_{a_j \mid x_j}\}_{a_j \in A_j} \subset M_j$. By simultaneous Naimark dilation with private blank and answer registers inside the commutants~\cite[\S10.1]{PengWu2027Parity}, we may equivalently restrict to projective measurements (PVMs) without changing $\wco(G^{\otimes n})$. For any strategy on $G^{\otimes n}$, the winning operator on challenge word $e = (e^{(1)}, \dots, e^{(n)}) \in \calE^n$ is
\[
  W_{[n]}(e) \;:=\; \sum_{a \in A^n} \left(\prod_{\ell=1}^n V(e^{(\ell)}, a^{(\ell)})\right) \prod_{j=1}^k E^{(j)}_{a_j \mid q_j(e)},
\]
and the winning probability is $\E_{e \sim \mu^{\otimes n}} \langle \Omega, W_{[n]}(e) \Omega \rangle$.

We record the external operator-algebraic inputs we use as black boxes (all valid over arbitrary Type~I, II, and~III von Neumann algebras):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Simultaneous locality and modular recovery~\cite[Lemmas~2.1, 3.1, 4.2]{PengWu2027LocId}:} Every commuting word strategy can be represented on a separable Hilbert space with mutually commuting $M_1, \dots, M_k$ satisfying $T_j' = M_j$ where $T_j = \bigvee_{\ell \ne j} M_\ell$ (Lemma~3.1). For the row-structure algebra inclusion $N \subseteq M$ with normal positive functionals $0 \le f \le g$ on $M$ (built from row vectors $u_{by}$ and common target vectors $w_y$ on a base algebra $T \subseteq \mathcal{B}(\calK)$ as in~\cite[\S2.2]{PengWu2027LocId}) and every $\eta > 0$, the Kosaki--Petz relative-entropy recovery bound (Lemma~2.1) yields a private separable Hilbert space $A$ with fixed unit vector $o$, local unitaries $U_b \in (T \otimes 1_A)'$, and vectors $v_y \in \calK \otimes A$ satisfying $\sum_{b, y} \nu(b, y)\, \|U_b(u_{by} \otimes o) - v_y\|^2 \le h(N; f|_N, g|_N) - h(M; f, g) + \eta$. Random cuts in $k$ ordered lists (Lemma~4.2) yield a single common background law $\rho_i$ across all $k$ players.
\item \textbf{Locally identifiable components~\cite[Theorem~1.1, Theorem~1.2]{PengWu2027LocId}:} Whenever every single-letter-flip connected component of $\supp(\mu)$ is identifiable from each player's own question (in particular, when $\supp(\mu)$ is connected), $\wco(G) < 1$ implies $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$ (and similarly for threshold concentration).
\item \textbf{Tomita--Takesaki player cloning and vector-score criterion~\cite[Lemma~4]{Gu2027}, \cite[Lemmas~2, 3, 5, \S1.3, Appendix~A]{PengWu2027Parity}:} Building on Gu's collision inequality~\cite[Lemma~4]{Gu2027}, eliminating a forced-reply player $j$ via the modular conjugation $J M J = M'$ yields a $(2k-2)$-player game $G_j^{(1)}$ with $\wco(G^{\otimes n})^2 \le \wco((G_j^{(1)})^{\otimes n})$~\cite[Lemma~2]{PengWu2027Parity}. When uniqueness fails, vector scores $U_{x,a}, V_r$ ($\|U_{x,a}\| \le 1$) satisfy $\E[\prod_\ell U_{x_\ell, a_\ell} \cdot V_{r_\ell}]^2 \le \sup \E[\prod_\ell V_{r_\ell} \cdot V_{r'_\ell}]$ (Lemma~3), leading to the finite exponential criterion (Lemma~5). Moreover, by supermultiplicativity~\cite[\S1.3]{PengWu2027Parity}, $\wco(G^{\otimes n}) \le C e^{-cn}$ for all $n \ge 1$ implies $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$ (taking $r$-th roots at length $rn$ and letting $r \to \infty$, without even needing a separate $n=1$ premise).
\item \textbf{Operator harmonic--geometric mean gluing and mixture reveal~\cite[Lemma~1, proof of Theorem~5]{PengWu2026WP}:} Conditional gluing across $r \ge 2$ disjoint device groups satisfies $\wco((H')^{\otimes n}) \ge \wco(H^{\otimes n})^r$ in arbitrary Type~I/II/III algebras (Lemma~1). If $\mu \ge \lambda \nu$ on $\calE$ (or a convex mixture reveals a subgame with probability $\lambda \in (0,1]$ per coordinate), then $\wco(G(\mu)^{\otimes n}) \le \E_{S \sim \Bin(n, \lambda)}[\wco(G(\nu)^{\otimes S})]$ (see~\cite[proof of Theorem~5]{PengWu2026WP}, and~\cite[Lemma~10]{GMRZ22} in the classical case).
\item \textbf{Two-player commuting-operator parallel repetition~\cite{Goel2026}, \cite[\S6.2, eq.~(6.4)]{Sandhu2026}, \cite{WuPeng2027TwoPlayer}:} Every finite $2$-player commuting-operator game $G$ with $\wco(G) < 1$ satisfies $\wco(G^{\otimes n}) \le e^{-c(G)n}$ for all $n \ge 1$. (Note that this qualitative exponential bound also follows directly from~\cite[Theorem~1.1]{PengWu2027LocId} by restricting to an imperfect bipartite connected component and appending a dummy third player with a single question and answer.)
\end{enumerate}

\subsection{Elementary Reusable Reductions}

We collect four short, self-contained reductions used throughout the paper: a probabilistic-to-deterministic reduction (Lemma~\ref{lem:prob-reduction}), a scalar fixed-subset union bound avoiding multi-player state conditioning (Lemma~\ref{lem:scalar-union}), a two-question perfection criterion (Lemma~\ref{lem:2q-perfection}), and an on-support non-signaling decay criterion (Lemma~\ref{lem:sub-ns}), followed by the general-support simultaneous-cut vector-score criterion and its Lagrangian dual (Propositions~\ref{prop:general-lemma5} and~\ref{prop:lemma5-dual}) used in Sections~\ref{sec:255} and~\ref{sec:beyond}.

\begin{lemma}[Exponential Probabilistic-Verifier Reduction]
\label{lem:prob-reduction}
Let $G = (\calE, q, A, \mu, V)$ be a finite $k$-player game with probabilistic verifier $V : \calE \times A \to [0,1]$, and let $\overline{V} := \id_{V = 1}$ be its deterministic threshold predicate. If $\wco(G(\overline{V})^{\otimes m}) \le e^{-c_0 m}$ for some $c_0 > 0$ and all $m \ge 1$, then there exists $c = c(G, c_0) > 0$ such that $\wco(G(V)^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{lemma}

\begin{proof}
If $V(\calE \times A) \subseteq \{0, 1\}$, then $V = \overline{V}$ and there is nothing to prove. Otherwise set $v_{\max} := \max\{V(e, a) : V(e, a) < 1\} \in (0, 1)$ and $\varepsilon := \min\{\frac{1}{4}, \frac{c_0}{8}\}$. Fix any $(e, a) \in \calE^n \times A^n$, and let $K := |\{\ell \in [n] : V(e^{(\ell)}, a^{(\ell)}) < 1\}|$.
If $K \ge \varepsilon n$, then $\prod_{\ell=1}^n V(e^{(\ell)}, a^{(\ell)}) \le v_{\max}^{\varepsilon n}$.
If $K < \varepsilon n$, then a uniformly random subset $S \subset [n]$ of size $m := \lfloor n/2 \rfloor$ avoids all $K$ coordinates with probability
\[
  \frac{\binom{n - K}{m}}{\binom{n}{m}} \;=\; \prod_{r=0}^{K-1} \frac{n - m - r}{n - r} \;\ge\; \left(\frac{n - m - K}{n - K}\right)^K \;\ge\; \left(\frac{1}{2} - \varepsilon\right)^{\varepsilon n} \;\ge\; e^{-2\varepsilon n}
\]
(for $n \ge 2$, using $\frac{1}{2}-\varepsilon \ge \frac{1}{4} \ge e^{-2}$; for $n = 1$, $K = 0$ and $m = 0$ with the standard convention $\wco(G(\overline{V})^{\otimes 0}) = 1$), and whenever $S$ avoids all $K$ sites we have $\prod_{\ell \in S} \overline{V}(e^{(\ell)}, a^{(\ell)}) = 1$. Therefore, pointwise for every $(e, a) \in \calE^n \times A^n$,
\[
  \prod_{\ell=1}^n V(e^{(\ell)}, a^{(\ell)}) \;\le\; v_{\max}^{\varepsilon n} + e^{2\varepsilon n}\, \E_{|S| = m}\!\left[\prod_{\ell \in S} \overline{V}(e^{(\ell)}, a^{(\ell)})\right].
\]
Multiplying by the commuting PVM operators $\prod_{j=1}^k E^{(j)}_{a_j \mid q_j(e)}$ and taking $\E_{e \sim \mu^{\otimes n}}\langle \Omega, \cdot\, \Omega \rangle$ gives
\[
  \wco(G(V)^{\otimes n}) \;\le\; v_{\max}^{\varepsilon n} + e^{2\varepsilon n}\, \wco(G(\overline{V})^{\otimes \lfloor n/2 \rfloor}) \;\le\; v_{\max}^{\varepsilon n} + e^{c_0} e^{(2\varepsilon - c_0/2)n} \;\le\; (1 + e^{c_0}) e^{-c' n}
\]
with $c' = \min\{\varepsilon \ln(1/v_{\max}),\, c_0/4\} > 0$. Since $\wco(G(V)) < 1$ (otherwise $\wco(G(\overline{V})) = 1$, contradicting $c_0 > 0$), tensorization~\cite[\S1.3]{PengWu2027Parity} absorbs the prefactor $1 + e^{c_0}$ to yield $\wco(G(V)^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{proof}

\begin{lemma}[Scalar Fixed-Subset Union Bound]
\label{lem:scalar-union}
Let $G$ and $G'$ be finite $k$-player games on the same challenge set $\calE$, question law $\mu$, and local question maps $q = (q_1, \dots, q_k)$ (or with a stated coordinatewise local simulation of $G'$ from $G$'s measurements), fix an integer $0 \le r \le n$, and suppose that for a commuting-operator PVM strategy on $G^{\otimes n}$, a family of projections $P^{\mathrm{bad}}(e)$ commuting with $W_{[n]}(e)$ (and possibly lying in a multi-player subalgebra $\bigvee_{j \in I} M_j$) satisfies the following: at every $e \in \calE^n$, $I - P^{\mathrm{bad}}(e) = \sum_{T \subseteq [n]:\, |T| \le r} P_T(e)$ for pairwise orthogonal projections $P_T(e)$ commuting with $W_{[n]}(e)$ such that
\[
  W_{[n]}(e)\, P_T(e) \;\preceq\; W_{G'}^{\otimes ([n] \setminus T)}(e) \qquad (\forall\, |T| \le r),
\]
where $W_{G'}^{\otimes ([n] \setminus T)}(e)$ denotes the winning operator of $(G')^{\otimes ([n] \setminus T)}$ built from the original strategy's marginalized word measurements on $[n] \setminus T$ with the discarded challenge word $e_T$ held fixed.
Then, without modifying the state $\Omega$ or the player strategies on $[n] \setminus T$,
\[
  \E_{e \sim \mu^{\otimes n}} \bigl\langle \Omega,\, W_{[n]}(e)\bigl(I - P^{\mathrm{bad}}(e)\bigr) \Omega \bigr\rangle \;\le\; \sum_{t = 0}^{r} \binom{n}{t}\, \wco\bigl((G')^{\otimes (n - t)}\bigr).
\]
\end{lemma}

\begin{proof}
Because $P_T(e)$ and $W_{[n]}(e)$ commute, $W_{[n]}(e) P_T(e)$ is positive and bounded above by $W_{G'}^{\otimes([n]\setminus T)}(e)$. Summing over $|T| \le r$ and taking $\E_e \langle \Omega, \cdot\, \Omega \rangle$, each fixed $T$ and fixed $e_T$ evaluate the \emph{original unmodified} commuting-operator strategy (marginalized over answers on $T$) on the $(n - |T|)$-copy subgame $(G')^{\otimes ([n]\setminus T)}$, which is independent of $e_T$ and therefore bounded by $\wco((G')^{\otimes (n-|T|)})$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:scalar-union} eliminates any locality hazard when conditioning on multi-player events $P^{\mathrm{bad}}(e) \in \bigvee_{j \in I} M_j$: because $P_T(e)$ is dropped pointwise \emph{before} invoking $\wco$, no multi-player projection is ever applied to $\Omega$.
\end{remark}

\begin{lemma}[Universal Two-Question Perfection]
\label{lem:2q-perfection}
Let $\widetilde{G} = (\{0,1\} \times Y,\, A \times B,\, \mu,\, V)$ be any finite $2$-player deterministic game in which Alice has $|X| = 2$ questions and Bob has arbitrary finite question and answer alphabets $Y, B$ (and $A$ is arbitrary finite). Then
\[
  \wco(\widetilde{G}) = 1 \;\Longleftrightarrow\; \wcl(\widetilde{G}) = 1.
\]
\end{lemma}

\begin{proof}
The implication $\Leftarrow$ is immediate. Suppose $\wco(\widetilde{G}) = 1$. By weak*-compactness of the commuting-operator correlation set, there is an exact winning PVM strategy $(\calH, \Omega, \{P_{a\mid x}\}, \{Q_{b\mid y}\})$. Since $\sum_{a_0, a_1 \in A} \langle \Omega, P_{a_0\mid 0} P_{a_1\mid 1} \Omega \rangle = 1$, there exists a pair $(a_0^*, a_1^*) \in A^2$ with $\langle \Omega, P_{a_0^*\mid 0} P_{a_1^*\mid 1} \Omega \rangle \ne 0$. For each $y \in Y$, inserting $\sum_{b \in B} Q_{b\mid y} = I$ and using $[P, Q] = 0$ gives
\[
  0 \;\ne\; \sum_{b \in B} \bigl\langle Q_{b\mid y} P_{a_0^*\mid 0} \Omega,\; Q_{b\mid y} P_{a_1^*\mid 1} \Omega \bigr\rangle.
\]
Hence for every $y \in Y$ there exists $b_y^* \in B$ with both $Q_{b_y^*\mid y} P_{a_0^*\mid 0} \Omega \ne 0$ and $Q_{b_y^*\mid y} P_{a_1^*\mid 1} \Omega \ne 0$, meaning $\Prb(a_0^*, b_y^* \mid 0, y) > 0$ and $\Prb(a_1^*, b_y^* \mid 1, y) > 0$. Since the strategy wins $\widetilde{G}$ with probability~$1$, the deterministic strategy $(a_0^*, a_1^*;\, \{b_y^*\}_{y \in Y})$ wins $\widetilde{G}$ with probability~$1$.
\end{proof}

\begin{lemma}[Universal On-Support Non-Signaling Exponential Decay]
\label{lem:sub-ns}
Let $G = (X, A, \mu, V)$ be any finite $k$-player game ($k \ge 2$) on support $S = \supp(\mu)$. Define its \emph{on-support (honest-referee) non-signaling value} $\wsubns(G)$ as the supremum of $\E_{x \sim \mu} \sum_a V(x, a) P(a \mid x)$ over all families of probability distributions $\{P(\cdot \mid x)\}_{x \in S}$ satisfying non-signaling consistency across all pairs in $S$:
\[
  \sum_{a_{-I}} P(a_I, a_{-I} \mid x) \;=\; \sum_{a_{-I}} P(a_I, a_{-I} \mid x') \qquad (\forall\, \emptyset \ne I \subsetneq [k],\; \forall\, x, x' \in S \text{ with } x_I = x'_I).
\]
Whenever $\wsubns(G) < 1$, there exists $c = c(G) > 0$ such that $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{lemma}

\begin{remark}
In the terminology of Holmgren--Yang~\cite[\S3--\S4]{HolmgrenYang2019}, $\wsubns(G)$ is the honest-referee (on-support) non-signaling value, which enforces consistency only on $S = \supp(\mu)$ rather than requiring an extension to the full product $X_1 \times \cdots \times X_k$ (for which Holmgren--Yang exhibited non-decaying games such as $G_{K_2}$ with full-NS value $2/3$ and $\wsubns = 1$). Compared with Lancien--Winter's sub-non-signaling value~\cite[Definition~1]{LancienWinter2016} (which uses subprobabilities dominated on the full product), the two notions have the exact same perfection test ($\omega = 1$, by restriction to $S$ or extension by zero and saturation on supported rows), although their numerical values below~$1$ need not coincide in general (compare also~\cite[Theorem~4]{LancienWinter2016} for exponential parallel repetition in the sub-non-signaling setting).
\end{remark}

\begin{proof}[Proof of Lemma~\ref{lem:sub-ns}]
By mixture coupling (reweighting $\mu$ to $\Unif(S)$) and Lemma~\ref{lem:prob-reduction}, assume $\mu = \Unif(S)$ and $V \in \{0,1\}$. By Farkas's lemma applied to the linear program $\wsubns(G) < 1$, there exist real weights $\alpha(x)$ ($x \in S$) with $\sum_{x \in S} \alpha(x) = -|S|\delta < 0$ and multipliers $\beta_{I, x, x'}(a_I)$ (for $\emptyset \ne I \subsetneq [k]$ and $x, x' \in S$ with $x_I = x'_I$) such that every winning pair $(x, a)$ satisfies
\[
  \alpha(x) + \sum_{\emptyset \ne I \subsetneq [k]} c_I(x_I, a_I;\, x_{-I}) \;\ge\; 0,
  \qquad c_I(x_I, a_I;\, x_{-I}) \;:=\; \sum_{\substack{x' \in S \\ x'_I = x_I}} \bigl(\beta_{I, x, x'}(a_I) - \beta_{I, x', x}(a_I)\bigr).
\]
Under $x \sim \Unif(S)$, for every fixed $(x_I, a_I)$,
\[
  \E_{X_{-I} \mid X_I = x_I}\bigl[c_I(x_I, a_I;\, X_{-I})\bigr] \;=\; \frac{1}{|\{x \in S : x_I \text{ fixed}\}|} \sum_{\substack{x, x' \in S \\ x_I = x'_I}} \bigl(\beta_{I, x, x'}(a_I) - \beta_{I, x', x}(a_I)\bigr) \;=\; 0.
\]
Hence on $G^{\otimes n}$, for any commuting-operator strategy, winning all $n$ coordinates forces $\sum_{\ell=1}^n \alpha(X^{(\ell)}) + \sum_{\emptyset \ne I \subsetneq [k]} \sum_{\ell=1}^n c_I(X_I^{(\ell)}, a_I^{(\ell)}; X_{-I}^{(\ell)}) \ge 0$, so either $\sum_{\ell=1}^n (\alpha(X^{(\ell)}) + \delta) \ge \frac{\delta n}{2}$ or some $I$ satisfies $\sum_{\ell=1}^n c_I(X_I^{(\ell)}, a_I^{(\ell)}; X_{-I}^{(\ell)}) \ge \frac{\delta n}{2(2^k - 2)}$. Conditioned on $(X_I, a_I)$ (via POVM completeness of $\prod_{j \in I} E^{(j)}_{a_j \mid X_j}$), the terms $c_I(X_I^{(\ell)}, a_I^{(\ell)}; X_{-I}^{(\ell)})$ are independent, bounded, and mean-zero~\cite[\S1.3]{PengWu2027Parity}. Applying Hoeffding's inequality to each of the $2^k - 1$ events, taking a union bound, and tensorizing yields $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{proof}

\begin{proposition}[General-Support Simultaneous-Cut Vector-Score Criterion]
\label{prop:general-lemma5}
Let $G = (X, A, \mu, V)$ be \emph{any} finite $k$-player deterministic game ($k \ge 2$) on arbitrary support $S = \supp(\mu)$ with positive law $\mu$. For each cut $j \in [k]$, let $\mu_j(x) := \Prb_\mu(X_j = x) > 0$, let $\mu_{-j \mid j}(x_{-j} \mid x) := \mu(x, x_{-j})/\mu_j(x)$, and let $\nu_j(x; x_{-j}, x'_{-j}) := \mu_j(x)\,\mu_{-j \mid j}(x_{-j}\mid x)\,\mu_{-j \mid j}(x'_{-j}\mid x)$ be the copied question law across cut $j$ (whose Copy-$1$ and Copy-$2$ marginals both equal $\mu$).
A \emph{centered test} under $\mu$ (resp.\ $\nu_j$) is a function of the full question record and the answers of some (possibly empty) subset $I$ of players whose conditional mean over the hidden questions vanishes for every fixed visible question and answer tuple of $I$ (with $I = \emptyset$ corresponding to zero-mean functions of the questions alone). (In the copied game $\nu_j$, the $2(k-1)$ retained players observe only $(x_{-j}, x'_{-j})$ and never the eliminated question $x$; thus $I$ may be any subset of the $2(k-1)$ copied players---including all $2(k-1)$ players, where $x$ remains hidden whenever multiple values of $x$ share the same $(x_{-j}, x'_{-j})$.)

Suppose that for each cut $j \in [k]$ we are given real vectors $u_{j, x, a}, v_{j, r} \in \mathbb{R}^{D_j}$ of Euclidean norm at most~$1$ (where $r = (x, x_{-j}, a_{-j})$ denotes the record omitting player~$j$'s answer $a_j = a$), real numbers $|h_{j, r}| \le 1$, a finite sum $L_0$ of $\mu$-centered tests, finite sums $L_j$ of $\nu_j$-centered tests, and a gap $g > 0$ such that, writing
\[
  \Phi_j(x, a, r) \;:=\; h_{j, r} + u_{j, x, a} \cdot v_{j, r} - \frac{1}{2}\|u_{j, x, a}\|^2,
  \qquad
  \Psi_j(x, r, r') \;:=\; h_{j, r} + h_{j, r'} + v_{j, r} \cdot v_{j, r'},
\]
the following pointwise inequalities hold:
\begin{equation}
\label{eq:gen-l5}
  2 \sum_{j=1}^k \Phi_j(x_j, a_j, r_j) \;\ge\; g + L_0(x, a) \quad \text{on every legal original cell } (x, a) \text{ (i.e., } V(x, a) = 1\text{)},
\end{equation}
\begin{equation}
\label{eq:gen-l5-copy}
  \Psi_j(x, r, r') \;\le\; L_j(x, r, r') \qquad \bigl(\forall\, (x, x_{-j}, x'_{-j}) \in \supp(\nu_j),\; \forall\, a_{-j}, a'_{-j} \in A_{-j}\bigr),
\end{equation}
where $r_j := (x_j, x_{-j}, a_{-j})$ in~\eqref{eq:gen-l5} and $r' := (x, x'_{-j}, a'_{-j})$ in~\eqref{eq:gen-l5-copy}. Letting $\Lambda_i$ denote the sum of range lengths of the centered tests in $L_i$ ($0 \le i \le k$), there exists $c = c(G, g, \Lambda_0, \dots, \Lambda_k) > 0$ such that $\wco(G^{\otimes n}) \le e^{-cn}$ for every $n \ge 1$ (over arbitrary Type~I, II, and~III von Neumann algebras). Moreover, the inequalities~\eqref{eq:gen-l5}--\eqref{eq:gen-l5-copy} are homogeneous of degree~$2$ under $(u, v, h, L, g) \mapsto (su, sv, s^2 h, s^2 L, s^2 g)$ ($s > 0$), so any finite-norm certificate with $g > 0$ can be rescaled to satisfy $\|u\|, \|v\|, |h| \le 1$.
\end{proposition}

\begin{proof}
This extends~\cite[Lemma~5]{PengWu2027Parity} from the uniform even law on $Q_2$ to an arbitrary finite law $\mu$. For any $t \in (0, 1/16]$, set $U_{j, x, a} := (\sqrt{1 - t\|u_{j, x, a}\|^2},\, \sqrt{t}\, u_{j, x, a})$ and $V_{j, r} := (1 + t h_{j, r},\, \sqrt{t}\, v_{j, r})$, so $\|U_{j, x, a}\| = 1$, $H_j := U_{j, x, a} \cdot V_{j, r} > 0$, and $K_j := V_{j, r} \cdot V_{j, r'} > 0$. As in~\cite[Lemma~5]{PengWu2027Parity}, $|H_j - 1| \le 3t$ gives $\ln H_j \ge t \Phi_j - 20t^2$, while $\ln K_j \le K_j - 1 \le t \Psi_j + t^2$.
Fix any commuting-operator strategy for $G^{\otimes n}$ winning with probability $p > 0$ on the full-win event $W_{[n]}$.
Applying~\cite[Lemma~3]{PengWu2027Parity} (which holds verbatim for any finite question law $\mu$ with copied law $\nu_j$) at each cut $j \in [k]$ and restricting the left expectation to $W_{[n]}$ gives
\[
  2 \ln p + 2 \E\!\left[\sum_{\ell=1}^n \ln H_{j, \ell} \,\middle|\, W_{[n]}\right]
  \;\le\; 2 \ln \E\!\left[\prod_{\ell=1}^n H_{j, \ell}\right]
  \;\le\; \sup_{\text{copied } j} \ln \E\!\left[\prod_{\ell=1}^n K_{j, \ell}\right].
\]
Summing over $j = 1, \dots, k$, substituting~\eqref{eq:gen-l5}--\eqref{eq:gen-l5-copy}, and letting $\Lambda_i$ denote the sum of range lengths of the centered tests in $L_i$ (so that, because each copied $2(k-1)$-player correlation depends only on $(x_{-j}, x'_{-j})$ and not on $x$, conditioning on $(X_I, a_I)$ and applying Hoeffding's lemma together with H\"older's inequality over the summands yields $\E[e^{\pm t \sum_\ell L_{i, \ell}}] \le e^{n t^2 \Lambda_i^2 / 8}$, as in~\cite[\S1.3 and (9)]{PengWu2027Parity}):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item The left-hand side is at least $2k \ln p + n t g + t \E[\sum_\ell L_{0, \ell} \mid W_{[n]}] - 40 k n t^2$.
\item By Jensen's inequality on $W_{[n]}$, $\ln p - t \E[\sum_\ell L_{0, \ell} \mid W_{[n]}] \le \ln \E[e^{-t\sum_\ell L_{0, \ell}}] \le n t^2 \Lambda_0^2 / 8$, so $t\E[\sum_\ell L_{0, \ell} \mid W_{[n]}] \ge \ln p - n t^2 \Lambda_0^2 / 8$.
\item The right-hand side is at most $\sum_{j=1}^k (n t^2 + n t^2 \Lambda_j^2 / 8)$.
\end{itemize}
Combining yields $(2k + 1)\ln p \le -n t g + n C t^2$ with $C := 41 k + \frac{1}{8}\sum_{i=0}^k \Lambda_i^2$. Setting $t := \min(1/16,\, g/(2C))$ gives $p \le \exp\bigl(-\frac{ntg}{2(2k+1)}\bigr)$ for all $n \ge 1$.
\end{proof}

\begin{proposition}[Exact Lagrangian Dual of Simultaneous-Cut Vector-Score Certificates]
\label{prop:lemma5-dual}
For any finite $k$-player deterministic game $G = (X, A, \mu, V)$, a simultaneous-$k$-cut certificate satisfying Proposition~\ref{prop:general-lemma5} (for some finite dimensions $D_j$) exists \emph{if and only if} there do \emph{not} exist:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item an on-support non-signaling winning probability distribution $P$ on legal cells of $G$ (with marginal $\mu$ on $S$), and
\item symmetric nonnegative copied-consistent distributions $Q_j(x, r, r')$ on $\supp(\nu_j)$ ($j \in [k]$) whose conditional law $Q_j(a_{-j}, a'_{-j} \mid x, x_{-j}, x'_{-j}) := Q_j(x, r, r')/\nu_j(x; x_{-j}, x'_{-j})$ is independent of $x$ and non-signaling across the $2(k-1)$ copied players, and whose Copy-$1$ marginal equals $P^-(x, r) := \sum_{a \in A_j} P(x, a, r)$,
\end{itemize}
such that for every cut $j \in [k]$ and every $x \in X_j$, writing $P(x, a) := \sum_r P(x, a, r)$ and $(Q_j(x))_{r, r'} := Q_j(x, r, r')$, as symmetric matrices indexed by $r, r'$:
\begin{equation}
\label{eq:psd-dual}
  Q_j(x) \;\succeq\; Q_j^{\mathrm{ind}}(x) \;:=\; \sum_{a \in A_j:\, P(x, a) > 0} \frac{P(x, a, \cdot)\, P(x, a, \cdot)^\top}{P(x, a)}.
\end{equation}
\end{proposition}

\begin{proof}
By the degree-$2$ homogeneity of~\eqref{eq:gen-l5}--\eqref{eq:gen-l5-copy}, existence of a unit-ball certificate with $g > 0$ is equivalent to positive optimum of the unrestricted homogeneous SDP maximizing $g$ over $h_{j, r} \in \mathbb{R}$, centered sums $L_0, L_j$, and one positive semidefinite Gram matrix $G_{j, x} \succeq 0$ of $(u_{j, x, a}, v_{j, r})$ per $(j, x)$ (with no norm bounds; the all-zero choice is feasible with $g = 0$). Dualizing the linear constraints~\eqref{eq:gen-l5}--\eqref{eq:gen-l5-copy} introduces multipliers $P \ge 0$ ($\sum P = 1$) on legal original cells and $Q_j \ge 0$ on copied cells at cut~$j$; since both $\nu_j$ and $\Psi_j$ are invariant under swapping Copy~$1$ and Copy~$2$, replacing $Q_j(x, r, r')$ by $\frac{1}{2}(Q_j(x, r, r') + Q_j(x, r', r))$ preserves nonnegativity, copied non-signaling, and $x$-independence, and converts the $h_{j, r}$ dual equation $2P^-(x, r) = \sum_{r'}(Q_j(x, r, r') + Q_j(x, r', r))$ into $\sum_{r'} Q_j(x, r, r') = P^-(x, r)$, so $Q_j$ may be taken symmetric without loss of generality. The dual of $L_0$ (including the empty-subset test fixing question masses) enforces that $P$ is on-support non-signaling on $\supp(\mu)$ with marginal $\mu$, while the dual of $L_j$ (including the empty-subset and full-retained-subset tests) enforces that $Q_j$ is copied-consistent on $\supp(\nu_j)$ and independent of hidden $x$. Moreover, the $h_{j, r}$ dual equation $\sum_{r'} Q_j(x, r, r') = P^-(x, r)$ also normalizes the copied mass, and the dual of $G_{j, x} \succeq 0$ is
\[
  \sum_{a, r} P(x, a, r)\bigl(\|u_{j, x, a}\|^2 - 2 u_{j, x, a}\cdot v_{j, r}\bigr) + \sum_{r, r'} Q_j(x, r, r')\, v_{j, r} \cdot v_{j, r'} \;\ge\; 0
\]
for all finite-dimensional vector assignments $(u, v)$. Ignoring zero-mass $a$ ($P(x, a) = 0$) and minimizing over each $u_{j, x, a} = \E_P[v_{j, r} \mid x, a]$ turns the first sum into $-\sum_{a:\, P(x, a) > 0} P(x, a)\|\E_P[v_{j, r} \mid x, a]\|^2 = -v^\top Q_j^{\mathrm{ind}}(x) v$, so the full quadratic form $v^\top Q_j(x) v - v^\top Q_j^{\mathrm{ind}}(x) v$ is nonnegative for all $v$ if and only if $Q_j(x) \succeq Q_j^{\mathrm{ind}}(x)$. In this unrestricted homogeneous SDP, Slater's condition holds strictly (e.g.\ $G_{j, x} = I \succ 0$, $h_{j, r} = -10$, $L_0 = L_j = 0$, $g = -1000k$), guaranteeing zero duality gap and exact dual attainment whenever the optimum is $0$ (i.e.\ no $g > 0$ certificate exists).
\end{proof}
\section{Single-Player Modular Recovery and All Playerwise Connected Games}
\label{sec:playerwise}

Let $G = (X_1 \times \cdots \times X_k, A_1 \times \cdots \times A_k, \mu, V)$ be a finite $k$-player game ($k \ge 3$) with $S = \supp(\mu)$, $p_* = \min_{x \in S} \mu(x) > 0$, $d = \prod_{j=1}^k |A_j|$, and $|X_{\max}| = \max_{j \in [k]} |X_j^0|$ (where $X_j^0 := \{b \in X_j : \mu_j(b) > 0\}$).

\begin{definition}[Projected Connection Graphs and Playerwise Components~\cite{GHMRZ22}]
For each player $j \in [k]$, let $H_G^j$ be the undirected graph on the supported local questions $X_j^0 := \{b \in X_j : \mu_j(b) > 0\}$ in which $b \sim b'$ if and only if there exists $y \in X_{-j}$ such that both $(b, y) \in S$ and $(b', y) \in S$.
Let $C_j(x_j)$ denote the connected component of $x_j$ in $H_G^j$. The \emph{playerwise component} of $x \in S$ is $\calP(x) := (C_1(x_1), \dots, C_k(x_k))$, and the \emph{playerwise-component benchmark} is
\[
  \wpc(G) \;:=\; \sum_{\calP} \mu(\calP)\, \wco(G_{\calP}), \qquad e_{\mathrm{pc}} \;:=\; 1 - \wpc(G),
\]
where $G_{\calP}$ is the game conditioned on $\calP(x) = \calP$. The game $G$ is \emph{playerwise connected} if every $H_G^j$ is connected; in that case $\wpc(G) = \wco(G)$ and $e_{\mathrm{pc}} = 1 - \wco(G)$.
\end{definition}

Note that every single-letter-flip connected component $D \subseteq S$ considered in~\cite{PengWu2027LocId} is contained in a single playerwise component $\calP$, so $\wco(G) \le \wpc(G) \le \omega_b(G)$ and $e_{\mathrm{pc}} \ge 1 - \omega_b(G)$. The inequality can be strict: for instance, on $S_5 = \{000, 100, 010, 001, 111\}$ where $111$ is an isolated vertex of the single-letter-flip graph, the game asking Alice to distinguish $111$ (output $1$) from the star $\{000, 100, 010, 001\}$ (output $0$) has $\omega_b = 1$ (since each single-letter-flip component is trivially won), whereas $H_{S_5}^j$ is connected for all three players (each has $0 \sim 1$ witnessed by $00$), so $S_5$ is playerwise connected and $\wpc = \wco < 1$ (see Figure~\ref{fig:single-player}).

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{fig3_single_player_recovery.pdf}
\caption{How Single-Player Modular Recovery bridges disconnected supports such as $S_5 = \{000,100,010,001,111\}$. In the single-letter-flip graph (a), vertex $111$ is isolated from the star around $000$. Because each projected graph $H_{S_5}^j$ is connected, single-player recovery inside $M_j$ controls each coordinate step and the single-player commuting contractions $W_\ell \in \widetilde{M}_\ell \otimes \mathcal{B}(A_\ell^{\mathrm{anc}})$ telescope across the off-support bridge $110$ (b).}
\label{fig:single-player}
\end{figure}

\begin{theorem}[Single-Player Modular Recovery for All Playerwise Connected Games]
\label{thm:playerwise}
Let $G$ be any finite $k$-player game ($k \ge 3$) with deterministic or probabilistic verifier $V : X \times A \to [0,1]$ and playerwise-component gap $e_{\mathrm{pc}} = 1 - \wpc(G) > 0$. Then for every integer $n \ge 1$ (over arbitrary Type~I, II, and~III von Neumann algebras),
\[
  \wco(G^{\otimes n}) \;\le\; \min\left\{1,\; \left(\frac{192 k^2 (|X_{\max}| - 1)\ln d}{e_{\mathrm{pc}}^2 p_*} + \frac{64}{e_{\mathrm{pc}}}\right)\frac{\ln(en)}{n}\right\}.
\]
In particular, every playerwise connected $k$-player game $G$ with $\wco(G) < 1$ satisfies $\wco(G^{\otimes n}) \le O_G(\ln(en)/n)$ for all $n \ge 1$.
\end{theorem}

\begin{proof}
We establish the bound for general probabilistic verifiers $V : X \times A \to [0,1]$ directly (reducing to deterministic $V \in \{0,1\}$ as a special case).

\medskip\noindent\emph{Faithful commuting representation and single-player potentials.}
Fix $n \ge 1$ and any commuting-operator strategy for $G^{\otimes n}$. By~\cite[Lemma~3.1]{PengWu2027LocId}, represent the strategy on a separable Hilbert space $\calH$ with unit vector $\psi$ and mutually commuting von Neumann algebras $M_1, \dots, M_k$ satisfying $T_j' = M_j$, where $T_j := \bigvee_{\ell \ne j} M_\ell$.
Fix a subset $C \subset [n]$ of size $m < n$, let $I := [n] \setminus C$ and $N_0 := n - m$, and write $W_C := \prod_{t \in C} V(X^{(t)}, a^{(t)})$ with $p := \E[W_C] > 0$.

Following~\cite[\S4]{PengWu2027LocId}, set $L_\ell := \{\ell\}$ and $R_\ell := [k] \setminus \{\ell\}$. For any full reveal pattern $\sigma$ on $I$ ($\sigma(t) \in \{L_\ell, R_\ell\}$ for each $t \in I$), let $q(c_C, b_\sigma) := \Prb[X_C = c_C,\, X_{\sigma(I)} = b_\sigma]$ and let $\pi(h)$ be the conditional law of the remaining hidden questions $h$ given $(X_C = c_C, X_{\sigma(I)} = b_\sigma)$. On the dilated space $\calK$ carrying the hidden questions $h$ and answer registers, define the coherent state $\xi := \psi \otimes \sum_h \sqrt{\pi(h)}\, |h_1\rangle \cdots |h_k\rangle\, |\mathrm{blank}\rangle_1 \cdots |\mathrm{blank}\rangle_k$, together with the algebras $\widetilde{M}_j := M_j \otimes \mathcal{B}(\calH_{\mathrm{hid}, j} \otimes \calH_{\mathrm{ans}, j})$ and $\widetilde{T}_j := \bigvee_{\ell \ne j} \widetilde{M}_\ell$ (so $\widetilde{T}_j' = \widetilde{M}_j$).
For each player $j \in [k]$ and each $a_j^C \in A_j^m$, let $F_j(a_j^C) \in \widetilde{M}_j$ be the player-$j$ contraction implementing player~$j$'s answer-$a_j^C$ measurement on $C$ and coherently copying player~$j$'s answers on $I$ as in~\cite[(4.4)]{PengWu2027LocId}. Because the controlled column in~\cite[(4.4)]{PengWu2027LocId} sums in squared modulus over $a_j^C \in A_j^m$ to the blank-register projection (which fixes $\xi$), we have exact normalization $\sum_{a_j^C \in A_j^m} \|F_j(a_j^C)\xi\|^2 = \|\xi\|^2 = 1$ (valid even at $m = 0$) alongside $\sum_{a_j^C} F_j(a_j^C)^* F_j(a_j^C) \le I$.

The key departure from~\cite{PengWu2027LocId} is that we define a \emph{single-player} relative-entropy potential $H_j^{(1)}(\sigma)$ applying \emph{only} $F_j(a_j^C)$ (with no conditioning on $F_\ell$ for $\ell \ne j$): for each block $\lambda_j = (c_C, b_\sigma, a_j^C)$, set $f_{\lambda_j}(Z) := \langle F_j(a_j^C)\xi, Z F_j(a_j^C)\xi \rangle$ and $g_{\lambda_j}(Z) := \langle \xi, Z \xi \rangle$ on $\widetilde{T}_j$, and put
\[
  H_j^{(1)}(\sigma) \;:=\; \sum_{c_C, b_\sigma} q(c_C, b_\sigma) \sum_{a_j^C \in A_j^m} h\bigl(\widetilde{T}_j;\, f_{\lambda_j}, g_{\lambda_j}\bigr).
\]
Because $F_j(a_j^C) \in \widetilde{M}_j = \widetilde{T}_j'$ is a contraction, $f_{\lambda_j} \le g_{\lambda_j}$ on $\widetilde{T}_j$, and $F_{\lambda_j} := f_{\lambda_j}(1) = \|F_j(a_j^C)\xi\|^2$ defines a probability distribution over $a_j^C \in A_j^m$ ($\sum_{a_j^C} F_{\lambda_j} = 1$) with $g_{\lambda_j}(1) = 1$. By the upper bound $h(\widetilde{T}_j; f_{\lambda_j}, g_{\lambda_j}) \le F_{\lambda_j} \ln(1/F_{\lambda_j})$ (from~\cite[(2.3)]{PengWu2027LocId}) and Shannon entropy,
\begin{equation}
\label{eq:Hj-bound}
  0 \;\le\; H_j^{(1)}(\sigma) \;\le\; \sum_{c_C, b_\sigma} q(c_C, b_\sigma) \sum_{a_j^C \in A_j^m} F_{\lambda_j} \ln\frac{1}{F_{\lambda_j}} \;\le\; m \ln |A_j|.
\end{equation}

\medskip\noindent\emph{Single-player modular recovery with simultaneous random cuts.}
Remove a coordinate $i \in I$ and fix a background pattern $\rho$ on $I \setminus \{i\}$. Write $\xi_{\rho, c_C, b_\rho}$ for the coherent state carrying the hidden-question registers on $I \setminus \{i\}$ and blank answer registers on all of $I$ (including coordinate~$i$, while excluding coordinate~$i$'s hidden-question register), and let $F_j(b; a_j^C) \in \widetilde{M}_j$ fix player~$j$'s coordinate-$i$ question to~$b$, apply player~$j$'s answer-$a_j^C$ measurement on~$C$, and coherently copy player~$j$'s coordinate-$i$ answer into $\calH_{\mathrm{ans}, j}^{(i)}$. Exactly as in~\cite[(4.6)--(4.7)]{PengWu2027LocId}, for each $\lambda_j = (c_C, b_\rho, a_j^C)$, comparing $u_{(b, y)}^{(j)} = F_j(b; a_j^C)\xi_{\rho, c_C, b_\rho}$ against $w_y = \xi_{\rho, c_C, b_\rho}$ across the inclusion $N_{j, \lambda_j}^i \subseteq M_{j, \lambda_j}^i$ satisfies
\[
  \sum_{\lambda_j} q(c_C, b_\rho)\, h(M_{j, \lambda_j}^i) \;=\; H_j^{(1)}(\rho[i \leftarrow L_j]), \qquad
  \sum_{\lambda_j} q(c_C, b_\rho)\, h(N_{j, \lambda_j}^i) \;=\; H_j^{(1)}(\rho[i \leftarrow R_j]).
\]
Applying the random-cut lemma~\cite[Lemma~4.2]{PengWu2027LocId} yields a \emph{single common} background law $\rho_i$ for all $k$ players such that, combined with~\eqref{eq:Hj-bound},
\[
  \sum_{i \in I} \E_{\rho_i}\bigl[H_j^{(1)}(\rho_i[i \leftarrow R_j]) - H_j^{(1)}(\rho_i[i \leftarrow L_j])\bigr] \;\le\; k m \ln |A_j| \qquad (\forall j \in [k]).
\]
Introduce disjoint separable private ancillas $A_j^{\mathrm{anc}} = \ell^2(\mathbb{N})$ with blank unit vectors $o_j$, and write $\tilde{\xi} := \xi_{\rho, c_C, b_\rho} \otimes o_1 \otimes \cdots \otimes o_k$ (suppressing $(\rho, c_C, b_\rho)$ when fixed). Applying Kosaki--Petz modular recovery~\cite[Lemma~2.1]{PengWu2027LocId} on $A_j^{\mathrm{anc}}$ (and tensoring the target vector with $\bigotimes_{\ell \ne j} o_\ell$) for arbitrary $\eta_j > 0$ produces local unitaries $U_j(b; \rho, c_C, b_\rho, a_j^C) \in \widetilde{M}_j \otimes \mathcal{B}(A_j^{\mathrm{anc}})$ and target vectors $\tilde{v}_j(y; \rho, c_C, b_\rho, a_j^C)$ such that, writing $W_j(b; a_j^C) := U_j(b; a_j^C) F_j(b; a_j^C) \in \widetilde{M}_j \otimes \mathcal{B}(A_j^{\mathrm{anc}})$,
\begin{equation}
\label{eq:single-drop}
  \E_{i \in I,\, \rho_i} \sum_{c_C, b_\rho, a_j^C} q(c_C, b_\rho) \sum_{(b, y) \in S} \mu(b, y)\, \bigl\|W_j(b; a_j^C)\tilde{\xi} - \tilde{v}_j(y; a_j^C)\bigr\|^2 \;\le\; \frac{k m \ln |A_j|}{N_0} + \eta_j.
\end{equation}

\medskip\noindent\emph{Shortest-path chaining in $H_G^j$.}
Let $b, b' \in X_j^0$ lie in the same connected component of $H_G^j$, and choose a shortest path $b = b_0 - b_1 - \cdots - b_L = b'$ in $H_G^j$ ($L \le |X_j| - 1$) with witnesses $y_1, \dots, y_L \in X_{-j}$ such that $(b_{r-1}, y_r), (b_r, y_r) \in S$ for all $1 \le r \le L$.
By minimality of $L$, all $2L$ tuples $(b_0, y_1), (b_1, y_1), \dots, (b_L, y_L) \in S$ are pairwise distinct: indeed, the $b_r$ are distinct, and if $y_r = y_s$ for some $r < s$ then $(b_{r-1}, y_r)$ and $(b_s, y_r)$ would both lie in $S$, yielding a shorter path via $b_{r-1} \sim b_s$.
Hence by the triangle inequality and Cauchy--Schwarz over the $2L$ steps,
\begin{align}
  \bigl\|W_j(b; a_j^C)\tilde{\xi} - W_j(b'; a_j^C)\tilde{\xi}\bigr\|^2
  &\;\le\; 2L \sum_{r=1}^L \Bigl(\bigl\|W_j(b_{r-1}; a_j^C)\tilde{\xi} - \tilde{v}_j(y_r; a_j^C)\bigr\|^2 \notag \\
  &\qquad\qquad\quad {} + \bigl\|W_j(b_r; a_j^C)\tilde{\xi} - \tilde{v}_j(y_r; a_j^C)\bigr\|^2\Bigr) \notag \\
  &\;\le\; \frac{2(|X_j| - 1)}{p_*} \sum_{(b'', y'') \in S} \mu(b'', y'')\, \bigl\|W_j(b''; a_j^C)\tilde{\xi} - \tilde{v}_j(y''; a_j^C)\bigr\|^2.
  \label{eq:path-chain}
\end{align}

\medskip\noindent\emph{Commuting-contraction telescoping across the full product $X_1 \times \cdots \times X_k$.}
For \emph{every} tuple $x = (x_1, \dots, x_k) \in X_1^0 \times \cdots \times X_k^0$ (including tuples outside $S$), define the direct-sum vector indexed by $\omega = (\rho, c_C, b_\rho, a^C)$:
\begin{align*}
  r_{i, x} \;:=\; \bigoplus_{\omega} \sqrt{\frac{\Prb[\rho_i = \rho]\, q(c_C, b_\rho)\, V(c_C, a^C)}{p}}
  &\left(\prod_{j=1}^k W_j(x_j; \rho, c_C, b_\rho, a_j^C)\right) \\
  &\qquad \times \tilde{\xi}_{\rho, c_C, b_\rho},
\end{align*}
where $\tilde{\xi}_{\rho, c_C, b_\rho} := \xi_{\rho, c_C, b_\rho} \otimes o_1 \otimes \cdots \otimes o_k$ and $V(c_C, a^C) := \prod_{t \in C} V(c_t, a_t) \in [0,1]$.
Let $x = (b, y)$ and $x' = (b', y)$ differ only in coordinate $j$ with $C_j(b) = C_j(b')$.
Because the operators $W_\ell(y_\ell; a_\ell^C) \in \widetilde{M}_\ell \otimes \mathcal{B}(A_\ell^{\mathrm{anc}})$ mutually commute across $\ell \in [k]$ and satisfy
\[
  \sum_{a_\ell^C \in A_\ell^m} W_\ell(y_\ell; a_\ell^C)^* W_\ell(y_\ell; a_\ell^C)
  \;=\; \sum_{a_\ell^C \in A_\ell^m} F_\ell(y_\ell; a_\ell^C)^* F_\ell(y_\ell; a_\ell^C) \;\le\; I
\]
for every $\ell \ne j$ (by unitarity of $U_\ell$), induction on the $k-1$ commuting factors $\ell \ne j$ together with $V(c_C, a^C) \le 1$ gives, for every fixed $(\rho, c_C, b_\rho, a_j^C)$,
\[
  \sum_{a_{-j}^C} V(c_C, a^C) \left\|\left(\prod_{\ell \ne j} W_\ell(y_\ell; a_\ell^C)\right)\!\bigl(W_j(b; a_j^C)\tilde{\xi} - W_j(b'; a_j^C)\tilde{\xi}\bigr)\right\|^2
  \;\le\; \bigl\|W_j(b; a_j^C)\tilde{\xi} - W_j(b'; a_j^C)\tilde{\xi}\bigr\|^2.
\]
Summing over $(\rho, c_C, b_\rho, a_j^C)$, dividing by $p$, and combining~\eqref{eq:single-drop} with~\eqref{eq:path-chain} gives
\[
  \E_{i \in I} \|r_{i, (b, y)} - r_{i, (b', y)}\|^2 \;\le\; \frac{2(|X_j| - 1)}{p_*\, p}\left(\frac{k m \ln |A_j|}{N_0} + \eta_j\right).
\]
Now let $x, x' \in S$ lie in the same playerwise component $\calP(x) = \calP(x')$, and telescope from $x$ to $x'$ through the $k$ single-coordinate steps $x^{(0)} = x, x^{(1)}, \dots, x^{(k)} = x'$ (where $x^{(j)} = (x'_1, \dots, x'_j, x_{j+1}, \dots, x_k) \in X_1^0 \times \cdots \times X_k^0$, \emph{not} required to lie in $S$). By Cauchy--Schwarz over $j = 1, \dots, k$,
\[
  \E_{i \in I} \|r_{i, x} - r_{i, x'}\|^2 \;\le\; k \sum_{j=1}^k \E_{i \in I} \|r_{i, x^{(j-1)}} - r_{i, x^{(j)}}\|^2
  \;\le\; \frac{2 k^2 (|X_{\max}| - 1) m \ln d}{p_*\, p\, N_0} + \frac{2k(|X_{\max}|-1)}{p_*\, p} \sum_{j=1}^k \eta_j.
\]
Setting $c_i(\calP) := \E_{x \sim \mu(\cdot \mid \calP)}[r_{i, x}]$ and using $\E[\|r_{i, x} - c_i(\calP)\|^2] = \frac{1}{2}\E_{x, x' \sim \mu(\cdot \mid \calP)}[\|r_{i, x} - r_{i, x'}\|^2]$ gives
\begin{equation}
\label{eq:center-var}
  \E_{i \in I,\, x \sim \mu} \bigl\|r_{i, x} - c_i(\calP(x))\bigr\|^2 \;\le\; \frac{k^2 (|X_{\max}| - 1) m \ln d}{p_*\, p\, N_0} + O(\eta).
\end{equation}

\medskip\noindent\emph{Normalization and greedy induction for all $n \ge 1$.}
Let $\ell := 1 - \E_{i \in I}[\Prb(W_i \mid W_C)] = 1 - \frac{1}{N_0}\sum_{i \in I} \frac{\E[W_{C \cup \{i\}}]}{p}$ be the average conditional loss on $I$. Let $\{E^{(j)}_{i, a_j}\}_{a_j \in A_j}$ denote player~$j$'s coordinate-$i$ answer-register readout PVM (completing any blank projection onto a fixed answer). Notice that on every $(i, x) \in I \times S$, the block-diagonal commuting measurements $M^{(j)}_{i, a_j \mid x_j; \omega} := U_j(x_j; \omega) E^{(j)}_{i, a_j} U_j(x_j; \omega)^*$ acting on the normalized unit vector $z_i(\calP) := c_i(\calP) / \|c_i(\calP)\|$ (taking any unit vector if $c_i(\calP) = 0$) form a valid commuting-operator strategy for $G_{\calP}$ with rotated winning operators $W_i(x) := \sum_{a \in A} V(x, a)\prod_{j=1}^k M^{(j)}_{i, a_j \mid x_j}$, whose winning probability on $G_{\calP}$ is at most $\wco(G_{\calP})$.
For each $(i, \calP)$, orthogonality $\E_{x \sim \mu(\cdot \mid \calP)}[r_{i, x} - c_i(\calP)] = 0$ gives $\E[\|r_{i,x} - z_i(\calP)\|^2] = \E[\|r_{i,x} - c_i(\calP)\|^2] + (1 - \|c_i(\calP)\|)^2$; since $|1 - \|c\|| \le \E[|\|r\| - 1|] + \E[\|r - c\|]$ implies $(1 - \|c\|)^2 \le 2\E[(\|r\| - 1)^2] + 2\E[\|r - c\|^2]$, we obtain $\E_{i,x}\|r_{i,x} - z_i(\calP(x))\|^2 \le 3\E_{i,x}\|r_{i,x} - c_i(\calP(x))\|^2 + 2\E_{i,x}(\|r_{i,x}\| - 1)^2$.
Moreover, for any probabilistic verifier $V \in [0,1]$, writing $w(x_{[n]}) := \langle \psi, W_C(x_{[n]})\psi\rangle \in [0,1]$ and $\nu_{W_C}(x_{[n]}) := \mu^{\otimes n}(x_{[n]}) w(x_{[n]})/p$ gives $\|r_{i,x}\|^2 = \nu_{W_C}(X_i = x)/\mu(x)$ and $D_{\mathrm{KL}}(\nu_{W_C} \| \mu^{\otimes n}) = \frac{1}{p}\E_{\mu^{\otimes n}}[w \ln w] + \ln(1/p) \le \ln(1/p)$ (since $w \ln w \le 0$ on $[0,1]$); combining $\sum_x \mu(x)(\sqrt{\nu(x)/\mu(x)} - 1)^2 \le D_{\mathrm{KL}}(\nu \| \mu)$ with chain-rule subadditivity over $i \in I$ yields $\E_{i,x}(\|r_{i,x}\| - 1)^2 \le \frac{\ln(1/p)}{N_0}$ (extending~\cite[(4.13) and \S4.5]{PengWu2027LocId} directly to probabilistic verifiers).
Applying the positive contractions $A_{i, x} := \sqrt{I - W_i(x)}$ (for which $\E_{i,x}\|A_{i,x} z_i(\calP(x))\|^2 \ge e_{\mathrm{pc}}$ and $\E_{i,x}\|A_{i,x} r_{i,x}\|^2 = \ell$) together with this norm bound and~\eqref{eq:center-var} via the $L^2$ triangle inequality, and letting $\eta_j \downarrow 0$, yields
\begin{equation}
\label{eq:loss-step}
  \sqrt{e_{\mathrm{pc}}} \;\le\; \sqrt{\ell} + \sqrt{\frac{3 k^2 (|X_{\max}| - 1) m \ln d}{p_*\, p\, N_0} + \frac{2 \ln(1/p)}{N_0}}.
\end{equation}
Set $t := \lceil \frac{4}{e_{\mathrm{pc}}} \ln(en) \rceil$ and $p_{\mathrm{thr}} := \bigl(\frac{192 k^2 (|X_{\max}| - 1)\ln d}{e_{\mathrm{pc}}^2 p_*} + \frac{64}{e_{\mathrm{pc}}}\bigr)\frac{\ln(en)}{n}$. If $p_{\mathrm{thr}} \ge 1$, the theorem is trivial. Otherwise $p_{\mathrm{thr}} < 1$, which implies $t < n/2$ (since $\frac{64}{e_{\mathrm{pc}}}\frac{\ln(en)}{n} < 1 \implies \frac{4}{e_{\mathrm{pc}}}\ln(en) < \frac{n}{16}$), so for every $0 \le m < t$ we have $N_0 = n - m > n/2$.
Suppose for contradiction that $\E[W_{[n]}] > p_{\mathrm{thr}}$. Build $C_0 = \emptyset \subset C_1 \subset \cdots \subset C_t$ greedily by choosing $i_{m+1} \in [n] \setminus C_m$ to minimize $\E[W_{C_m \cup \{i\}}] / \E[W_{C_m}]$. At each step $0 \le m < t$, we have $p_m := \E[W_{C_m}] \ge \E[W_{[n]}] > p_{\mathrm{thr}}$. Since $m < t \le \frac{4}{e_{\mathrm{pc}}}\ln(en) + 1 \le \frac{5}{e_{\mathrm{pc}}}\ln(en)$ (as $\ln(en) \ge 1$ and $e_{\mathrm{pc}} \le 1$) and $N_0 > n/2$, we bound both terms inside the square root of~\eqref{eq:loss-step}:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item First,
  \[
    \frac{3 k^2 (|X_{\max}|-1) m \ln d}{p_*\, p_m\, N_0}
    \;\le\; \frac{30 k^2 (|X_{\max}|-1)\ln d}{e_{\mathrm{pc}}\, p_*}\cdot \frac{\ln(en)}{n\, p_{\mathrm{thr}}}
    \;\le\; \frac{30}{192} e_{\mathrm{pc}} \;=\; \frac{5}{32} e_{\mathrm{pc}}.
  \]
\item Second, since $p_{\mathrm{thr}} \ge \frac{64}{e_{\mathrm{pc}}}\frac{\ln(en)}{n} > \frac{1}{n}$, we have $\ln(1/p_m) < \ln(1/p_{\mathrm{thr}}) < \ln n < \ln(en)$, so
  \[
    \frac{2\ln(1/p_m)}{N_0} \;<\; \frac{4\ln(en)}{n} \;\le\; \frac{4}{64} e_{\mathrm{pc}} \;=\; \frac{2}{32} e_{\mathrm{pc}}.
  \]
\end{itemize}
Their sum is strictly less than $\frac{7}{32} e_{\mathrm{pc}} < \frac{1}{4} e_{\mathrm{pc}}$, so~\eqref{eq:loss-step} forces $\sqrt{\ell_m} > \sqrt{e_{\mathrm{pc}}} - \frac{1}{2}\sqrt{e_{\mathrm{pc}}} = \frac{1}{2}\sqrt{e_{\mathrm{pc}}}$, hence $\ell_m > \frac{1}{4} e_{\mathrm{pc}}$ at every step $0 \le m < t$.
Multiplying across $m = 0, \dots, t-1$ yields
\[
  p_{\mathrm{thr}} \;<\; \E[W_{[n]}] \;\le\; \E[W_{C_t}] \;\le\; \left(1 - \frac{e_{\mathrm{pc}}}{4}\right)^t \;\le\; e^{-\frac{e_{\mathrm{pc}}}{4} t} \;\le\; \frac{1}{en} \;<\; p_{\mathrm{thr}},
\]
a contradiction (since $p_{\mathrm{thr}} \ge \frac{64}{e_{\mathrm{pc}}}\frac{\ln(en)}{n} > \frac{1}{en}$). Thus $\wco(G^{\otimes n}) \le \min\{1, p_{\mathrm{thr}}\}$ for all $n \ge 1$.
\end{proof}

\begin{corollary}[One-Disconnected-Player Cloning Extension]
\label{cor:one-disconnected}
Let $G$ be any finite $k$-player deterministic game ($k \ge 3$) with $\wco(G) < 1$ such that for some player $j \in [k]$, (i) $G$ is \emph{forced-reply} in player~$j$ (for every $x \in S$ and $a_{-j} \in A_{-j}$, at most one $a_j \in A_j$ satisfies $V(x; a_j, a_{-j}) = 1$), and (ii) the projected graphs $H_G^\ell$ are connected for all $\ell \ne j$. Then the $1$-step Tomita--Takesaki cloned game $G_j^{(1)}$~\cite[Lemma~2]{PengWu2027Parity} is playerwise connected with $\wco(G_j^{(1)}) < 1$, and
\[
  \wco(G^{\otimes n}) \;\le\; \sqrt{\wco\bigl((G_j^{(1)})^{\otimes n}\bigr)} \;\le\; O_G\!\left(\sqrt{\frac{\ln(en)}{n}}\right) \qquad (\forall n \ge 1).
\]
\end{corollary}

\begin{proof}
Every edge $b \sim b'$ in $H_G^\ell$ ($\ell \ne j$) witnessed by $(x_j, y)$ lifts to an edge in $H_{G_j^{(1)}}^\ell$ by setting Copy~2's questions to $x'_{-j} = (b, y)$ (and symmetrically for Copy~2 player $\ell'$), so $G_j^{(1)}$ is playerwise connected.
To see $\wco(G_j^{(1)}) < 1$, suppose a commuting strategy $(\calH, \Omega, E^{(\ell)}, E^{(\ell')})$ won $G_j^{(1)}$ with probability~$1$. For each supported $x_j \in X_j^0$, pick one supported $x'_{-j}(x_j)$ with $(x_j, x'_{-j}(x_j)) \in S$, and define inside $\bigvee_{\ell \ne j} M_{\ell'} \subseteq (\bigvee_{\ell \ne j} M_\ell)'$:
\[
  E^{(j)}_{a_j \mid x_j} \;:=\; \sum_{\substack{a'_{-j} \in A_{-j} \\ V(x_j, x'_{-j}(x_j);\, a_j, a'_{-j}) = 1}} \prod_{\ell \ne j} E^{(\ell')}_{a'_\ell \mid x'_\ell(x_j)}.
\]
By forced-reply uniqueness of $a_j$, these positive operators sum to $\le I$ (complete any residual mass arbitrarily) and commute with $\bigvee_{\ell \ne j} M_\ell$. Winning $G_j^{(1)}$ on $((x_j, x_{-j}), (x_j, x'_{-j}(x_j)))$ with probability~$1$ implies that $(E^{(j)}, \{E^{(\ell)}\}_{\ell \ne j})$ wins $G$ with probability~$1$, contradicting $\wco(G) < 1$. Applying~\cite[Lemma~2]{PengWu2027Parity} and Theorem~\ref{thm:playerwise} (viewing $G_j^{(1)}$ as a probabilistic-verifier game on $X_{-j} \times X_{-j}$ by averaging over the hidden question $x_j$) completes the proof.
\end{proof}
\section{Universal Consistency Lifts, Anchored Cloning, and Bijection-Anchored Games}
\label{sec:anchored}

\subsection{Universal Exponential Decay for Consistency Lifts \texorpdfstring{$D_m G$}{Dm G}}

For a finite $k$-player deterministic game $G = (X, A, \mu, V)$ and an integer $m \ge 1$, the \emph{$m$-copy consistency lift} $D_m G$ is the $km$-player game in which each player $j \in [k]$ is replaced by $m$ mutually commuting devices $j_1, \dots, j_m$ that all receive the same question $x_j$ (for $x \sim \mu$) and win if and only if all $m$ devices of each player~$j$ output the same answer $a_j$ and $V(x; a_1, \dots, a_k) = 1$~\cite{PengWu2026WP}.

\begin{theorem}[Universal Consistency-Lift Exponential Parallel Repetition]
\label{thm:universal-Dm}
For \emph{every} finite $k$-player deterministic game $G = (X, A, \mu, V)$ ($k \ge 2$, arbitrary finite alphabets and positive weights) with $\wcl(G) < 1$, there exist $m = m(G) \ge 1$ and $c = c(G) > 0$ such that for every $n \ge 1$ (over arbitrary Type~I, II, and~III von Neumann algebras),
\[
  \wco\bigl((D_m G)^{\otimes n}\bigr) \;\le\; e^{-cn}.
\]
\end{theorem}

\begin{proof}
If $G$ already contains a supported question with no winning answer (of mass $\alpha_* > 0$), then $m = 1$ gives $\wco(G^{\otimes n}) \le (1 - \alpha_*)^n \le e^{-\alpha_* n}$ immediately. Otherwise, recall the classical player-cloning framework of~\cite[Definition~3.1, Proposition~3.3, and Lemmas~3.5--3.6]{Mittal2026}. Given a game $H$, a subset $J$ of its players, and an integer $L \ge 1$, the cloned game $D_J^{(L)}(H)$ consists of $L$ copies of each player of $H$: the referee samples a question tuple on $J$, draws $L$ conditionally independent questions of $H$ agreeing with that tuple on $J$, and accepts if and only if every copy wins $H$ and all $L$ copies give identical answers on $J$. Any finite composition $\mathcal{T}$ of such steps produces a game $\mathcal{T}(G)$ with copies indexed by $[T]$ whose support and winning condition are determined by its induced pairwise player-agreement relations. Given $\mathcal{T}$ and $N \ge 1$, the $N$-dimensional grid game $\mathcal{T}^N(G)$ (copies indexed by $[T]^N$,~\cite[Lemma~3.6]{Mittal2026}) is defined inductively by setting $\mathcal{T}^1 = \mathcal{T}$ and forming $\mathcal{T}^N$ from $\mathcal{T}^{N-1}(G)$ by applying the steps of $\mathcal{T}$ with each existing $[T]^{N-1}$-bundle of copies of a player $i \in [k]$ treated as a single player, so that a tuple on $[T]^N$ satisfies the agreements of $\mathcal{T}^N$ if and only if its restriction to every axis line of $[T]^N$ satisfies those of $\mathcal{T}$. Starting from $D_\emptyset^{(T_0)}(G)$ ($T_0 := |\supp(\mu)|$),~\cite[Proposition~3.3]{Mittal2026} eliminates player--question consistency pairs $(i, u)$ one by one via~\cite[Lemma~3.5]{Mittal2026}: if $m \ge 2$ coordinates $x_1, \dots, x_m$ of a supported question $y = (x_1, \dots, x_T)$ of $\mathcal{T}(G)$ send $u$ to player~$i$, one takes $N = \mathrm{HJ}(m, |A_i|)$ and sets $\mathcal{T}'(G) := D_J^{(N)}(\mathcal{T}^N(G))$, where $J$ consists of the copy of player~$i$ at every grid point in $[m]^N \subseteq [T]^N$. Since $\wcl(G) < 1$, this yields a finite sequence of $s \ge 1$ cloning steps $D_{J_1}^{(L_1)}, \dots, D_{J_s}^{(L_s)}$ (omitting trivial $L_t = 1$ steps, so every $L_t \ge 2$) mapping $G = H_0 \to H_1 \to \cdots \to H_s = \mathcal{T}(G)$ such that $H_s$ contains a supported question $y^*$ (of probability $\alpha_* \in (0, 1]$) with no winning answer.

Represent each intermediate game $H_t$ by its set $V_t$ of \emph{player-agreement equivalence classes} (merging copies of an original player $i \in [k]$ that are required to share both question and answer). We verify directly from the specification above that every cloning step in~\cite[Proposition~3.3]{Mittal2026} takes the shared subset $J_{t+1}$ to be a \emph{union of whole equivalence classes} of $V_t$:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item In the initial step $D_\emptyset^{(T_0)}(G)$, $J = \emptyset$.
\item In the inductive grid-game construction $\mathcal{T}^N(G)$ of~\cite[Lemma~3.6]{Mittal2026}, if the inner agreement equivalence classes are $C$ and the current outer agreement classes are $D$, the lifted agreement classes are precisely the Cartesian products $C \times D$; each lifted shared set $J'$ is a union of whole outer-player bundles, hence a union of whole product equivalence classes.
\item In the pair-dropping step $D_J^{(N)}(\mathcal{T}^N(G))$ of~\cite[Lemma~3.5]{Mittal2026}, $J$ consists of player~$i$ at every grid point in $[m]^N \subseteq [T]^N$, where $x_1, \dots, x_m$ are precisely the coordinates of the supported question $y = (x_1, \dots, x_T)$ of $\mathcal{T}(G)$ that give question $u$ to player~$i$. Because $y$ is supported in $\mathcal{T}(G)$, any two indices in the same player-$i$ equivalence class of $\mathcal{T}(G)$ receive the same question for player~$i$, so every player-$i$ equivalence class $C$ of $\mathcal{T}(G)$ satisfies either $C \subseteq [m]$ or $C \subseteq [T] \setminus [m]$. Since the player-$i$ equivalence classes of $\mathcal{T}^N(G)$ are precisely the Cartesian products $C_1 \times \cdots \times C_N$ (by~\cite[Lemma~3.6]{Mittal2026}), each is either contained in $[m]^N$ (when every $C_r \subseteq [m]$) or disjoint from $[m]^N$ (when some $C_r \subseteq [T] \setminus [m]$). Thus $J$ is a union of whole equivalence classes.
\end{itemize}

Now put $m := \prod_{t=1}^s L_t$ and $m_t := \prod_{u=t+1}^s L_u$ (so $m_0 = m$ and $m_s = 1$). At step $t \to t+1$, start from $D_{m_t} H_t$ (in which each equivalence class $v \in V_t$ has $m_t$ commuting devices). For each shared class $v \in J_{t+1}$, keep $m_{t+1}$ devices and discard the remaining $(L_{t+1} - 1) m_{t+1}$ devices (dropping their consistency constraints, which can only increase the commuting-operator winning probability), and partition the $m_t = L_{t+1} m_{t+1}$ devices of each unshared class $v \in V_t \setminus J_{t+1}$ into $L_{t+1}$ disjoint groups of $m_{t+1}$ devices. By Peng--Wu's operator harmonic--geometric mean conditional gluing~\cite[Lemma~1]{PengWu2026WP} (valid in arbitrary Type~I/II/III von Neumann algebras),
\[
  \wco\bigl((D_{m_{t+1}} H_{t+1})^{\otimes n}\bigr) \;\ge\; \wco\bigl((D_{m_t} H_t)^{\otimes n}\bigr)^{L_{t+1}} \qquad (\forall n \ge 1).
\]
At $t = s$, $D_1 H_s = H_s$ has a supported unwinnable question of mass $\alpha_* \in (0, 1]$, so $\wco(H_s^{\otimes n}) \le (1 - \alpha_*)^n \le e^{-\alpha_* n}$. Unrolling the $s$ inequalities yields $\wco((D_m G)^{\otimes n}) \le e^{-cn}$ for $c = \alpha_*/m > 0$.
\end{proof}

\subsection{The Anchored Cloning Lemma}

Standard Tomita--Takesaki player cloning~\cite[Lemma~2]{PengWu2027Parity} requires player~$j$ to be forced-reply on \emph{every} supported challenge, because any non-unique answer introduces a multiplicity factor $K = |A_j|$ per coordinate. Our next lemma removes global forced-reply whenever player~$j$ admits a \emph{covering anchor subset} $\calA \subseteq \calE$ on which player~$j$ is forced-reply: placing weight $1 - \varepsilon$ on $\calA$ suppresses non-anchor multiplicity to $O(\varepsilon^2)$ per coordinate, which is overwhelmed by linear $\Omega(\varepsilon)$ exponential decay of the anchored-cloned game (Figure~\ref{fig:anchored-cloning}). Unlike anchoring transformations that alter the base game by adding dummy questions~\cite{BVY22}, Anchored Cloning operates on an unmodified game $G$ using a pre-existing anchor subset $\calA \subseteq \calE$.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{fig4_anchored_cloning.pdf}
\caption{Schematic scaling mechanism of Anchored Cloning (Lemma~\ref{lem:anchored-cloning}, shown with normalized decay slope $a = 1$ and illustrative quadratic cost $6\varepsilon^2$, crossover $\varepsilon_* = 1/6$). Reweighting $\widetilde{G}_\varepsilon = (1-\varepsilon)\calA + \varepsilon G$ makes double-base answer multiplicity enter at quadratic order $O_K(\varepsilon^2)$, which is strictly overwhelmed by the linear $\Omega(\varepsilon)$ exponential decay of the anchored-cloned game $G_{j,\calA}^{(1)}$ for all sufficiently small $\varepsilon \in (0, \varepsilon_*)$.}
\label{fig:anchored-cloning}
\end{figure}

\begin{lemma}[Anchored Tomita--Takesaki Cloning Lemma]
\label{lem:anchored-cloning}
Let $G = (\calE, q, A_1 \times \cdots \times A_k, \mu, V)$ be any finite $k$-player deterministic game ($k \ge 2$). Fix a player $j \in [k]$ and an anchor subset $\calA \subseteq \calE$ such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item \emph{(Forced-reply on anchors):} For every $e \in \calA$ and every $a_{-j} \in A_{-j}$, there is at most one $a_j \in A_j$ with $V(e; a_j, a_{-j}) = 1$; and
\item \emph{(Full question coverage of player~$j$):} For every $x \in X_j$, there exists $e \in \calA$ with $q_j(e) = x$.
\end{enumerate}
Let $G_{j, \calA}^{(1)}$ be the $(2k-2)$-player deterministic game on challenge set
\[
  \calE' \;:=\; \bigl\{(e^{(1)}, e^{(2)}) \in \calE^2 : q_j(e^{(1)}) = q_j(e^{(2)}) \text{ and } \{e^{(1)}, e^{(2)}\} \cap \calA \ne \emptyset\bigr\}
\]
(under any fixed positive law $\mu'$ on $\calE'$), where Copy~$1$ receives $q_{-j}(e^{(1)})$, Copy~$2$ receives $q_{-j}(e^{(2)})$, and $V'((e^{(1)}, e^{(2)}); a_{-j}^{(1)}, a_{-j}^{(2)}) = \id[\exists a_j \in A_j : V(e^{(1)}; a_j, a_{-j}^{(1)}) = V(e^{(2)}; a_j, a_{-j}^{(2)}) = 1]$.
If $\wco((G_{j, \calA}^{(1)})^{\otimes n}) \le \rho^n$ for some $\rho \in (0, 1)$ and all $n \ge 1$, then there exists $c = c(G, \calA, \rho) > 0$ such that
\[
  \wco(G^{\otimes n}) \;\le\; e^{-cn} \qquad (\forall n \ge 1).
\]
\end{lemma}

\begin{proof}
If $|A_j| = 1$, then $G$ is forced-reply on all of $\calE$, so~\cite[Lemma~2]{PengWu2027Parity} gives $\wco(G^{\otimes n})^2 \le \wco((G_j^{(1)})^{\otimes n})$, and mixture coupling onto $\calE' \subseteq \supp(G_j^{(1)})$ immediately yields exponential decay; if $|\calE| = 1$, then $\calA = \calE$ and the same argument applies. Otherwise set $K := |A_j| \ge 2$, $p_* := \min_{e \in \calE} \mu(e) \in (0, 1)$, and $M_{\calA} := |\calA| \ge 1$.
For $\varepsilon \in (0, 1/2)$, define the tagged game $\widetilde{G}_\varepsilon$ on $(\{\mathrm{anc}\} \times \calA) \sqcup (\{\mathrm{base}\} \times \calE)$ with distribution
\[
  \widetilde{\mu}_\varepsilon(\mathrm{anc}, e) \;=\; \frac{1 - \varepsilon}{M_{\calA}}, \qquad
  \widetilde{\mu}_\varepsilon(\mathrm{base}, e) \;=\; \varepsilon\, \mu(e),
\]
carrying the same questions $q$ and predicate $V$, whose marginal on $\calE$ is $\widetilde{\nu}_\varepsilon(e) := \frac{1-\varepsilon}{M_{\calA}}\id_{e \in \calA} + \varepsilon\mu(e)$. Since $\mu(e) \ge p_* \ge p_* \widetilde{\nu}_\varepsilon(e)$, mixture coupling yields $\wco(G^{\otimes n}) \le \E_{S \sim \Bin(n, p_*)}[\wco(\widetilde{G}_\varepsilon^{\otimes S})]$.

Let $H_\varepsilon := (\widetilde{G}_\varepsilon)_j^{(1)}$ be the $1$-step conditional resampling of $\widetilde{G}_\varepsilon$ across $q_j$. By coverage~(ii), $\Prb_{\widetilde{G}_\varepsilon}(q_j = x) \ge \frac{1-\varepsilon}{M_{\calA}} \ge \frac{1}{2 M_{\calA}}$ for every $x \in X_j^0$, so
\[
  \Prb_{\widetilde{G}_\varepsilon}(\mathrm{base} \mid q_j = x) \;\le\; 2 M_{\calA} \varepsilon \;=:\; C\varepsilon,
\]
and hence the probability that \emph{both} conditionally independent legs of $H_\varepsilon$ carry tag $\mathrm{base}$ is
\[
  q_{\mathrm{bb}} \;:=\; \Prb_{H_\varepsilon}(\mathrm{base}, \mathrm{base}) \;\le\; C^2 \varepsilon^2.
\]
Meanwhile, mapping each $(e^{(1)}, e^{(2)}) \in \calE'$ to its canonical tagged representative in $H_\varepsilon$ (using tag $\mathrm{anc}$ on every leg lying in $\calA$ and tag $\mathrm{base}$ on any leg in $\calE \setminus \calA$) produces pairwise distinct challenges in $H_\varepsilon$, each having probability at least
\[
  \min\left\{\frac{(1-\varepsilon)^2}{M_{\calA}^2},\; \frac{(1-\varepsilon)\varepsilon p_*}{M_{\calA}}\right\} \;\ge\; \min\left\{\frac{1}{4 M_{\calA}^2},\; \frac{p_* \varepsilon}{2 M_{\calA}}\right\} \;\ge\; \lambda_0 \varepsilon
  \qquad \left(\lambda_0 := \frac{p_*}{2 M_{\calA}^2}\right)
\]
for every $\varepsilon \in (0, 1/2)$ (since $p_* \le 1$, $\varepsilon < 1/2$, and $M_{\calA} \ge 1$). Because $|\calE'| \ge 1$ and $\mu' = \Unif(\calE')$, each canonical tagged representative satisfies $\Prb_{H_\varepsilon}(\mathrm{rep}(e')) \ge \lambda_0\varepsilon = (|\calE'|\lambda_0\varepsilon)\mu'(e') \ge (\lambda_0\varepsilon)\mu'(e')$ with $\lambda_0\varepsilon \in (0, 1/4)$; mixture coupling on $H_\varepsilon$ against $G_{j, \calA}^{(1)}$ (any other positive law $\mu'$ rescales $\lambda_0$ by a constant) therefore gives
\[
  \wco(H_\varepsilon^{\otimes n}) \;\le\; \E_{S \sim \Bin(n, \lambda_0 \varepsilon)}\bigl[\rho^S\bigr] \;=\; (1 - \lambda_0 \varepsilon + \lambda_0 \varepsilon \rho)^n \;\le\; e^{-a\varepsilon n}, \qquad a := \lambda_0 (1 - \rho) > 0.
\]

Now apply the Cauchy--Schwarz Tomita--Takesaki cloning argument of~\cite[Lemma~2 and Appendix~A]{PengWu2027Parity} to $\widetilde{G}_\varepsilon^{\otimes n}$ eliminating player~$j$. In each coordinate $\ell \in [n]$, the answer multiplicity $m_\ell = \sum_{a_j} V(\tilde{e}_\ell^{(1)}; a_j, a_{-j,\ell}^{(1)}) V(\tilde{e}_\ell^{(2)}; a_j, a_{-j,\ell}^{(2)})$ satisfies $m_\ell \le W_{H_\varepsilon, \ell}$ whenever either leg carries tag $\mathrm{anc}$ (by forced-reply~(i)), and $m_\ell \le K \cdot W_{H_\varepsilon, \ell}$ only when both legs carry tag $\mathrm{base}$. Letting $N_{\mathrm{bb}} \sim \Bin(n, q_{\mathrm{bb}})$ count $(\mathrm{base}, \mathrm{base})$ coordinates, for any $\beta > 0$ and $\theta > 0$:
\begin{align*}
  \wco(\widetilde{G}_\varepsilon^{\otimes n})^2
  &\;\le\; \E\bigl[K^{N_{\mathrm{bb}}}\, \id_{N_{\mathrm{bb}} > \beta \varepsilon n}\bigr] + K^{\beta \varepsilon n}\, \wco(H_\varepsilon^{\otimes n}) \\
  &\;\le\; e^{-\theta \beta \varepsilon n}\, \E\bigl[(K e^\theta)^{N_{\mathrm{bb}}}\bigr] + e^{(\beta \ln K - a)\varepsilon n}.
\end{align*}
Set $\beta := \frac{a}{2\ln K}$ (independent of $\varepsilon$) and choose $\varepsilon \in (0, 1/2)$ small enough that $e^\theta := \frac{\beta}{K C^2 \varepsilon} \ge e$ and $\beta \ln\frac{\beta}{e K C^2 \varepsilon} \ge \frac{a}{2}$. Using $\E[(K e^\theta)^{N_{\mathrm{bb}}}] = (1 - q_{\mathrm{bb}} + q_{\mathrm{bb}} K e^\theta)^n \le e^{n q_{\mathrm{bb}} K e^\theta} \le e^{\beta \varepsilon n}$, we obtain
\[
  \wco(\widetilde{G}_\varepsilon^{\otimes n})^2 \;\le\; e^{-(\theta - 1)\beta \varepsilon n} + e^{-\frac{a}{2}\varepsilon n} \;\le\; 2 e^{-\frac{a}{2}\varepsilon n}.
\]
Hence $\wco(\widetilde{G}_\varepsilon^{\otimes n}) \le \sqrt{2}\, e^{-\frac{a}{4}\varepsilon n}$ for all $n \ge 1$, so $\wco(G^{\otimes n}) \le \sqrt{2}\, e^{-c n}$ with $c := -\ln(1 - p_* + p_* e^{-\frac{a}{4}\varepsilon}) > 0$. By supermultiplicativity~\cite[\S1.3]{PengWu2027Parity} (applying this bound to $G^{\otimes rn}$, taking $r$-th roots, and letting $r \to \infty$), the prefactor $\sqrt{2}$ vanishes to give $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{proof}

\begin{lemma}[Exact Converse for Anchored Cloning]
\label{lem:anchored-converse}
Under hypotheses~\textup{(i)} and~\textup{(ii)} of Lemma~\ref{lem:anchored-cloning} alone, choose for each $x \in X_j^0$ one anchor $e^*(x) \in \calA$ with $q_j(e^*(x)) = x$, and let $\calE'_{\min} := \{(e, e^*(q_j(e))) : e \in \calE\} \subseteq \calE'$. Then
\[
  \wco\bigl(G_{j, \calA}^{(1)}\big|_{\calE'_{\min}}\bigr) = 1 \;\Longleftrightarrow\; \wco\bigl(G_{j, \calA}^{(1)}\bigr) = 1 \;\Longleftrightarrow\; \wco(G) = 1.
\]
Moreover, the same equivalences hold after merging all Copy-$2$ players into a single player $P'$ (whose algebra is $\bigvee_{\ell \ne j} M_{\ell'}$).
\end{lemma}

\begin{proof}
Suppose first that $\wco(G) = 1$. If $K = |A_j| = 1$ or $|\calE| = 1$, then $G$ is forced-reply on all of $\calE$, so~\cite[Lemma~2]{PengWu2027Parity} gives $1 = \wco(G)^2 \le \wco(G_j^{(1)})$, forcing $\wco(G_{j,\calA}^{(1)}) = 1$ directly. Otherwise (using the uniform constants $p_* = \min_{e \in \calE} \mu(e) > 0$, $M_{\calA} = |\calA| \ge 1$, $C = 2M_{\calA}$, and $\lambda_0 = \frac{p_*}{2M_{\calA}^2}$ from Lemma~\ref{lem:anchored-cloning}), the exact same perfect strategy gives $\wco(\widetilde{G}_\varepsilon) = 1$ for every $\varepsilon \in (0, 1/2)$. Applying the length-$1$ common-reply-count bound from the proof of Lemma~\ref{lem:anchored-cloning} ($m_1 \le W_{H_\varepsilon}$ outside $(\mathrm{base}, \mathrm{base})$ and $m_1 \le K$ on $(\mathrm{base}, \mathrm{base})$) yields
\[
  1 \;=\; \wco(\widetilde{G}_\varepsilon)^2 \;\le\; \wco(H_\varepsilon) + (K - 1) q_{\mathrm{bb}}
  \;\le\; 1 - \lambda_0 \varepsilon\bigl(1 - \wco(G_{j,\calA}^{(1)})\bigr) + (K - 1) C^2 \varepsilon^2.
\]
Dividing by $\varepsilon > 0$ and sending $\varepsilon \downarrow 0$ forces $\wco(G_{j,\calA}^{(1)}) = 1$, and hence also $\wco(G_{j,\calA}^{(1)}|_{\calE'_{\min}}) = 1$ (and trivially for the merged Copy-$2$ version, which only enlarges the strategy set).

Conversely, given a perfect commuting-operator strategy for $G_{j,\calA}^{(1)}|_{\calE'_{\min}}$ (even with Copy-$2$ merged into a single player $P'$ with algebra $M_{P'} \subseteq (\bigvee_{\ell \ne j} M_\ell)'$), define player~$j$'s sub-POVM inside $M_{P'}$ by
\[
  E^{(j)}_{a_j \mid x} \;:=\; \sum_{\substack{a'_{-j} \in A_{-j} \\ V(e^*(x);\, a_j, a'_{-j}) = 1}} E^{(P')}_{a'_{-j} \mid q_{-j}(e^*(x))}
\]
(well-defined by forced-reply on $e^*(x) \in \calA$; complete any residual mass arbitrarily). Winning $(e, e^*(q_j(e)))$ with probability~$1$ forces the unique $a_j$ compatible with $a'_{-j}$ on $e^*(q_j(e))$ to also satisfy $V(e; a_j, a_{-j}) = 1$, winning $G$ with probability~$1$.
\end{proof}

\subsection{Bijection-Anchored and Synchronous-Diagonal \texorpdfstring{$k$}{k}-Player Games}

\begin{theorem}[Covering Bijection-Anchored and Synchronous-Diagonal $k$-Player Games]
\label{thm:bijection-anchored}
Let $G = (X_1 \times \cdots \times X_k,\, A_1 \times \cdots \times A_k,\, \mu,\, V_{\mathrm{pred}})$ be \emph{any} finite $k$-player game ($k \ge 3$) with arbitrary (possibly distinct) finite question and answer alphabets $X_j, A_j$, arbitrary positive law $\mu$, and arbitrary deterministic or probabilistic verifier $V_{\mathrm{pred}} : X \times A \to [0,1]$.
Suppose that the threshold predicate $\overline{V} = \id_{V_{\mathrm{pred}} = 1}$ admits a subset $\calD \subseteq \supp(\mu)$ of \emph{bijection-anchor queries} such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item On every $d \in \calD$, the accepting set $\{(a_1, \dots, a_k) : \overline{V}(d; a) = 1\}$ is a partial matching
  \[
    \bigl\{(a_1, \sigma_{2, d}(a_1), \dots, \sigma_{k, d}(a_1)) : a_1 \in S_d\bigr\}
  \]
  in which \emph{each single player's answer uniquely determines all $k - 1$ other players' answers}; and
\item $\calD$ covers every local question: for every $j \in [k]$ and $x_j \in X_j$, there exists $d \in \calD$ with $d_j = x_j$.
\end{enumerate}
(In particular, this includes every \emph{synchronous-diagonal} $k$-player game with $X_j = V$, $A_j = \Gamma$, and $\calD = \{(v, \dots, v) : v \in V\}$ enforcing $a_1 = \cdots = a_k$.) Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{(Exact perfection dichotomy):} $\wco(G) = 1 \iff \wcl(G) = 1$.
\item \emph{(Unconditional exponential parallel repetition):} Whenever $\wco(G) < 1$, there exists $c = c(G) > 0$ such that
\[
  \wco(G^{\otimes n}) \;\le\; e^{-cn} \qquad (\forall n \ge 1)
\]
over arbitrary Type~I, II, and~III von Neumann algebras.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:prob-reduction}, it suffices to prove~(1) and~(2) for the deterministic threshold game $G(\overline{V})$, which we still denote by $G$.

\medskip\noindent\textbf{Proof of~(1).}
Assume $\wco(G) = 1$, and fix a perfect commuting PVM strategy $(\calH, \Omega, \{E^{(j)}_{a \mid x}\})$; replace each $M_j$ by the von Neumann algebra generated by player~$j$'s measurement projections $\{E^{(j)}_{a \mid x}\}$ (which remain mutually commuting across $j \in [k]$). By~(i) and~(ii), for every projection $P = E^{(1)}_{a \mid x} \in M_1$ there exist projections (or $0$) $Q \in M_2$ and $R \in M_3$ (matching $P$ along a bijection-anchor query $d \in \calD$ with $d_1 = x$) such that $P\Omega = Q\Omega = R\Omega$.
Consequently, for any two generators $P, P' \in M_1$ with $P'\Omega = Q'\Omega$ ($Q' \in M_2$) and $P\Omega = R\Omega$ ($R \in M_3$), using mutual commutativity of $M_1, M_2, M_3$,
\[
  P P'\Omega \;=\; P Q'\Omega \;=\; Q' P\Omega \;=\; Q' R\Omega \;=\; R Q'\Omega \;=\; R P'\Omega \;=\; P' R\Omega \;=\; P' P\Omega.
\]
By induction on word length, every word $X \in M_1$ has elements $Y \in M_2$ and $Z \in M_3$ with $X\Omega = Y\Omega = Z\Omega$: indeed, for any generator $P \in M_1$ with $P\Omega = Q\Omega = R\Omega$,
\[
  P X\Omega \;=\; P Y\Omega \;=\; Y P\Omega \;=\; Y R\Omega \;=\; R Y\Omega \;=\; R Z\Omega \in M_3\Omega,
\]
and symmetrically $P X\Omega = P Z\Omega = Z P\Omega = Z Q\Omega = Q Z\Omega = Q Y\Omega \in M_2\Omega$.
Therefore, for any generators $P, P' \in M_1$ and any word $X \in M_1$ (with $X\Omega = Y\Omega$, $Y \in M_2$),
\[
  P P' X\Omega \;=\; P P' Y\Omega \;=\; Y P P'\Omega \;=\; Y P' P\Omega \;=\; P' P Y\Omega \;=\; P' P X\Omega.
\]
Moreover, for any player $j \ge 2$ and any generator $E^{(j)}_{b \mid y} \in M_j$, covering~(ii) gives $E^{(j)}_{b \mid y}\Omega = P\Omega$ for some projection (or $0$, if $b$ lies outside the matching image of the chosen anchor $d \in \calD$) $P \in M_1$; choosing $\ell \in \{1, 2, 3\} \setminus \{1, j\}$ (possible since $k \ge 3$) and $W \in M_\ell$ with $X\Omega = W\Omega$ yields
\[
  E^{(j)}_{b \mid y} X\Omega \;=\; E^{(j)}_{b \mid y} W\Omega \;=\; W E^{(j)}_{b \mid y}\Omega \;=\; W P\Omega \;=\; P W\Omega \;=\; P X\Omega \in M_1\Omega.
\]
Thus the closed subspace $\calK := \overline{M_1 \Omega}$ reduces all $k$ algebras $M_1, \dots, M_k$, and (as $X_j, A_j$ are finite) the restrictions of these finitely many mutually commuting measurement projections to $\calK$ generate a single commutative finite-dimensional $C^*$-algebra. Evaluating any character in the support of $\Omega$ yields a deterministic winning strategy, proving $\wcl(G) = 1$.

\medskip\noindent\textbf{Proof of~(2).}
Since $\wco(G) < 1$, part~(1) gives $\wcl(G) < 1$. By Theorem~\ref{thm:universal-Dm}, there exist $m = m(G) \ge 1$ and $\rho \in (0,1)$ such that $\wco((D_m G)^{\otimes n}) \le \rho^n$ for all $n \ge 1$.
Put $T := k \lceil \log_2 m \rceil$. We construct a sequence of deterministic hidden-challenge games $G_0, G_1, \dots, G_T$ (starting from $G_0 = G$) where $G_t$ has $M_t = \sum_{j=1}^k m_j^{(t)}$ players partitioned into $k$ roles $R_1^{(t)}, \dots, R_k^{(t)}$ (with $m_j^{(0)} = 1$, $M_0 = k \ge 3$), together with an anchor set $\calA_t \subseteq \calE_t$ consisting of all \emph{pure-$\calD$ challenges} (all $2^t$ leaves lying in $\calD$), maintaining three inductive invariants:
\begin{enumerate}[label=(I\arabic*),leftmargin=2.2em,itemsep=1pt]
\item Every challenge $e \in \calA_t$ is a \emph{bijection-anchor} for $G_t$ (every single player's answer uniquely determines all $M_t - 1$ other players' answers), and $\calA_t$ covers every local question of every player in $G_t$.
\item Each player $\ell \in R_r^{(t)}$ ($r \in [k]$) is equipped with a deterministic question-map $f_\ell : X_r^0 \to X_{\mathrm{orig}(\ell)}^0$ (so $f_\ell(x_r)$ is always a supported local question of $\ell$ in $G_t$) and, for each $x_r \in X_r^0$, a partial bijection $g_{\ell, x_r} : A_r \rightharpoonup A_{\mathrm{orig}(\ell)}$ (with $f_\ell = \mathrm{id}, g_{\ell, x_r} = \mathrm{id}$ at $t = 0$).
\item For every base query $q = (q_1, \dots, q_k) \in \supp(G)$, there exists a distinguished challenge $e_t(q) \in \calE_t$ (pairwise distinct across $q \in \supp(G)$) such that under $e_t(q)$, each player $\ell \in R_r^{(t)}$ receives question $f_\ell(q_r)$, and a tuple of answers $\{a_\ell\}$ wins $e_t(q)$ if and only if there exists $(a_1, \dots, a_k)$ winning $q$ in $G$ such that $a_r \in \mathrm{dom}(g_{\ell, q_r})$ and $a_\ell = g_{\ell, q_r}(a_r)$ for every $r \in [k]$ and $\ell \in R_r^{(t)}$.
\end{enumerate}

At step $t \to t+1$, choose $r_t := (t \bmod k) + 1$, pick one player $p_t^* \in R_{r_t}^{(t)}$, and define $G_{t+1} := (G_t)_{p_t^*, \calA_t}^{(1)}$ (via Lemma~\ref{lem:anchored-cloning} with uniform law on $\calE_{t+1}$). Partition the $2(M_t - 1)$ players of $G_{t+1}$ by setting
\[
  R_{r_t}^{(t+1)} \;:=\; \bigl(R_{r_t}^{(t)} \setminus \{p_t^*\}\bigr) \cup \{\text{all } M_t - 1 \text{ Copy-2 players}\},
  \qquad R_j^{(t+1)} \;:=\; R_j^{(t)} \text{ (from Copy 1)} \quad (j \ne r_t).
\]
We verify all three invariants:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item (I1): A pair $(e^{(1)}, e^{(2)}) \in \calA_t^2$ sharing $q_{p_t^*}$ is bijectively locked by transitivity across $p_t^*$'s eliminated answer; coverage holds since every local question of $G_t$ is covered by $\calA_t$, and $(e, e) \in \calA_{t+1}$ for every $e \in \calA_t$.
\item (I2) \& (I3): For each $x_{r_t} \in X_{r_t}^0$, since $f_{p_t^*}(x_{r_t}) \in X_{\mathrm{orig}(p_t^*)}^0$ by~(I2), we may pick one fixed pure-$\calD$ challenge $d_t^*(x_{r_t}) \in \calA_t$ sending $f_{p_t^*}(x_{r_t})$ to $p_t^*$ (by~(I1)). For each Copy-$2$ player $\ell'$, set $f_{\ell'}(x_{r_t}) := q_{\ell'}(d_t^*(x_{r_t}))$ (supported in $G_{t+1}$, witnessed by $(d_t^*(x_{r_t}), d_t^*(x_{r_t})) \in \calA_{t+1}$) and define $g_{\ell', x_{r_t}}$ by composing $g_{p_t^*, x_{r_t}}$ with the partial bijection of $d_t^*(x_{r_t})$ from $p_t^*$ to $\ell'$. Setting $e_{t+1}(q) := (e_t(q), d_t^*(q_{r_t})) \in \calE_{t+1}$ gives pairwise distinct challenges satisfying~(I3) verbatim.
\end{itemize}

Because every role contains at least one player ($m_j^{(t)} \ge 1$), we have $M_t - m_{r_t}^{(t)} \ge k - 1 \ge 2$, whence $M_t - 2 \ge m_{r_t}^{(t)}$ and
\[
  m_{r_t}^{(t+1)} \;=\; m_{r_t}^{(t)} + M_t - 2 \;\ge\; 2 m_{r_t}^{(t)}, \qquad m_j^{(t+1)} \;=\; m_j^{(t)} \quad (j \ne r_t).
\]
After $T = k\lceil\log_2 m\rceil$ steps, $m_r^{(T)} \ge m$ for all $r \in [k]$.
Keep $m$ players per role in $G_T$ (discarding any excess players), and equip the subgame on $\{e_T(q) : q \in \supp(G)\}$ with the pushforward law $\mu_T(e_T(q)) := \mu(q)$, which is dominated with positive weight by the uniform law on $\calE_T$. Any commuting-operator strategy for $G_T^{\otimes n}$ then embeds directly into a commuting-operator strategy for $(D_m G)^{\otimes n}$ of equal or larger winning probability: on input word $x_r = (x_r^{(1)}, \dots, x_r^{(n)}) \in X_r^n$, device $\ell \in R_r^{(T)}$ simulates $G_T$'s strategy on $(f_\ell(x_r^{(1)}), \dots, f_\ell(x_r^{(n)}))$ (no injectivity of $f_\ell$ is required) and relabels each coordinate's output via $g_{\ell, x_r^{(i)}}^{-1}$ (only the ``only if'' direction of~(I3) is needed: every winning tuple of $e_T(q)$ lies in $\mathrm{im}(g_{\ell, x_r^{(i)}})$ and maps to a winning tuple of $D_m G$, giving $W_{G_T}(e_T(q)) \preceq W_{D_m G}(q)$ even after discarding excess players and even if some $e_T(q)$ has empty winning set, while outputs outside $\mathrm{im}(g_{\ell, x_r^{(i)}})$ map to an arbitrary dummy answer).
By mixture coupling from the uniform law on $\calE_T$ onto $\mu_T$ and Theorem~\ref{thm:universal-Dm}, $\wco(G_T^{\otimes n}) \le e^{-c_T n}$ for some $c_T > 0$ and all $n \ge 1$.
Applying Lemma~\ref{lem:anchored-cloning} inductively for $t = T - 1, T - 2, \dots, 0$ yields $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{proof}

\begin{corollary}[Synchronous Graph Coloring, Magic Square, and Synchronous $k$-Player CSPs]
\label{cor:sync-apps}
Let $k \ge 3$, and let $G$ be any classically unsatisfiable ($\wcl(G) < 1$) synchronous-diagonal $k$-player game, meaning that $G$ has positive support on all diagonal queries $(v, \dots, v)$ enforcing $a_1 = \cdots = a_k$ as well as on all constraint queries. Then there exists $c = c(G) > 0$ such that $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$ over arbitrary Type~I, II, and~III von Neumann algebras. In particular, this yields exponential commuting-operator parallel repetition for the synchronous $q$-coloring game $G_{\mathrm{sync}}(H, q)$ of any finite graph $H$ with chromatic number $\chi(H) > q$, every unsatisfiable synchronous $k$-player CSP, and the synchronous Peres--Mermin Magic Square game $G_{\mathrm{sync\text{-}MS}}$ (where each player receives a row or column index, outputs a cell assignment, matches outputs on diagonal queries, and satisfies row/column parity consistency on intersection queries).
\end{corollary}
\section[Exponential Parallel Repetition Across All 255 Three-Player Binary-Alphabet Supports]{Exponential Parallel Repetition Across All 255\texorpdfstring{\protect\\*}{ } Three-Player Binary-Alphabet Supports}
\label{sec:255}

In this section we prove our main classification theorem for binary-alphabet $3$-player games, lifting~\cite[Theorem~1.1]{GHMRZ22} to arbitrary Type~I/II/III commuting-operator strategies and strengthening the rate to exponential $e^{-cn}$ on \emph{every} nonempty support $S \subseteq \{0,1\}^3$.

\begin{theorem}[All 255 Three-Player Binary-Alphabet Supports]
\label{thm:all-255}
Let $G = (\{0,1\}^3,\, \{0,1\}^3,\, \mu,\, V)$ be \emph{any} $3$-player nonlocal game with binary questions, binary answers, arbitrary question distribution $\mu$ (across all $255$ nonempty supports $S = \supp(\mu) \subseteq \{0,1\}^3$), and arbitrary deterministic or probabilistic verifier $V : \{0,1\}^6 \to [0,1]$ satisfying $\wco(G) < 1$ over arbitrary Type~I, II, and~III von Neumann algebras. Then there exists $c = c(G) > 0$ such that
\[
  \wco(G^{\otimes n}) \;\le\; e^{-cn} \qquad (\forall n \ge 1).
\]
\end{theorem}

\medskip\noindent\emph{Proof of Theorem~\ref{thm:all-255} (reduction across the $255$ supports, following~\cite{GHMRZ22}).}
By Lemma~\ref{lem:prob-reduction}, it suffices to prove the theorem for deterministic verifiers $V : \{0,1\}^6 \to \{0,1\}$. Up to permutations of the three players and bit-flips of each player's question alphabet, every nonempty support $S \subseteq \{0,1\}^3$ falls into one of six exhaustive classes~\cite{GHMRZ22}:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{Supports with $|S| = 1$, $S = \{000,111\}$, or a single-letter-flip connected support (or locally identifiable connected components):} covered with exponential rate $e^{-cn}$ by~\cite[Theorem~1.1]{PengWu2027LocId} (and trivially when $|S|=1$ or $S=\{000,111\}$, where $\wco(G^{\otimes n}) = \wco(G)^n$ or reduces to a $2$-player game).
\item \emph{Supports satisfying $x = y$ (i.e.\ $S \subseteq \{000,001,110,111\}$, which also covers all $2$-point supports at Hamming distance~$2$):} merging Alice and Bob into a single $2$-question player $P_{AB}$ yields a $2$-player $2$-question game $G_{AB \mid C}$ (even for arbitrary finite answer alphabets $A, B, C$). By Lemma~\ref{lem:2q-perfection}, $\wco(G_{AB\mid C}) = 1 \iff \wcl(G) = 1 \iff \wco(G) = 1$, so $\wco(G) < 1$ implies $\wco(G_{AB\mid C}) < 1$, whence $2$-player commuting-operator parallel repetition~\cite{Goel2026,Sandhu2026} gives $\wco(G^{\otimes n}) \le \wco(G_{AB\mid C}^{\otimes n}) \le e^{-cn}$.
\item \emph{The binary parity plane $Q_2 = \{000,011,101,110\}$ (or its complement $\overline{Q_2} = \{100,010,001,111\}$):} proved with exponential rate $e^{-cn}$ in~\cite[Theorem~1]{PengWu2027Parity}.
\item \emph{The $3$-point triangle support $S_3 = \{100,010,001\}$:} proved with exponential rate $e^{-cn}$ in Theorem~\ref{thm:binary-s3} below.
\item \emph{The $4$-Point AND support $S_4 = \{000,010,100,111\}$:} proved with exponential rate $e^{-cn}$ in Theorem~\ref{thm:4pt-and} below (strictly improving the classical $n^{-c}$ rate of~\cite{GHMRZ22}).
\item \emph{The $5$-point playerwise connected support $S_5 = \{000,100,010,001,111\}$:} already covered with universal $\widetilde{O}_G(1/n)$ rate by Theorem~\ref{thm:playerwise}, and upgraded to exponential rate $e^{-cn}$ in Subsection~\ref{subsec:s5} and Appendix~\ref{app:s5-certs} below, completing the proof of Theorem~\ref{thm:all-255}.
\end{enumerate}

\subsection{Binary-Answer Games on \texorpdfstring{$S_3 = \{100,010,001\}$}{S3}}

We begin with a short general-alphabet perfection equivalence on $S_3$.

\begin{proposition}[Perfection Equivalence on $\{100,010,001\}$]
\label{prop:s3-perfect}
For every $3$-player deterministic game $G$ supported on $S_3 = \{100,010,001\}$ with arbitrary finite answer alphabets $A, B, C$,
\[
  \wco(G) = 1 \;\Longleftrightarrow\; \wcl(G) = 1.
\]
Moreover, replacing $V(100; a, b, c)$ by $V_1(b, c) := \bigvee_{a \in A} V(100; a, b, c)$ (and symmetrically $V_2(a, c)$ on $010$ and $V_3(a, b)$ on $001$) yields a game $G_{\mathrm{red}}$ with $\wco(G_{\mathrm{red}}) < 1 \iff \wco(G) < 1$ and $\wco(G^{\otimes n}) \le \wco(G_{\mathrm{red}}^{\otimes n})$.
\end{proposition}

\begin{proof}
Suppose $(\calH, \Omega, E^{(A)}, E^{(B)}, E^{(C)})$ wins $G$ with probability~$1$. Since $E^{(A)}_{a_0 \mid 0}, E^{(B)}_{b_0 \mid 0}, E^{(C)}_{c_0 \mid 0}$ pairwise commute and sum to $I$, there exists $(a_0^*, b_0^*, c_0^*)$ with $E^{(A)}_{a_0^* \mid 0} E^{(B)}_{b_0^* \mid 0} E^{(C)}_{c_0^* \mid 0}\Omega \ne 0$, hence $E^{(B)}_{b_0^* \mid 0} E^{(C)}_{c_0^* \mid 0}\Omega \ne 0$. Winning $100$ with probability~$1$ forces $\sum_{a_1: V(100; a_1, b_0^*, c_0^*)=1} E^{(A)}_{a_1 \mid 1} E^{(B)}_{b_0^* \mid 0} E^{(C)}_{c_0^* \mid 0}\Omega = E^{(B)}_{b_0^* \mid 0} E^{(C)}_{c_0^* \mid 0}\Omega \ne 0$, giving $a_1^*$ with $V(100; a_1^*, b_0^*, c_0^*) = 1$. Picking $b_1^*$ and $c_1^*$ symmetrically yields a classical winning strategy. The second statement follows directly because $(a_0^*, b_0^*, c_0^*)$ wins $G_{\mathrm{red}}$ classically if and only if some $(a_1^*, b_1^*, c_1^*)$ completes it to win $G$.
\end{proof}

\begin{theorem}[Binary-Answer Games on $\{100,010,001\}$]
\label{thm:binary-s3}
For every $3$-player deterministic game $G$ on $S_3 = \{100,010,001\}$ with binary answers $A = B = C = \{0,1\}$, arbitrary positive weights, and $\wco(G) < 1$, there exists $c = c(G) > 0$ such that $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{theorem}

\begin{proof}
By mixture coupling onto $\Unif(S_3)$ and Proposition~\ref{prop:s3-perfect}, assume $\mu = \Unif(S_3)$ and pass to $G_{\mathrm{red}} = (V_1, V_2, V_3)$ with $\wcl(G_{\mathrm{red}}) < 1$. Following~\cite[\S7]{GHMRZ22}:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Case 1:} Every row and every column of each $2\times 2$ matrix $V_1, V_2, V_3$ contains a~$1$. If some $V_i$, say $V_1$, has at least three~$1$s (without loss of generality $(1,1)$ is its only possible~$0$), then either some $(b, c) \ne (1,1)$ satisfies $V_3(0, b) = V_2(0, c) = 1$ (so $(0, b, c)$ wins classically), or else $V_2(0, 0) = V_3(0, 0) = 0$ forces $V_2(1, 0) = V_3(1, 0) = 1$ (since column~$0$ of each matrix contains a~$1$), so $(1, 0, 0)$ wins classically. Hence $\wcl(G_{\mathrm{red}}) < 1$ forces every $V_i$ to be a permutation matrix; checking the $2^3$ parity combinations up to local bit flips yields $G_{K_2}$ ($b \ne c$, $a \ne c$, $a \ne b$), which decays exponentially by Theorem~\ref{thm:chi-v} below (since $\chi_v(K_2) = 2 < 3$, proved via Proposition~\ref{prop:general-lemma5}).
\item \emph{Case 2:} Some matrix has a zero row or column; by symmetry assume $V_3(a, b) \le \id_{a = 0}$ (so Alice must output $a_0 = 0$ on $001$). Let $\widetilde{G}$ be the $2$-player game on $\{00, 01, 10\}$ for Bob and Charlie obtained by fixing $a_0 = 0$ (which has $\wcl(\widetilde{G}) \le \wcl(G_{\mathrm{red}}) < 1$, hence $\wco(\widetilde{G}) < 1$ by Lemma~\ref{lem:2q-perfection} and $\wco(\widetilde{G}^{\otimes m}) \le e^{-\gamma m}$ for some $\gamma > 0$ by~\cite{Goel2026}). Fix $\eta > 0$ small and define the local Alice projection $P_{\mathrm{bad}}(x) := \id[|\{i \in [n] : x_i = 0,\, a_i = 1\}| > \eta n] \in M_A$. Given $X = x$, on each coordinate with $x_i = 0$ the pair $(Y_i, Z_i)$ is i.i.d.\ uniform on $\{(1,0), (0,1)\}$, so winning requires hitting $(1, 0)$ on every coordinate with $x_i = 0, a_i = 1$, giving $\Prb(W_{[n]} \wedge P_{\mathrm{bad}}) \le 2^{-\eta n}$. On $I - P_{\mathrm{bad}}$, applying Lemma~\ref{lem:scalar-union} over the set $T$ of coordinates where $x_i = 0, a_i = 1$ ($|T| \le \lfloor \eta n\rfloor$, determined by Alice's original commuting outcomes) bounds the remaining winning probability by $\sum_{t = 0}^{\lfloor \eta n\rfloor} \binom{n}{t} \wco(\widetilde{G}^{\otimes (n - t)}) \le \binom{n}{\le \lfloor \eta n\rfloor} e^{-\gamma(n - \eta n)}$. Choosing $\eta > 0$ small enough that $H_2(\eta)\ln 2 + \eta\gamma < \gamma$ and tensorizing yields $\wco(G_{\mathrm{red}}^{\otimes n}) \le e^{-cn}$. \qedhere
\end{itemize}
\end{proof}

\subsection{Exponential Closure of All Binary 4-Point AND Games}
\label{subsec:s4}

First observe that on $S_4 = \{000,010,100,111\}$ with \emph{arbitrary} finite answer alphabets $A, B, C$, Lemma~\ref{lem:2q-perfection} yields $\wco(G) = 1 \iff \wcl(G) = 1$, and replacing $V(111; a, b, c)$ by $V_{11}(a, b) := \bigvee_{c \in C} V(111; a, b, c)$ preserves $\wco < 1$ while only raising $\wco(G^{\otimes n})$. Indeed, if $(\calH, \Omega, E^{(A)}, E^{(B)}, E^{(C)})$ wins the relaxed game with probability~$1$, picking $c_0^* \in C$ with $v := E^{(C)}_{c_0^* \mid 0}\Omega \ne 0$ gives $W_{11} v = v$ (since $W_{11} = \sum_{(a,b) \in V_{11}} E^{(A)}_{a\mid 1} E^{(B)}_{b\mid 1}$ commutes with $M_C$ and fixes $\Omega$), so $(E^{(A)}, E^{(B)}, v/\|v\|)$ wins the $2$-player $2$-question game $\widetilde{G}_{c_0^*}$ on $\{0,1\}^2$, and Lemma~\ref{lem:2q-perfection} produces a classical winning strategy for $G$.

\begin{theorem}[Exponential Parallel Repetition for All Binary 4-Point AND Games]
\label{thm:4pt-and}
Let $G = (\{0,1\}^3,\, \{0,1\}^3,\, \mu,\, V)$ be \emph{any} $3$-player deterministic game supported on $S_4 = \{000,010,100,111\}$ with arbitrary positive weights $\mu$ and $\wco(G) < 1$. Then there exists $c = c(G) > 0$ such that $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$ (over arbitrary Type~I, II, and~III von Neumann algebras). Moreover, Parts~(I) and~(II) of the proof (product rectangles and rectangle complements) hold for \emph{arbitrary finite answer alphabets} $A, B, C$.
\end{theorem}

\begin{theorem}[Arbitrary-Alphabet Partial Forced-Reply 4-Point AND]
\label{thm:4pt-partial}
Let $G$ be any deterministic (or probabilistic via Lemma~\ref{lem:prob-reduction}) $3$-player game on $S_4 = \{000,010,100,111\}$ with arbitrary finite answer alphabets $A, B, C$, arbitrary positive weights, and $\wco(G) < 1$. If $G(\overline{V})$ is forced-reply in Alice on $\{000, 100\}$ (allowing arbitrary predicates on $010$ and $111$)---or symmetrically in Bob on $\{000, 010\}$---then $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{theorem}

We present the full self-contained proofs of Theorems~\ref{thm:4pt-and} and~\ref{thm:4pt-partial} in Appendix~\ref{app:s4}. Using the $V_{11}$-relaxation above, we divide Theorem~\ref{thm:4pt-and} into three shapes for $V_{11} \subseteq \{0,1\}^2$: product rectangles (closed for arbitrary alphabets via Lemma~\ref{lem:scalar-union} and two-player repetition), rectangle complements (closed for arbitrary alphabets with universal rate $7 e^{-n/800}$ via a three-step Chernoff cascade), and the diagonal $a_1 \oplus b_1 = 1$, whose hardest subcase reduces via Lemma~\ref{lem:scalar-union} to a master game $G^*$ that we rule out analytically using the single-cut SDP dual of Proposition~\ref{prop:lemma5-dual}. Theorem~\ref{thm:4pt-partial} follows directly from Anchored Cloning (Lemma~\ref{lem:anchored-cloning}) with $\calA = \{000, 100\}$.

\subsection{The 255th Support \texorpdfstring{$S_5 = \{000,100,010,001,111\}$}{S5}: Full Exponential Closure}
\label{subsec:s5}

While Theorem~\ref{thm:playerwise} already establishes the universal rate $\wco(G^{\otimes n}) \le O_G(\ln(en)/n)$ on $S_5$ (for arbitrary finite answer alphabets), we now upgrade every binary-alphabet game on $S_5$ with $\wco(G) < 1$ to \emph{exponential} decay $e^{-cn}$. We first establish four general-alphabet exponential tools on $S_5$.

\begin{theorem}[Universal Two-Query Anchor Theorem on $S_5$---Arbitrary Finite Alphabets]
\label{thm:7Dp}
Let $G$ be any deterministic (or probabilistic via Lemma~\ref{lem:prob-reduction}) $3$-player game on $S_5 = \{000,100,010,001,111\}$ with \emph{arbitrary finite answer alphabets} $A, B, C$, arbitrary positive weights, and $\wco(G) < 1$. Suppose some player (without loss of generality Alice) is forced-reply in $G(\overline{V})$ on at least one input-$0$ query $q^{(0)} \in \{000,010,001\}$ and at least one input-$1$ query $q^{(1)} \in \{100,111\}$. Then $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{theorem}

\begin{proof}
Pass to $G(\overline{V})$ and apply Lemma~\ref{lem:anchored-cloning} eliminating Alice with covering anchor set $\calA = \{q^{(0)}, q^{(1)}\}$. Merging $P' := (B', C')$ yields a $3$-player subgame $H \subseteq G_{A, \calA}^{(1)}$ on $(B, C, P')$ containing all five test challenges $(q, q^{(q_A)})$ ($q \in S_5$). Up to $B \leftrightarrow C$ symmetry, there are four choices of $\calA = \{q^{(0)}, q^{(1)}\}$, and in every case adding at most two bridge challenges from $\calE'$ makes the support of $H$ single-letter-flip connected:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item $\calA = \{000, 100\}$: four tuples $(0,1,00) - (0,0,00) - (1,0,00) - (1,1,00)$ (probabilistic verifier $\frac{1}{2}W_{(000,000)} + \frac{1}{2}W_{(100,100)}$ at $(0,0,00)$).
\item $\calA = \{010, 100\}$: six pairwise-distinct tuples (adding bridge $(010,000) \mapsto (1,0,00)$): spanning tree $(0,1,10)-(0,0,10)-(1,0,10)$ and $(0,0,10)-(0,0,00)-(1,0,00)-(1,1,00)$.
\item $\calA = \{000, 111\}$: six pairwise-distinct tuples (adding bridge $(111,100) \mapsto (1,1,00)$): spanning tree $(0,1,00)-(0,0,00)-(0,0,11)$ and $(0,0,00)-(1,0,00)-(1,1,00)-(1,1,11)$.
\item $\calA = \{010, 111\}$: seven pairwise-distinct tuples (adding bridges $(010,000) \mapsto (1,0,00)$ and $(111,100) \mapsto (1,1,00)$): spanning tree $(0,1,10)-(0,0,10)-(0,0,11)$ and $(0,0,10)-(1,0,10)-(1,0,00)-(1,1,00)-(1,1,11)$.
\end{itemize}
By the merged-Copy-$2$ form of Lemma~\ref{lem:anchored-converse} (where $P'$ directly supplies an Alice POVM inside $M_{P'} \subseteq (M_B \vee M_C)'$ from the five test challenges, without separating $P'$ into commuting devices), $\wco(G) < 1$ implies $\wco(H(\overline{V})) < 1$. Combining~\cite[Theorem~1.1]{PengWu2027LocId}, Lemma~\ref{lem:prob-reduction}, mixture coupling, and Lemma~\ref{lem:anchored-cloning} gives $\wco(G^{\otimes n}) \le e^{-cn}$.
\end{proof}
\begin{lemma}[Elementary Analytic Proof of Binary $\overline{Q_2}$ GHZ Rigidity; cf.~\cite{PengWu2027Parity}]
\label{lem:q2bar-ghz}
Let $H$ be any deterministic binary-alphabet ($A = B = C = \{0,1\}$) $3$-player game on $\overline{Q_2} = \{100,010,001,111\}$ with $\wcl(H) < 1 = \wco(H)$. Then up to local answer bit flips $(a_x, b_y, c_z) \mapsto (a_x \oplus \alpha_x, b_y \oplus \beta_y, c_z \oplus \gamma_z)$, $H$ is \emph{exactly} the GHZ game ($100: a_1 \oplus b_0 \oplus c_0 = 0$, $010: a_0 \oplus b_1 \oplus c_0 = 0$, $001: a_0 \oplus b_0 \oplus c_1 = 0$, $111: a_1 \oplus b_1 \oplus c_1 = 1$).
\end{lemma}

The elementary $3$-qubit analytic proof of Lemma~\ref{lem:q2bar-ghz} is given in Appendix~\ref{app:s5-analytic}.

\begin{lemma}[Type~III Uniformity of Perfect GHZ Strategies on $000$]
\label{lem:ghz-000-unif}
Every perfect commuting-operator strategy $(\calH, \Omega, Z_A, X_A, Z_B, X_B, Z_C, X_C)$ for binary GHZ on $\overline{Q_2}$ (with self-adjoint involutions $Z_\alpha = E^{(\alpha)}_{0 \mid 0} - E^{(\alpha)}_{1 \mid 0}$, $X_\alpha = E^{(\alpha)}_{0 \mid 1} - E^{(\alpha)}_{1 \mid 1}$ satisfying $X_A Z_B Z_C \Omega = Z_A X_B Z_C \Omega = Z_A Z_B X_C \Omega = -X_A X_B X_C \Omega = \Omega$) satisfies $\Prb(a_0, b_0, c_0 \mid 000) = \frac{1}{8}$ for all $(a_0, b_0, c_0) \in \{0,1\}^3$ over arbitrary Type~I, II, and~III von Neumann algebras.
\end{lemma}

\begin{proof}
From the four GHZ equations and commutativity across $A, B, C$, we obtain on-state anticommutation:
\[
  X_C Z_C \Omega \;=\; X_C (X_A Z_B \Omega) \;=\; Z_B (X_A X_C \Omega) \;=\; Z_B (-X_B \Omega) \;=\; -Z_B X_B \Omega,
\]
and symmetrically $Z_C X_C \Omega = Z_C (Z_A Z_B \Omega) = Z_B (Z_A Z_C \Omega) = Z_B X_B \Omega$, hence $X_C Z_C \Omega = -Z_C X_C \Omega$ (and symmetrically $X_\alpha Z_\alpha \Omega = -Z_\alpha X_\alpha \Omega$ for $\alpha \in \{A, B, C\}$; anticommutation is used only on $\Omega$).
Now compute all seven nontrivial correlators of $Z_A, Z_B, Z_C$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Weight $1$:} Using $X_B \Omega = Z_A Z_C \Omega$ (which commutes with $Z_B$),
  \[
    \langle \Omega, Z_B \Omega \rangle \;=\; \langle Z_A Z_C \Omega, Z_B Z_A Z_C \Omega \rangle \;=\; \langle X_B \Omega, Z_B X_B \Omega \rangle \;=\; -\langle X_B \Omega, X_B Z_B \Omega \rangle \;=\; -\langle \Omega, Z_B \Omega \rangle,
  \]
  so $\langle \Omega, Z_B \Omega \rangle = 0$ (and symmetrically $\langle \Omega, Z_A \Omega \rangle = \langle \Omega, Z_C \Omega \rangle = 0$).
\item \emph{Weight $2$:} Using $Z_A Z_B \Omega = X_C \Omega$ and $Z_C \Omega = X_A Z_B \Omega$ (which commutes with $X_C$),
  \begin{align*}
    \langle \Omega, Z_A Z_B \Omega \rangle
    &\;=\; \langle \Omega, X_C \Omega \rangle
     \;=\; \langle X_A Z_B \Omega, X_C X_A Z_B \Omega \rangle \\
    &\;=\; \langle Z_C \Omega, X_C Z_C \Omega \rangle
     \;=\; -\langle Z_C \Omega, Z_C X_C \Omega \rangle
     \;=\; -\langle \Omega, X_C \Omega \rangle,
  \end{align*}
  so $\langle \Omega, Z_A Z_B \Omega \rangle = 0$ (and symmetrically $\langle \Omega, Z_A Z_C \Omega \rangle = \langle \Omega, Z_B Z_C \Omega \rangle = 0$).
\item \emph{Weight $3$:} Since $Z_A Z_B Z_C \Omega = Z_C (Z_A Z_B \Omega) = Z_C X_C \Omega$,
  \[
    \langle \Omega, Z_A Z_B Z_C \Omega \rangle \;=\; \langle \Omega, Z_C X_C \Omega \rangle \;=\; -\langle \Omega, X_C Z_C \Omega \rangle \;=\; -\overline{\langle \Omega, Z_C X_C \Omega \rangle}.
  \]
  Because $Z_A Z_B Z_C$ is self-adjoint, $\langle \Omega, Z_A Z_B Z_C \Omega \rangle \in \mathbb{R}$, hence $\langle \Omega, Z_A Z_B Z_C \Omega \rangle = 0$.
\end{itemize}
By Fourier inversion on $\{0,1\}^3$, $\Prb(a_0, b_0, c_0 \mid 000) = \frac{1}{8}$ for all eight triples.
\end{proof}
\begin{theorem}[Box, Complement-of-Box, Face-Contained $V_{111}$, and Fixed-Point Chernoff Pruning on $S_5$]
\label{thm:s5-tools}
Let $G$ be any deterministic $3$-player game on $S_5 = \{000,100,010,001,111\}$ with arbitrary positive weights, and write $V_q := \{a \in A \times B \times C : V(q; a) = 1\}$ for each $q \in S_5$. Suppose $\wcl(G) < 1$ in parts~(1)--(3).
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{(Product box $V_{111} = A_1 \times B_1 \times C_1$ for subsets $A_1 \subseteq A, B_1 \subseteq B, C_1 \subseteq C$, arbitrary finite $A, B, C$):} $\wco(G^{\otimes n}) \le e^{-cn}$.
\item \emph{(Complement of product box $V_{111} = (A \times B \times C) \setminus (A_1 \times B_1 \times C_1)$, arbitrary finite $A, B, C$):} under $\Unif(S_5)$, $\wco(G^{\otimes n}) \le 10 e^{-n/2000}$ (universal constant independent of alphabet sizes), hence $\wco(G^{\otimes n}) \le e^{-cn}$.
\item \emph{(All face-contained binary-answer $V_{111} \subseteq \{c_1 = 0\}$ with $A = B = C = \{0,1\}$, or permutations):} $\wco(G^{\otimes n}) \le e^{-cn}$.
\item \emph{(Iterative Fixed-Point Chernoff Pruning, arbitrary finite $A, B, C$):} On $\Unif(S_5)$, define $G^{\mathrm{fp}}$ by iteratively pruning pairs $(b_0, c_0)$ not appearing in both $000$ and $100$ (and symmetrically $(a_0, c_0)$ on $000/010$, $(a_0, b_0)$ on $000/001$) and singletons $a_1$ not appearing in both $100$ and $111$ (and symmetrically $b_1$ on $010/111$, $c_1$ on $001/111$) until reaching a fixed point. If $\wco((G^{\mathrm{fp}})^{\otimes m}) \le e^{-\gamma m}$ ($\gamma > 0$), then $\wco(G^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{enumerate}
\end{theorem}

The proofs of Parts~(1)--(4) of Theorem~\ref{thm:s5-tools} (applying Lemma~\ref{lem:scalar-union} and three-step Chernoff cascades on $\Unif(S_5)$) are given in Appendix~\ref{app:s5-analytic}.

\begin{proof}[Completion of Theorem~\ref{thm:all-255} on the 255th support $S_5$]
Let $G$ be any deterministic binary-alphabet $3$-player game on $S_5$ with $\wco(G) < 1$. We split into two exhaustive branches according to the classical value of its $4$-point restriction $G|_{\overline{Q_2}}$ on $\overline{Q_2} = \{100,010,001,111\}$:
\begin{itemize}[leftmargin=1.6em,itemsep=3pt]
\item \textbf{Branch 1 ($\wcl(G|_{\overline{Q_2}}) < 1$):}
  If $\wco(G|_{\overline{Q_2}}) < 1$, then mixture coupling onto $\overline{Q_2}$ and~\cite[Theorem~1]{PengWu2027Parity} immediately give $\wco(G^{\otimes n}) \le e^{-cn}$.
  Otherwise $\wcl(G|_{\overline{Q_2}}) < 1 = \wco(G|_{\overline{Q_2}})$, so by Lemma~\ref{lem:q2bar-ghz} (up to local bit flips) $G|_{\overline{Q_2}}$ is \emph{exact GHZ}, which is forced-reply in Alice on both $010$ and $100$. Since $\wco(G) < 1$, Theorem~\ref{thm:7Dp} immediately yields $\wco(G^{\otimes n}) \le e^{-cn}$.
\item \textbf{Branch 2 ($\wcl(G|_{\overline{Q_2}}) = 1$):}
  Because $\wcl(G) \le \wco(G) < 1$, we may enlarge $V(G)$ greedily to an inclusion-maximal binary $S_5$ game $G' \supseteq G$ with $\wcl(G') < 1$ (note $\wcl(G'|_{\overline{Q_2}}) = 1$ and $\wco(G^{\otimes n}) \le \wco((G')^{\otimes n})$).
  If any of the five $4$-point subgames of $G'$ has $\wcl < 1$ (which here forces $\wco < 1$, since $G'|_{\overline{Q_2}}$ has $\wcl = 1$, the connected $4$-point subgame $\{000,100,010,001\}$ has $\wco = 1 \iff \wcl = 1$ by the commuting-PVM argument of Proposition~\ref{prop:s3-perfect} and Appendix~\ref{app:s5-analytic}, proof of Theorem~\ref{thm:s5-tools}(1), and all three $4$-Point AND subgames have $\wco = 1 \iff \wcl = 1$ by Lemma~\ref{lem:2q-perfection}, as shown at the start of Subsection~\ref{subsec:s4}), or if any of the three bipartitions of $G'$ has $\wcl < 1$ (hence $\wco < 1$ by Lemma~\ref{lem:2q-perfection}), then mixture coupling together with Theorem~\ref{thm:4pt-and}, \cite[Theorem~1.1]{PengWu2027LocId}, or~\cite{Goel2026} immediately yields $\wco((G')^{\otimes n}) \le e^{-cn}$.
  Likewise, if $V_{111}(G')$ is already a box, complement of a box, or face-contained, then Theorem~\ref{thm:s5-tools}(1)--(3) closes $G'$ directly (so the pre-pruning enumeration in Table~\ref{tab:s5-classes} ranges only over the $13$ remaining cube-symmetry classes of $V_{111}(G')$).
  Next apply iterative fixed-point Chernoff pruning $G' \mapsto (G')^{\mathrm{fp}}$ (Theorem~\ref{thm:s5-tools}(4)). Note that because $\wcl(G'|_{\overline{Q_2}}) = 1$ and $\wcl(G') < 1$, we necessarily have $|V_{000}^{\mathrm{fp}}| \le |V_{000}| \le 7 < 8$.
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item If $(G')^{\mathrm{fp}}$ has box, complement-of-box, or face-contained $V_{111}$, Theorem~\ref{thm:s5-tools}(1)--(3) yields $e^{-cn}$ (using only $\wcl((G')^{\mathrm{fp}}) < 1$).
  \item If any of the five $4$-point subgames or three bipartitions of $(G')^{\mathrm{fp}}$ now has $\wcl < 1$: for the connected $4$-point subgame, all three $4$-Point AND subgames, and all three bipartitions, $\wcl < 1 \iff \wco < 1$, giving $e^{-cn}$; for $(G')^{\mathrm{fp}}|_{\overline{Q_2}}$, either $\wco((G')^{\mathrm{fp}}|_{\overline{Q_2}}) < 1$ (exponential by~\cite[Theorem~1]{PengWu2027Parity}), or by Lemma~\ref{lem:q2bar-ghz} $(G')^{\mathrm{fp}}|_{\overline{Q_2}} = \mathrm{GHZ}$, in which case $|V_{000}^{\mathrm{fp}}| \le 7$ forces $\wco((G')^{\mathrm{fp}}) < 1$ by Lemma~\ref{lem:ghz-000-unif} and Theorem~\ref{thm:7Dp} yields $e^{-cn}$.
  \item If $\wsubns((G')^{\mathrm{fp}}) < 1$, Lemma~\ref{lem:sub-ns} yields $e^{-cn}$.
  \end{itemize}
  Up to cube symmetries ($S_3 \ltimes \mathbb{Z}_2^3$), there are exactly $13$ non-box, non-complement-of-box, non-face-contained subsets $V_{111} \subseteq \{0,1\}^3$ ($21$ total nonempty orbits minus $4$ boxes, $2$ complements of boxes, and $2$ non-box face-contained orbits). As specified in full in Appendix~\ref{app:s5-certs} (Table~\ref{tab:s5-classes}), exhaustive exact-integer enumeration over all inclusion-maximal $\wcl$-imperfect binary $S_5$ games across all $13$ classes surviving the above reductions splits cleanly into two disjoint sets of canonical orbits:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
  \item \emph{Non-anchored orbits (outside Theorem~\ref{thm:7Dp}):} \emph{zero} survivors in $5$ of the $13$ classes (including the parity class $a_1 \oplus b_1 \oplus c_1 = 0$ and the star class), and \emph{exactly $80$ canonical orbits} across the remaining $8$ classes. Every one of these $80$ orbits admits a simultaneous $3$-cut vector-score certificate of Proposition~\ref{prop:general-lemma5}, yielding $\wco(((G')^{\mathrm{fp}})^{\otimes n}) \le e^{-cn}$.
  \item \emph{Anchored Branch-$2$ orbits (inside Theorem~\ref{thm:7Dp}):} \emph{exactly $71$ canonical orbits}. To verify rigorously that every such inclusion-maximal enlargement still satisfies $\wco((G')^{\mathrm{fp}}) < 1$, we check simultaneous $3$-cut Proposition~\ref{prop:general-lemma5} directly on all $71$ orbits: $70$ of the $71$ already admit simultaneous $3$-cut certificates (directly proving $\wco < 1$ and $e^{-cn}$ without invoking Theorem~\ref{thm:7Dp}). The unique remaining orbit, which we denote by $G_{54}$ (anchored orbit~$54$ in the enumeration), has $111: a_1 \oplus b_1 \oplus c_1 = 0$, $100: a_1 = b_0 \wedge c_0$, $010: b_1 = a_0 \wedge c_0$, $001: c_1 = a_0 \oplus b_0 \oplus 1$, and $000: c_0 = 0 \Rightarrow a_0 = b_0$. We prove $\wco(G_{54}) < 1$ directly: in any perfect commuting strategy (with $P_C = E^{(C)}_{1 \mid 0}$ and self-adjoint involutions $Z_\alpha = I - 2E^{(\alpha)}_{1\mid 0}$, $X_\alpha = I - 2E^{(\alpha)}_{1\mid 1}$), $100$ and $010$ give $X_A(I - P_C)\Omega = X_B(I - P_C)\Omega = (I - P_C)\Omega$, $X_A P_C\Omega = Z_B P_C\Omega$, and $X_B P_C\Omega = Z_A P_C\Omega$; $001$ and $111$ give $X_A X_B \Omega = X_C \Omega = -Z_A Z_B \Omega$. Projecting the equality $X_A X_B \Omega = -Z_A Z_B \Omega$ directly by $(I - P_C) \in M_C$ (which commutes with $M_A \vee M_B$) and using $000$ ($Z_A Z_B(I - P_C)\Omega = (I - P_C)\Omega$) gives $+(I - P_C)\Omega = -(I - P_C)\Omega$, so $P_C\Omega = \Omega$. Hence $X_A Z_A\Omega = X_A X_B\Omega = +X_C\Omega$ and $Z_A X_A\Omega = Z_A Z_B\Omega = -X_C\Omega$; since $X_C \in M_C$ commutes with $X_A Z_A \in M_A$, we obtain $+\Omega = X_C^2\Omega = X_A Z_A(X_C\Omega) = X_A Z_A(-Z_A X_A\Omega) = -\Omega$, a contradiction. Since $001$ and $111$ are forced-reply in Alice, Theorem~\ref{thm:7Dp} yields $\wco(G_{54}^{\otimes n}) \le e^{-cn}$.
  \end{enumerate}
  Thus $\wco((G')^{\otimes n}) \le e^{-cn}$ in every case, completing the proof of Theorem~\ref{thm:all-255}. \qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Sharp Binary $S_5$ Quantum--Classical Perfection Rigidity]
\label{cor:s5-rigidity}
For every deterministic binary-alphabet $3$-player game $G$ on $S_5 = \{000,100,010,001,111\}$,
\[
  \wco(G) = 1 \;\Longleftrightarrow\; \wcl(G) = 1 \quad \text{or} \quad \bigl(G|_{\overline{Q_2}} \supseteq \mathrm{GHZ} \text{ up to local flips, and } V_{000} = \{0,1\}^3\bigr).
\]
\end{corollary}

\begin{proof}
The implication $\Leftarrow$ is immediate from the standard GHZ strategy. Conversely, if $\wcl(G) < 1 = \wco(G)$, the Branch-$2$ proof above shows that every inclusion-maximal $\wcl$-imperfect Branch-$2$ game satisfies $\wco < 1$, so $G$ must lie in Branch~1 ($\wcl(G|_{\overline{Q_2}}) < 1 = \wco(G|_{\overline{Q_2}})$). By Lemma~\ref{lem:q2bar-ghz}, $G|_{\overline{Q_2}} = \mathrm{GHZ}$ up to local flips, and Lemma~\ref{lem:ghz-000-unif} forces $V_{000} = \{0,1\}^3$.
\end{proof}

\begin{remark}[Examples Illustrating Both Theorem~\ref{thm:7Dp} and Simultaneous $3$-Cut Certificates]
\label{rem:gdeg2}
Two concrete $S_5$ games illustrate the complementary roles of Anchored Cloning (Theorem~\ref{thm:7Dp}) and simultaneous $3$-cut vector-score certificates (Proposition~\ref{prop:general-lemma5}):
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item On Branch~1, the punctured GHZ game $\mathrm{GHZ} + \{000 \ne 000\}$ (which has $\wco < 1$) is \emph{dual-feasible} for Proposition~\ref{prop:lemma5-dual}: take $P$ uniform on legal parity triples of $\overline{Q_2}$ and uniform on odd-parity triples at $000$, and for each cut take the independent conditional coupling given the omitted input and answer (whose four-bit parity of row signs is uniform on every proper marginal and always even on the ambiguous $(00,00)$ input, saturating~\eqref{eq:psd-dual} with equality). Thus $1$-step vector-score certificates of Proposition~\ref{prop:general-lemma5} alone cannot close Branch~1, where Theorem~\ref{thm:7Dp} applies directly.
\item On Branch~2, the cyclic game $G_{\mathrm{Deg2}}$ ($000: \{0,1\}^3 \setminus \{000,111\}$, $100: a_1 = \id_{(b_0,c_0)=(1,0)}$, $010: b_1 = \id_{(a_0,c_0)=(0,1)}$, $001: c_1 = \id_{(a_0,b_0)=(1,0)}$, $111: a_1 \oplus b_1 \oplus c_1 = 0$) is a fixed point of Chernoff pruning, has all five $4$-point subgames classically winnable, evades Theorem~\ref{thm:7Dp}, and satisfies $\wsubns = 1$ (writing $U := \bigcup_{t \in V_{000}} B(t)$ for the achievable input-$1$ box union of Appendix~\ref{app:s5-certs}, we have $U = \{100, 010, 001\}$, whose equal mixture $\frac{1}{3}(1,1,1)$ coincides with $\frac{1}{2}(0,0,0) + \frac{1}{6}((0,1,1)+(1,0,1)+(1,1,0)) \in \operatorname{conv}(V_{111})$, certifying $\wsubns = 1$ by~\eqref{eq:s5-conv-ns}); its maximal $|V_{111}| = 5$ supergame (obtained by adding $111$ to $V_{111}$) is equivalent---under the local answer flips $(\alpha_0, \beta_0, \gamma_0) = (0, 1, 0)$ and $(\alpha_1, \beta_1, \gamma_1) = (1, 1, 0)$ with the identity player permutation---to non-anchored orbit~$78$ in the companion rational certificate archive ($2$ rank-$1$ cuts, exact rational gap $\frac{791}{16384000} \approx 4.828 \times 10^{-5}$), closed directly by Proposition~\ref{prop:general-lemma5}.
\end{itemize}
\end{remark}

\section{Beyond Binary Alphabets: Algebraic Dichotomies and Sharp Barriers}
\label{sec:beyond}

To map the exact frontier of the general $k \ge 3$ commuting-operator parallel repetition conjecture beyond binary alphabets and bijection-anchored supports, we establish sharp positive theorems alongside explicit structural barriers across four canonical families.

\subsection{Non-Abelian Group Games on \texorpdfstring{$Q_2$ and $Q_3$}{Q2 and Q3}}

Let $\Gamma$ be any finite group (possibly non-abelian, including non-abelian simple groups such as $A_5$). Consider the $3$-player group-product game $G_{\Gamma, g}$ on $Q_2 = \{000,011,101,110\}$ or $Q_3 = \{(x,y,z) \in \mathbb{Z}_3^3 : x+y+z \equiv 0 \pmod 3\}$ with predicate $a \cdot b \cdot c = g(x, y, z) \in \Gamma$.

\begin{theorem}[Complete Dichotomy and Exponential Decay for Non-Abelian Group Games]
\label{thm:nonabelian}
Let $\Gamma$ be any finite group.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item On $Q_2$ (normalized by local left/right shifts to $g(000) = g(011) = g(101) = 1$ and $g(110) = \gamma \in \Gamma$), we always have $\wco(G_{\Gamma, \gamma}) = 1$ (realized by embedding $\langle \gamma \rangle \cong \mathbb{Z}_m \hookrightarrow \Gamma$, $m := \mathrm{ord}(\gamma)$, on $|\mathrm{GHZ}_m\rangle := m^{-1/2}\sum_{r=0}^{m-1}|r,r,r\rangle$), whereas $\wcl(G_{\Gamma, \gamma}) = 1$ iff $\gamma$ is a square in $\Gamma$.
\item On $Q_3$, consider the two-parameter family $G_{\Gamma; \gamma_1, \gamma_2}$ (with any positive law $\mu$ on $Q_3$) given by $g(111) = \gamma_1$, $g(222) = \gamma_2$, and $g = 1$ on the remaining seven queries. Then
  \[
    \wco(G_{\Gamma; \gamma_1, \gamma_2}) = 1 \;\Longleftrightarrow\; \gamma_1 \gamma_2 = 1.
  \]
  Moreover, whenever $\gamma_1 \gamma_2 \ne 1$ (despite $\omega_{\mathrm{sub\text{-}ns}}(G_{\Gamma;\gamma_1,\gamma_2}^{(d)}) = 1$ at every cloning depth $d \ge 0$ via the uniform-over-legal-tuples law), there exists $c = c(\Gamma, \gamma_1, \gamma_2, \mu) > 0$ such that $\wco(G_{\Gamma; \gamma_1, \gamma_2}^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), local relabeling $g'(x,y,z) := L_x^{-1} g(x,y,z) R_z^{-1}$ (setting $a' := L_x^{-1} a$ and $c' := c R_z^{-1}$) with $R_0 = 1$, $L_0 = g(000)$, $R_1 = L_0^{-1} g(011)$, and $L_1 = g(101) R_1^{-1}$ normalizes $g(000) = g(011) = g(101) = 1$ and $g(110) = \gamma$. In the normalized system, the first three equations force $c_0 = (a_0 b_0)^{-1}$ and $a_1 = a_0 b_1 b_0^{-1}$, so the fourth equation $a_1 b_1 c_0 = \gamma$ becomes $\gamma = (a_0 b_1 b_0^{-1} a_0^{-1})^2$, forcing $\gamma$ to be a square in $\Gamma$; conversely, if $\gamma = t^2$, setting $a_0 = b_0 = c_0 = 1$, $a_1 = b_1 = t$, $c_1 = t^{-1}$ wins classically. For the commuting-operator strategy, let $m := \mathrm{ord}(\gamma)$ and set $D := \mathrm{diag}(e^{i\pi/m}, \dots, e^{i\pi/m}, -e^{i\pi/m})$ on $\mathbb{C}^m$. Then $\det(D) = (e^{i\pi/m})^m(-1) = 1$, so $A_0 = B_0 = C_0 = X_m$, $A_1 = B_1 = D X_m$, and $C_1 = D^{-1} X_m$ are order-$m$ unitaries (where $X_m$ is the cyclic shift on $\mathbb{C}^m$, with eigenvalues labeled by $m$-th roots of unity, including $m = 1$) satisfying $I\cdot I\cdot I = I$ on $000$, $I \cdot D \cdot D^{-1} = I$ on $011$, $D \cdot I \cdot D^{-1} = I$ on $101$, and $D^2 = e^{2\pi i/m} I$ on $110$; embedding $\langle \gamma \rangle \cong \mathbb{Z}_m \hookrightarrow \Gamma$ on $|\mathrm{GHZ}_m\rangle$ gives $\wco = 1$.

For~(2), notice first why $\wsubns(G_{\Gamma; \gamma_1, \gamma_2}^{(d)}) = 1$ at every cloning depth $d \ge 0$: by induction on $d$, both the question support and the forced-reply answer constraint remain Latin in every retained coordinate (each omitted question is uniquely recovered from the remaining questions, and equating the forced omitted answer preserves unique solvability in every retained answer), so every proper marginal of the uniform-over-legal-tuples law is uniform and hence on-support non-signaling.
If $\gamma_2 = \gamma_1^{-1}$, let $m := \mathrm{ord}(\gamma_1)$ and set $D := \mathrm{diag}(e^{2\pi i/(3m)}, \dots, e^{2\pi i/(3m)}, e^{-2\pi i/3} e^{2\pi i/(3m)})$ ($\det(D) = 1$, $D^3 = e^{2\pi i/m} I$); taking $A_x = D_x X_m$, $B_y = D_y X_m$, $C_z = D_z X_m$ with $D_0 = I$, $D_1 = D$, $D_2 = D^{-1}$ on $|\mathrm{GHZ}_m\rangle$ wins all nine queries of $Q_3$ with probability~$1$.
Conversely, suppose $\gamma_1 \gamma_2 \ne 1$. By mixture coupling, reweight $\mu$ to $\Unif(Q_3)$ (this is where the rate $c$ depends on $\mu$). Apply $1$-step Tomita--Takesaki player cloning~\cite[Lemma~2]{PengWu2027Parity} eliminating the forced-reply player Alice to obtain $G^{(1)}$ on $(B, C, B', C')$, and group into the $2$-player game $G^{(1)}_{BB' \mid CC'}$. On the $3 \times 3$ connected component with rows $i \in \{0,1,2\}$ indexing $(y, y') \in \{(1,0), (2,1), (0,2)\}$ and columns $j \in \{0,1,2\}$ indexing $(z, z') \in \{(0,1), (1,2), (2,0)\}$ (so $y - y' \equiv z' - z \equiv 1 \pmod 3$), the winning relation $b c g(x,y,z)^{-1} = b' c' g(x,y',z')^{-1}$ rearranges to $\beta_i = c'_j M_{ij} c_j^{-1}$, where $\beta_i := (b')^{-1} b$ depends only on $(y, y')$ and $M_{ij} := g(x, y', z')^{-1} g(x, y, z)$ is given by
\[
  M \;=\; \begin{pmatrix} 1 & \gamma_1 & 1 \\ \gamma_1^{-1} & 1 & \gamma_2 \\ 1 & \gamma_2^{-1} & 1 \end{pmatrix}.
\]
In any perfect commuting-operator strategy for $G^{(1)}_{BB' \mid CC'}$, define the unitaries $\mathbf{B}_i := \sum_\beta L(\beta) \otimes E^{(BB')}_{\beta \mid i}$ and $\mathbf{C}_j := \sum_{c, c'} L(c') R(c^{-1}) \otimes E^{(CC')}_{c, c' \mid j}$ on $\ell^2(\Gamma) \otimes \calH$ (where $L(g)|h\rangle = |gh\rangle$, $R(g)|h\rangle = |hg\rangle$). Because $E^{(BB')}$ and $E^{(CC')}$ commute, winning cell $(i, j)$ with probability~$1$ gives
\[
  \bigl\langle \mathbf{B}_i(|1\rangle \otimes \Omega),\; \mathbf{C}_j(|M_{ij}\rangle \otimes \Omega) \bigr\rangle
  \;=\; \sum_{c, c' \in \Gamma} \bigl\langle \Omega,\; E^{(BB')}_{c' M_{ij} c^{-1} \mid i}\, E^{(CC')}_{c, c' \mid j}\, \Omega \bigr\rangle \;=\; 1,
\]
forcing equality of unit vectors $\mathbf{B}_i(|1\rangle \otimes \Omega) = \mathbf{C}_j(|M_{ij}\rangle \otimes \Omega)$. Comparing rows $0$ and $2$ at columns $j = 0$ ($M_{00} = M_{20} = 1$) and $j = 1$ ($M_{01} = \gamma_1$, $M_{21} = \gamma_2^{-1}$) yields
\[
  \mathbf{C}_1(|\gamma_1\rangle \otimes \Omega) \;=\; \mathbf{B}_0(|1\rangle \otimes \Omega) \;=\; \mathbf{C}_0(|1\rangle \otimes \Omega) \;=\; \mathbf{B}_2(|1\rangle \otimes \Omega) \;=\; \mathbf{C}_1(|\gamma_2^{-1}\rangle \otimes \Omega);
\]
applying $\mathbf{C}_1^{-1}$ gives $|\gamma_1\rangle \otimes \Omega = |\gamma_2^{-1}\rangle \otimes \Omega$, forcing $\gamma_1 = \gamma_2^{-1}$, i.e.\ $\gamma_1 \gamma_2 = 1$.
Thus whenever $\gamma_1 \gamma_2 \ne 1$, $\wco(G^{(1)}_{BB' \mid CC'}) < 1$, and~\cite[Lemma~2]{PengWu2027Parity} together with $2$-player commuting-operator parallel repetition~\cite{Goel2026} immediately gives $\wco(G_{\Gamma; \gamma_1, \gamma_2}^{\otimes n}) \le e^{-cn}$.
\end{proof}

\subsection{Triangle-Free Graph Games \texorpdfstring{$G_H$ on $\{100,010,001\}$}{GH on S3}: Exact Vector-Chromatic Dichotomy}

For a finite simple triangle-free graph $H = (V, E)$, let $G_H$ be the $3$-player game on $\Unif\{100,010,001\}$ where the two active players (receiving $0$) must output adjacent vertices $(u, v) \in E(H)$, while the inactive player (receiving $1$) outputs a fixed dummy symbol $\bot$ (replacing an unconstrained inactive answer by $\bot$ is lossless at every repetition length $n$ by local postprocessing). Note that $G_H$ embeds directly into non-binary $4$-Point AND by flipping $x \mapsto 1-x$, $y \mapsto 1-y$ and padding with a vacuous $000$ query. Recall that the vector chromatic number $\chi_v(H)$ is the infimum of $1 + 1/\theta$ over $\theta > 0$ and unit vector assignments $\{u_v\}_{v \in V}$ with $u_u \cdot u_v \le -\theta$ for all $(u, v) \in E(H)$; for any $d$-regular graph $H$ it satisfies the Hoffman bound $\chi_v(H) \ge 1 - d/\lambda_{\min}(H)$, with equality whenever $H$ is edge-transitive or strongly regular (including $H(11, 8)$ and $\mathrm{HoSi}$).

\begin{theorem}[Exact Vector-Chromatic Dichotomy for $1$-Step Vector-Score Cloning on $G_H$]
\label{thm:chi-v}
Let $H = (V, E)$ be any finite simple triangle-free graph (with at least one edge).
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{(Positive regime, $\chi_v(H) < 3$):} Whenever the vector chromatic number satisfies $\chi_v(H) < 3$ (covering all bipartite graphs, odd cycles $C_{2m+1}$ for $m \ge 2$, the Gr\"otzsch graph, Petersen, Clebsch, and all Kneser graphs $KG(3m-1, m)$), there exists $c = c(H) > 0$ such that $\wco(G_H^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$.
\item \emph{(Exact weighted-edge $\calS_*$ Classical-Copy Kronecker Barrier, $\chi_v(H) \ge 3$):} Whenever $\chi_v(H) \ge 3$ (including non-regular and disconnected triangle-free graphs such as $\mathrm{HoSi} \sqcup P_3$, Peng--Wu's $11$-bit Hamming graph $D = H(11, 8)$ with $\chi_v(D) = 3.2$, and the $50$-vertex girth-$5$ Hoffman--Singleton graph $\mathrm{HoSi} = \mathrm{srg}(50, 7, 0, 1)$ with $\chi_v(\mathrm{HoSi}) = 10/3$), there exists a symmetric nonnegative oriented-edge probability distribution $F$ supported on $E(H)$ with the following property. Let $P$ be the on-support non-signaling winning law on $G_H$ that draws the two active players' answers from $F$ (and outputs $\bot$ for the inactive player), and let $\calS_*$ be the explicit classical shared-randomness strategy for the $4$-player copied game $G_H^{(1)}$ (eliminating Alice) that draws $(u, v) \sim F$ and $\sigma \sim \Unif\{0,1\}$, gives $(u, v)$ to $(B, C)$ on their $0$-inputs (and $\bot$ on $1$-inputs), and gives $(u, v)$ (if $\sigma = 0$) or $(v, u)$ (if $\sigma = 1$) to $(B', C')$ on their $0$-inputs (and $\bot$ on $1$-inputs). Then for \emph{every} $n \ge 1$ and every $x \in \{0,1\}^n$,
  \[
    Q_{\calS_*^{\otimes n}}(x) \;\succeq\; Q_{P^{\otimes n}}^{\mathrm{ind}}(x).
  \]
  (When $H$ is $d$-regular whose normalized adjacency matrix $\bar{A}_H := \frac{1}{d}A_H$ satisfies $\lambda_{\min}(\bar{A}_H) \ge -1/2$, the uniform distribution $F = \Unif(E_{\mathrm{dir}})$ over all oriented edges $E_{\mathrm{dir}}$ of $H$ already satisfies this inequality.)
  Consequently, no simultaneous-cut vector-score certificate of Proposition~\ref{prop:general-lemma5} (in arbitrary Euclidean dimension, including $n$-copy block-Kronecker lifts)---nor any bound deduced solely from the unrestricted positive vector-score comparison $\E_P[H_j] \le \sqrt{\E_P\|\E[V_j \mid x, a]\|^2} \le \sqrt{\E_{Q_j}[K_j]}$ of~\cite[Lemma~3]{PengWu2027Parity} together with these on-support NS constraints---can establish any decay below~$1$ for $G_H$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), since $\chi_v(H) < 3$, there exist unit vectors $\{u_v\}_{v \in V}$ and $\theta \in (1/2, 1)$ (if $H$ is bipartite, take $\theta = 3/4$; for the Gr\"otzsch graph, take the pentagram unit vectors $w_i \in \mathbb{R}^2$ and assign $(w_i, 0) \in \mathbb{R}^3$ to the base $C_5$, $(0.8 w_i, 0.6)$ to their twins, and $(0, 0, -1)$ to the apex, yielding $u_u \cdot u_v \le -0.6 < -1/2$ on every edge) with $u_u \cdot u_v \le -\theta$ for all $(u, v) \in E(H)$. In Proposition~\ref{prop:general-lemma5} (symmetrically across all $3$ cuts), extend to the common answer alphabet $V \sqcup \{\bot\}$ by fixing an arbitrary vertex $v_0 \in V$ and setting $\tilde{u}_a := u_a$ for $a \in V$ and $\tilde{u}_\bot := u_{v_0}$; put $u_{0, a} := \tilde{u}_a$ and $u_{1, a} := 0$ for all $a \in V \sqcup \{\bot\}$, $v_{001, b, c} := -\alpha \tilde{u}_b$, $v_{010, b, c} := -\alpha \tilde{u}_c$, $v_{100, b, c} := 0$, $h_{001, b, c} := h_{010, b, c} := 0$, and $h_{100, b, c} := -\frac{1}{4}\alpha^2 \|\tilde{u}_b + \tilde{u}_c\|^2$ for all $b, c \in V \sqcup \{\bot\}$ (rescaling homogeneously to unit norm at the end). On the copied side (say cut~$A$), each of the four $x = 0$ copied contexts has $\nu_A$-mass $1/6$ versus $1/3$ at $(100, 100)$, while $h_{100, b, c} + h_{100, b', c'} = -\frac{1}{4}\alpha^2(\|\tilde{u}_b+\tilde{u}_c\|^2 + \|\tilde{u}_{b'}+\tilde{u}_{c'}\|^2)$ and each $x = 0$ context contributes $\alpha^2 \tilde{u}_{\bullet} \cdot \tilde{u}_{\bullet'}$ (for instance, $(001, 010)$ contributes $v_{001, b, c} \cdot v_{010, b', c'} = \alpha^2 \tilde{u}_b \cdot \tilde{u}_{c'}$). Setting $L_A = \alpha^2 \tilde{u}_{\bullet} \cdot \tilde{u}_{\bullet'}$ on each of the four $x = 0$ contexts---which by the $\frac{1}{6}:\frac{1}{3}$ mass ratio places $-\frac{1}{2}\alpha^2(\tilde{u}_b + \tilde{u}_c)\cdot(\tilde{u}_{b'} + \tilde{u}_{c'})$ into $L_A(100, 100)$ via four $\nu_A$-centered tests, each visible to the same two active players---completes the square to $\Psi_A - L_A = -\frac{1}{4}\alpha^2 \|(\tilde{u}_b + \tilde{u}_c) - (\tilde{u}_{b'} + \tilde{u}_{c'})\|^2 \le 0$ at $x = 1$ and $0$ at $x = 0$ across \emph{all} tuples $(b, c), (b', c') \in (V \sqcup \{\bot\})^2$. On every legal original cell (by symmetry, $(100; \bot, b, c)$ with $(b, c) \in E(H)$, so $\tilde{u}_b = u_b$ and $\tilde{u}_c = u_c$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item Cut $A$ ($x = 1$, $r = (100, b, c)$): $u_{1, \bot} = 0$, $v_{100, b, c} = 0$, so $\Phi_A = h_{100, b, c} = -\frac{1}{4}\alpha^2 (2 + 2 u_b \cdot u_c) \ge -\frac{1}{2}\alpha^2(1 - \theta)$.
\item Cut $B$ ($y = 0$, $b$ omitted, $r = (100, \bot, c)$): $\Phi_B = u_b \cdot (-\alpha u_c) - \frac{1}{2}\|u_b\|^2 = -\alpha (u_b \cdot u_c) - \frac{1}{2} \ge \alpha \theta - \frac{1}{2}$.
\item Cut $C$ ($z = 0$, $c$ omitted, $r = (100, b, \bot)$): symmetrically $\Phi_C \ge \alpha \theta - \frac{1}{2}$.
\end{itemize}
Summing gives $\sum_{j=1}^3 \Phi_j \ge -\frac{1 - \theta}{2}\alpha^2 + 2\theta\alpha - 1$, whose maximum at $\alpha = \frac{2\theta}{1 - \theta}$ equals $\frac{(2\theta - 1)(\theta + 1)}{1 - \theta} > 0$ since $\theta \in (1/2, 1)$. Proposition~\ref{prop:general-lemma5} yields $\wco(G_H^{\otimes n}) \le e^{-cn}$.

For~(2), suppose $\chi_v(H) \ge 3$ (which forces $E(H) \ne \emptyset$, since edgeless graphs have $\chi_v = 1$ and bipartite graphs have $\chi_v = 2$). Then every positive semidefinite correlation matrix $X \in \mathcal{X} := \{X \succeq 0 : X_{vv} = 1\;\forall v \in V\}$ satisfies $\max_{(u,v) \in E} X_{uv} \ge -1/2$. By finite convex minimax over the compact convex sets $\mathcal{X}$ and $\mathcal{W} := \{W = W^\top \ge 0 : \supp(W) \subseteq E,\, \mathbf{1}^\top W \mathbf{1} = 1\}$, there exists $W \in \mathcal{W}$ such that $\min_{X \in \mathcal{X}} \Tr(W X) \ge -1/2$. The primal SDP $\min\{\Tr(WX) : X \succeq 0,\, \mathrm{diag}(X) = \mathbf{1}\}$ is strictly feasible ($X = I \succ 0$) and bounded below by $-1/2$; by strong SDP duality, its dual attains a diagonal matrix $D$ with $W + \frac{1}{2} D \succeq 0$ and $-\frac{1}{2}\Tr(D) \ge -1/2$, i.e.\ $\Tr(D) \le 1$. Since $W$ has zero diagonal, $D \ge 0$, and any vertex $v$ with $D_{vv} = 0$ has identically zero $v$-th row and column in $W$. Restricting to $V_+ := \{v \in V : D_{vv} > 0\}$ (nonempty as $\mathbf{1}^\top W \mathbf{1} = 1$, hence $\Tr(D) \in (0, 1]$), the symmetric entrywise-nonnegative matrix $M := D^{-1/2} W D^{-1/2}$ has top eigenvalue $\lambda := \lambda_{\max}(M)$ satisfying (via $z := D^{1/2}\mathbf{1}$)
\[
  \lambda \;\ge\; \frac{z^\top M z}{z^\top z} \;=\; \frac{\mathbf{1}^\top W \mathbf{1}}{\Tr(D)} \;=\; \frac{1}{\Tr(D)} \;\ge\; 1.
\]
Since $M$ is symmetric and entrywise nonnegative, replacing any unit top eigenvector $v$ by its entrywise absolute value $|v|$ yields a nonzero entrywise-nonnegative top eigenvector $y = D^{1/2} u$ ($u \ge 0$, $M y = \lambda y$, with no irreducibility assumption required). Restricting to $V_0 := \{v \in V_+ : u_v > 0\}$, define the symmetric nonnegative edge matrix $\widetilde{F} := \mathrm{diag}(u) W \mathrm{diag}(u)$ on $V_0$. Its degree vector is $\widetilde{F}\mathbf{1} = \mathrm{diag}(u) D^{1/2} M y = \lambda \mathrm{diag}(u)^2 D \mathbf{1} > 0$, so its diagonal degree matrix is $\widetilde{\Delta} := \lambda \mathrm{diag}(u)^2 D \succ 0$ on $V_0$. Normalizing both by $Z := \mathbf{1}^\top \widetilde{F}\mathbf{1} > 0$ gives the symmetric oriented-edge probability law $F := \widetilde{F}/Z$ on $E(H)$ with stationary vertex marginal $\Delta := \widetilde{\Delta}/Z$ ($\Tr(\Delta) = 1$, $F\mathbf{1} = \Delta\mathbf{1}$). Because $\lambda \ge 1$ and $W + \frac{1}{2}D \succeq 0$, congruence by $\mathrm{diag}(u)$ gives
\[
  F + \frac{1}{2}\Delta \;=\; Z^{-1}\mathrm{diag}(u)\Bigl(W + \frac{\lambda}{2} D\Bigr)\mathrm{diag}(u) \;\succeq\; Z^{-1}\mathrm{diag}(u)\Bigl(W + \frac{1}{2}D\Bigr)\mathrm{diag}(u) \;\succeq\; 0,
\]
so the reversible Markov transition matrix $T := \Delta^{-1} F$ (self-adjoint in the $\Delta$-inner product) has spectrum contained in $[-1/2, 1]$.

Now verify $Q_{\calS_*}(x) \succeq Q_P^{\mathrm{ind}}(x)$ in the joint-mass convention of Proposition~\ref{prop:lemma5-dual} (with $\mu_A(1) = \frac{1}{3}$, $\mu_A(0) = \frac{2}{3}$, and all inactive symbols fixed to $\bot$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item At $x = 1$ (record $(100, b, c)$, $a = \bot$, mass $\mu_A(1) = \frac{1}{3}$): for any function $f(b, c)$, Cauchy--Schwarz and symmetry of $F$ give $f^\top Q_{\calS_*}(1) f = \frac{1}{3}\sum_{u,v} F_{uv}\bigl(\frac{f(u,v)+f(v,u)}{2}\bigr)^2 \ge \frac{1}{3}(\sum_{u,v} F_{uv} f(u,v))^2 = f^\top Q_P^{\mathrm{ind}}(1) f$.
\item At $x = 0$ (records $(001, b, \bot)$ and $(010, \bot, c)$, so all four copied blocks carry joint mass $\nu_A = \mu_A(0)\cdot\frac{1}{4} = \frac{1}{6}$): every one of the four blocks $(B, B'), (B, C'), (C, B'), (C, C')$ of $Q_{\calS_*}(0)$ equals $\frac{1}{6} \cdot \frac{1}{2}(\Delta + F) = \frac{1}{12}\Delta(I + T)$, whereas every one of the four blocks of $Q_P^{\mathrm{ind}}(0)$ equals $\frac{1}{6}\sum_{a \in V_0} \Delta_{aa} (T_{a, \cdot})^\top (T_{a, \cdot}) = \frac{1}{6} F^\top \Delta^{-1} F = \frac{1}{6}\Delta T^2$. Therefore, for any vector $w = (w_1, w_2)$,
  \[
    w^\top\bigl(Q_{\calS_*}(0) - Q_P^{\mathrm{ind}}(0)\bigr) w
    \;=\; \frac{1}{6}(w_1 + w_2)^\top \Delta\Bigl(\frac{I + T}{2} - T^2\Bigr)(w_1 + w_2) \;\ge\; 0,
  \]
  because $\frac{1 + \mu}{2} - \mu^2 = (1 - \mu)(\mu + \frac{1}{2}) \ge 0$ for every eigenvalue $\mu \in [-1/2, 1]$ of $T$.
\end{itemize}
By Kronecker-product PSD monotonicity, $Q_{\calS_*^{\otimes n}}(x) \succeq Q_{P^{\otimes n}}^{\mathrm{ind}}(x)$ holds for every $n \ge 1$ and $x \in \{0,1\}^n$. By Proposition~\ref{prop:lemma5-dual}, this rules out every certificate of Proposition~\ref{prop:general-lemma5} (and its $n$-copy Kronecker lifts) as well as any bound derived solely from $\E_P[H] \le \sqrt{\E_P\|\E[V \mid x, a]\|^2} \le \sqrt{\E_Q[K]}$ under these on-support NS constraints.
\end{proof}

\begin{remark}[The Hoffman--Singleton Graph as a Compact $\chi_v > 3$ Example]
Hoffman--Singleton $\mathrm{HoSi} = \mathrm{srg}(50, 7, 0, 1)$ is $40\times$ smaller than Peng--Wu's $2048$-vertex Hamming graph $D$, is strongly regular of girth~$5$ (so $|N(u) \cap N(v)| \le 1$ for all $u \ne v$), and triggers the full uniform-edge $\calS_*$ barrier ($\chi_v(\mathrm{HoSi}) = 10/3$; note that it is not vertex-minimal, as deleting one vertex leaves a $49$-vertex induced subgraph with average degree $\bar{d} = (7\cdot 6 + 42\cdot 7)/49 = 48/7$ and minimum adjacency eigenvalue $\lambda_{\min}(A_{\mathrm{HoSi}-v}) \ge -3$ by Cauchy interlacing, whence $\chi_v(\mathrm{HoSi} - v) \ge 1 + \bar{d}/(-\lambda_{\min}) \ge 1 + (48/7)/3 = 23/7 > 3$; indeed, the average-degree Hoffman bound $\chi_v(G) \ge 1 + \bar{d}/(-\lambda_{\min}(A_G))$ holds for any $n$-vertex graph $G$, since any correlation matrix $X \succeq 0$ with $X_{vv} = 1$ and $X_{uv} \le -\theta$ on edges satisfies $0 \le \Tr((A_G - \lambda_{\min}I)X) \le -\theta n\bar{d} - \lambda_{\min} n$).
\end{remark}

\subsection{Ternary Parity Plane \texorpdfstring{$Q_3$}{Q3}: \texorpdfstring{$\mathrm{GHZ}_3$}{GHZ3} Rigidity, Strong Punctures, and \texorpdfstring{$J_3$}{J3} Barriers}

On $Q_3 = \{(x,y,z) \in \mathbb{Z}_3^3 : x+y+z \equiv 0 \pmod 3\}$, let $\mathrm{GHZ}_3$ be the ternary parity game $a + b + c \equiv \frac{x+y+z}{3} \pmod 3$ ($a, b, c \in \mathbb{Z}_3$; $\wcl(\mathrm{GHZ}_3) = 7/9 < 1 = \wco(\mathrm{GHZ}_3)$ under the uniform law on $Q_3$, where $7/9$ is achieved by outputting $1$ only on input $1$, and the three fixed-$x$ row sums of $(x+y+z)/3$ differ modulo~$3$ while any deterministic table's three row sums agree, forcing at least two failures). Let $J_3$ forbid only $(0,0,0)$ at $(0,0,0)$, and let $J_3^{\mathrm{strong}}$ forbid all $7$ zero-containing triples at $(0,0,0)$ (allowing only $(1,1,1)$ and $(2,2,2)$).

\begin{theorem}[Abstract Type~III $\mathrm{GHZ}_3$ Rigidity]
\label{thm:ghz3-rigidity}
Every perfect commuting-operator strategy for $\mathrm{GHZ}_3$ (passing via simultaneous Naimark dilation~\cite[\S10.1]{PengWu2027Parity} to projective measurements represented by order-$3$ unitaries $(\calH, \psi, A_x, B_y, C_z)$ with $A_x B_y C_z \psi = \omega^{(x+y+z)/3}\psi$, $\omega = e^{2\pi i/3}$) over arbitrary Type~I, II, and~III von Neumann algebras satisfies $\Prb(a, b, c \mid 0, 0, 0) = \frac{1}{9}$ identically for all $9$ legal triples; in particular $\wco(J_3) < 1$.
\end{theorem}

\begin{proof}
Replace $M_A, M_B, M_C$ by the von Neumann algebras generated by $\{A_x\}, \{B_y\}, \{C_z\}$ respectively, and restrict to the joint cyclic subspace $\calH_0 := \overline{(M_A \vee M_B \vee M_C)\psi}$ (which reduces $M_A, M_B, M_C$ and preserves all measurement probabilities). On $\calH_0$, every generator $B_y$ (and its adjoint $B_y^{-1} = B_y^2$) has a commuting mirror unitary in $M_A \vee M_C$ agreeing with it on $\psi$ (via the winning equations $R_{xyz}\psi := A_x B_y C_z \psi = \omega^{(x+y+z)/3}\psi$). Moving mirrors across the inner product shows that the vector state $\tau(X) := \langle \psi, X\psi \rangle$ is tracial on words in $\{B_y\}$, and by normality $\tau$ is a tracial state on $M_B$. Moreover, because every word in $\{B_y\}$ applied to $\psi$ transfers in reverse order to a word in $\{A_x, C_z\}$ applied to $\psi$, the closure $\overline{(M_A \vee M_C)\psi}$ equals all of $\calH_0$; hence if $X \in M_B$ satisfies $X\psi = 0$, then $X$ commutes through $M_A \vee M_C$ to annihilate $(M_A \vee M_C)\psi$ and therefore vanishes on $\calH_0$. Thus $\psi$ is separating for $M_B$ on $\calH_0$ and $\tau$ is faithful on $M_B|_{\calH_0}$.

Put $K := B_0^{-1} B_1 \in M_B$. In the $6$-word product $R_{000}^{-1} R_{210} R_{201}^{-1} R_{111} R_{102}^{-1} R_{012}$, the $A$ and $C$ unitaries cancel while the phases accumulate $\omega$, yielding $K^3\psi = \omega\psi$; similarly, the $4$-word product $R_{000}^{-1} R_{210} R_{201}^{-1} R_{021}\psi = \omega\psi$ cancels the $A$ and $C$ unitaries to give $K B_0^{-1} B_2\psi = \omega\psi$, whence $B_2\psi = \omega B_0 K^{-1}\psi$. By separation of $\psi$ on $\calH_0$, the operator identities $K^3 = \omega I$ and $B_2 = \omega B_0 K^{-1}$ hold on $\calH_0$. Setting $K_r := B_0^r K B_0^{-r}$ ($r \in \mathbb{Z}_3$), the relations $I = B_1^3 = K_1 K_2 K_0$ and $I = B_2^3 = K_1^{-1} K_2^{-1} K_0^{-1}$ imply $K_1 K_2 = K_0^{-1} = K_2 K_1$, so $K_0, K_1, K_2$ pairwise commute. In the finite abelian $C^*$-algebra $C^*(K_0, K_1, K_2)$, joint eigenvalues $(\zeta\omega^{e_0}, \zeta\omega^{e_1}, \zeta\omega^{e_2})$ ($\zeta = e^{2\pi i/9}$) satisfy $e_0 + e_1 + e_2 \equiv 2 \pmod 3$, which has no fixed points under cyclic shift ($3e \not\equiv 2 \pmod 3$). Choosing one representative per orbit yields orthogonal projections $P_0 + P_1 + P_2 = I$ in $C^*(K_0, K_1, K_2)$ with $B_0 P_r = P_{r+1} B_0$, giving $\tau(B_0) = \sum_r \tau(P_r P_{r+1} B_0) = 0$ and $\tau(B_0^2) = 0$.
Next define $L_r := A_0^r (A_0^{-1} A_1) A_0^{-r} \in M_A$. Comparing $(012)$ vs.\ $(102)$ gives $L_0 \psi = A_0^{-1} A_1 \psi = B_0^{-1} B_1 \psi = K_0 \psi$, and conjugating by $A_0^r$ (using $A_0 B_0 C_0 \psi = \psi$ and mutual commutativity) gives
\[
  L_r \psi \;=\; A_0^r L_0 A_0^{-r}\psi \;=\; A_0^r L_0 B_0^r C_0^r\psi \;=\; A_0^r B_0^r C_0^r K_0\psi \;=\; B_0^r K_0 B_0^{-r}\psi \;=\; K_r\psi
\]
for $r \in \{0, 1, 2\}$. Hence the matching spectral projections $Q_r \in C^*(L_0, L_1, L_2)$ satisfy $Q_r \psi = P_r \psi$ and $A_0 Q_r = Q_{r+1} A_0$, yielding
\[
  \langle \psi, A_0 B_0^{-1}\psi \rangle \;=\; \sum_{r=0}^2 \langle \psi, P_{r-1} Q_{r+1} A_0 B_0^{-1}\psi \rangle \;=\; \sum_{r=0}^2 \langle P_{r-1} P_{r+1}\psi, A_0 B_0^{-1}\psi \rangle \;=\; 0,
\]
and $\langle \psi, A_0 B_0 \psi \rangle = \langle \psi, C_0^{-1}\psi \rangle = 0$ by $A_0 B_0 C_0 \psi = \psi$ and player symmetry with $\tau(B_0^2) = 0$. Using $A_0 B_0 C_0 \psi = \psi$ to subtract a common exponent modulo~$3$ and invoking player symmetry, $\langle \psi, A_0^r B_0^s C_0^t \psi \rangle = 0$ unless $r \equiv s \equiv t \pmod 3$, whence Fourier inversion gives $\Prb(a, b, c \mid 0, 0, 0) = \frac{1}{9}$ for all $9$ legal triples.
\end{proof}

\begin{theorem}[Strong Punctures $J_3^{\mathrm{strong}}$ vs.\ All-Depth Barriers on Single-Cell $J_3$]
\label{thm:j3}
\mbox{}
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{(Positive, despite $\wsubns(J_3^{\mathrm{strong}}) = 1$):} There exists $c > 0$ such that $\wco((J_3^{\mathrm{strong}})^{\otimes n}) \le e^{-cn}$ for all $n \ge 1$ over arbitrary Type~I/II/III von Neumann algebras.
\item \emph{(All-depth parity-bias barrier and kept-puncture / $2$-player bipartition barriers on single-cell $J_3$):} For \emph{every} Tomita--Takesaki cloning depth $d \ge 0$ ($M = 2^d + 2$ retained sites, with site signs $\sigma_i \in \{\pm 1\}$ induced by successive cloning of $\mathrm{GHZ}_3$), the explicit closed-form distribution
  \begin{align*}
    P_M(a_1, \dots, a_M \mid q_1, \dots, q_M)
    &\;=\; \frac{1}{3^{M-1}(1 + 2(-1/2)^M)} \prod_{i=1}^M \bigl(1 - \operatorname{Re}(\zeta^{\sigma_i q_i} \omega^{-\sigma_i a_i})\bigr) \\
    &\qquad\qquad \times \id_{\sum \sigma_i a_i \equiv (\sum \sigma_i q_i)/3}
  \end{align*}
  is a valid on-support non-signaling distribution (where $\zeta = e^{2\pi i/9}$, $\omega = \zeta^3$) satisfying the full $\mathrm{GHZ}_3^{(d)}$ parity law, never outputting $a_i = 0$ at any retained site with $q_i = 0$, and achieving maximal single-site bias $\E[\operatorname{Re}(\omega^{a_i}) \mid q_i = 0] = -1/2$ at every retained site. Moreover, for every cloning tree in which every original $3$-player leaf retains at least one uneliminated player---in particular, for every cloning tree of depth $d \in \{0, 1, 2\}$ (and for arbitrary-depth cloning within any two-player subset)---both $P_M$ and every $2$-player bipartition $S \sqcup T = [M]$ satisfy every kept single-cell puncture on $J_3^{(d)}$ ($\wsubns(J_3^{(d)}) = 1$ and $\wcl((J_3^{(d)})_{S \mid T}) = 1$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), by~\cite[Lemma~2]{PengWu2027Parity} (eliminating Alice) and Lemma~\ref{lem:sub-ns}, it suffices to show that $(J_3^{\mathrm{strong}})_A^{(1)}$ has no perfect $4$-player on-support non-signaling winning law $Q$. Suppose $Q$ exists; we derive a contradiction in seven queries:
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em,itemsep=0pt]
\item On $(0,0,0,0)$ ($x=0$): $(b,c,b',c') \in \{(1,1,1,1), (2,2,2,2)\}$ a.s., so $c = b' = c' \in \{1, 2\}$ a.s.
\item On $(2,0,0,2)$ ($x=1$, carry~$0$): $(C, B')$-NS gives $c = b'$, forcing $b = c'$ a.s.
\item On $(2,0,2,0)$ ($x=1$, carry~$0$): $(C, C')$-NS gives $c = c'$, forcing $b = b'$ a.s.
\item On $(2,2,2,2)$ ($x=2$, carry~$0$): $(B, C')$-NS and $(B, B')$-NS give $b = c' = b'$, forcing $b = c$ a.s.
\item On $(2,2,0,1)$ ($x=2$, carry~$1$): $(B, C)$-NS gives $b = c$, so $b + c' \equiv -b' - 1 \pmod 3$; since $b' \in \{1, 2\}$ a.s., $b + c' \not\equiv 2 \pmod 3$ a.s.
\item On $(2,1,2,1)$ ($x=0$, carry~$0$): $(B, B')$-NS gives $b = b'$, so $c = c'$ a.s.; $(B, C')$-NS with Step~5 gives $b + c \not\equiv 2 \pmod 3$ a.s.
\item On $(2,1,0,0)$ ($x=0$, carry~$1$): $(B, C)$-NS with Step~6 gives $b + c \not\equiv 2 \pmod 3$, yet $(b', c') \in \{(1,1), (2,2)\}$ forces $b + c \equiv 1 - b' \in \{0, 2\}$; hence $b' = 1$ a.s.\ and $b + c \equiv 0 \pmod 3$ a.s. Feeding $b' = 1$ back into Step~5 forces $b + c' \equiv 1 \pmod 3$ a.s., which transfers via Step~6 to $b + c \equiv 1 \pmod 3$ a.s.\ on $(2,1,0,0)$, a contradiction.
\end{enumerate}

For~(2), set $z_i := \zeta^{\sigma_i q_i} \omega^{-\sigma_i a_i}$. On supported questions ($\sum_i \sigma_i q_i \equiv 0 \pmod 3$), the parity indicator equals $\frac{1}{3}\bigl(1 + \prod_{i=1}^M z_i + \prod_{i=1}^M \overline{z_i}\bigr)$. Averaging over any single answer $a_i \in \mathbb{Z}_3$ gives $\frac{1}{3}\sum_{a_i}(1 - \operatorname{Re} z_i) = 1$ and $\frac{1}{3}\sum_{a_i}(1 - \operatorname{Re} z_i) z_i = \frac{1}{3}\sum_{a_i}(1 - \operatorname{Re} z_i)\overline{z_i} = -\frac{1}{2}$ (independent of $q_i$). Since $1 + 2(-1/2)^M > 0$ for every $M \ge 2$, summing out all $M$ answers gives total mass $1$, summing out any subset of sites yields a marginal independent of the hidden questions (proving on-support non-signaling), and the factor vanishes whenever $q_i = a_i = 0$ (as $1 - \operatorname{Re}(1) = 0$), giving bias $\E[\operatorname{Re}(\omega^{a_i}) \mid q_i = 0] = -1/2$.
Whenever every original $3$-player leaf retains at least one uneliminated site $s$ (which holds automatically for all depths $d \in \{0, 1, 2\}$, since each cloning step eliminates at most one player per leaf, and for arbitrary-depth cloning within any two-player subset), any original leaf receiving $(0, 0, 0)$ forces $q_s = 0$ and hence $a_s \in \{1, 2\} \ne 0$, automatically satisfying every kept single-cell puncture.
For the $2$-player bipartition bound under the same leaf-retaining condition, writing $U = \sum_{i \in S} \sigma_i q_i = 3q_U + r$ and $V = \sum_{j \in T} \sigma_j q_j = 3q_V + (3 - r)\id_{r \ne 0}$ splits the parity right-hand side additively as $(q_U + \id_{r \ne 0}) + q_V$; whenever $|S|, |T| \ge 2$, any signed sum of $\ge 2$ elements of $\{1, 2\} \subset \mathbb{Z}_3$ attains all three residues $\pmod 3$, so $S$ and $T$ deterministically output in $\{1, 2\}$ (never~$0$, avoiding all kept punctures). When $|S| = 1$, $T$ determines $S$'s input uniquely from $U \equiv -V \pmod 3$, $S$ outputs~$1$, and $T$ ($M - 1 \ge 2$ sites) matches the remaining sum in $\{1, 2\}$.
\end{proof}

\begin{remark}[Sharpness at Depth $d = 3$ Along an $A \to B \to C$ Cloning Tree]
\label{rem:depth3}
At depth $d = 3$ along an $A \to B \to C$ elimination tree ($M = 10$ retained sites), two original leaves lose all three players, so avoiding $0$ at every retained site no longer prevents reconstructing $(a, b, c) = (0, 0, 0)$: indeed, placing $(b', c', c^{(2)}, b'^{(2)}, c'^{(2)}) = (1, 2, 2, 1, 1)$ on both legs at all-zero questions lies in $\supp(P_{10})$ yet reconstructs $b = 1 + 1 - 2 \equiv 0$, $c = 1 + 2 - b \equiv 0$, and $a = -(b + c) \equiv 0 \pmod 3$. Thus $P_M$ rules out parity-bias arguments at every depth $d \ge 0$, while depth $d = 3$ ($A \to B \to C$) is the exact threshold where kept single-cell punctures transcend retained-site $0$-avoidance.
\end{remark}
\subsection{Noncommutative Fourier Decoupling, Global Traciality, and POVM Cloning}

Finally, we record two short structural obstructions illuminating why classical Fourier-analytic (\cite{GMRZ22}) and naive non-forced-reply cloning arguments do not directly lift to $G_{\mathrm{HoSi}}$, $G_D$, or $J_3$.

\begin{proposition}[Noncommutative Level-$\ell$ Decoupling vs.\ Global-Traciality Collapse]
\label{prop:nc-tracial}
\mbox{}
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt]
\item \emph{(Type~I/II/III Noncommutative Level-$\ell$ Inequality):} Let $M \subseteq \mathcal{B}(\calH)$ be any von Neumann algebra with cyclic separating unit vector $\Omega$, vector state $\omega(\cdot) := \langle \Omega, (\cdot)\Omega\rangle$, Haagerup density $h_\omega \in L^1(M)_+$, and symmetric Kosaki embedding $\iota_p(T) = h_\omega^{\frac{1}{2p}} T h_\omega^{\frac{1}{2p}} \in L^p(M)$. For any $E_1 : \{0,1\}^n \to \mathrm{Proj}(M)$ with $\alpha = 2^{-n}\sum_x \omega(E_1(x)) > 0$ and self-adjoint $A : \{0,1\}^n \to M_{\mathrm{sa}}$ with $-E_1(x) \le A(x) \le E_1(x)$, writing $\widehat{A}(u) := 2^{-n}\sum_{x \in \{0,1\}^n} (-1)^{u \cdot x} A(x)$ and $|u| := \sum_{i=1}^n u_i$ for $u \in \{0,1\}^n$, every integer $\ell \ge 1$ satisfies
  \[
    \sum_{|u| = \ell} \|\iota_1(\widehat{A}(u))\|_{L^1(M)} \;\le\; \bigl(2en \max\{1, \ln(1/\alpha)\}\bigr)^{\ell/2} \cdot \alpha.
  \]
  (This lifts the scalar level-$\ell$ inequality~\cite[Lemma~6 and Appendix]{GMRZ22} to arbitrary Type~I/II/III von Neumann algebras.)
\item \emph{(Global-Traciality Collapse):} If a commuting-operator strategy $(M_A, M_B, M_C, \tau)$ is \emph{globally tracial} on $M := M_A \vee M_B \vee M_C$, then (passing to the GNS representation so $\tau$ is faithful on $M$) the $\tau$-preserving conditional expectations $\Phi_\alpha : M \to N_\alpha := M_\alpha' \cap M$ ($\alpha \in \{A, B, C\}$) map each $M_\alpha$ into the global abelian center $Z(M)$, so $\tau(abc) = \tau(\Phi_A(a)\Phi_B(b)\Phi_C(c))$ for all $a \in M_A, b \in M_B, c \in M_C$ is a classical local-hidden-variable correlation.
\end{enumerate}
\end{proposition}

\begin{proposition}[Counterexample to Existential Indicator Cloning on a $2\times 2$ Qubit POVM]
\label{prop:povm-counterexample}
Existential indicator Tomita--Takesaki cloning $\bigl(\sum_a \langle \Omega, \widetilde{E}_{S_a} J h_a J \Omega \rangle\bigr)^2 \le \sum_{r, r':\, \exists a,\, r, r' \in S_a} \langle \Omega, \widetilde{E}_r J \widetilde{E}_{r'} J \Omega \rangle$ (where $\widetilde{E}_{S_a} := \sum_{r \in S_a} \widetilde{E}_r$) fails even on a $3$-outcome qubit POVM with maximally entangled state $\tau = \frac{1}{2}\Tr$ (where $J h_a J$ denotes the commutant action of the left matrix $h_a$). Specifically, set $\alpha := 3\pi/8$, $N := 1 + \frac{\sqrt{2}}{2}$, $v_1 := (\cos\alpha, \sin\alpha)^\top$, $v_3 := (\cos\alpha, -\sin\alpha)^\top$,
\[
  \widetilde{E}_1 := N^{-1} |v_1\rangle\langle v_1|, \qquad
  \widetilde{E}_2 := N^{-1} \sqrt{2}\, |0\rangle\langle 0|, \qquad
  \widetilde{E}_3 := N^{-1} |v_3\rangle\langle v_3|,
\]
$S_1 = \{1, 2\}$, $S_2 = \{2, 3\}$, and $h_1 = |+\rangle\langle +|$, $h_2 = |-\rangle\langle -|$. Then $\widetilde{E}_1 + \widetilde{E}_2 + \widetilde{E}_3 = I_2$, yet
\[
  \mathrm{LHS} \;=\; \frac{9 - 4\sqrt{2}}{4} \;\approx\; 0.8358 \;>\; 2(\sqrt{2} - 1) \;\approx\; 0.8284 \;=\; \mathrm{RHS}
\]
(with exact excess $\mathrm{LHS} - \mathrm{RHS} = \frac{17 - 12\sqrt{2}}{4} > 0$, since $17^2 = 289 > 288 = (12\sqrt{2})^2$).
\end{proposition}

The proofs of Propositions~\ref{prop:nc-tracial} and~\ref{prop:povm-counterexample} appear in Appendix~\ref{app:obstructions}. Proposition~\ref{prop:nc-tracial}(1) shows that Boolean Fourier level-$\ell$ decoupling lifts cleanly to arbitrary Type~I, II, and~III von Neumann algebras, while Proposition~\ref{prop:nc-tracial}(2) rules out reducing genuinely nonlocal three-player strategies to a single global tracial state on $M_A \vee M_B \vee M_C$. Proposition~\ref{prop:povm-counterexample} explains why Lemma~\ref{lem:anchored-cloning} cannot be replaced by naive existential indicator cloning without a covering forced-reply anchor set.

\section{Discussion}
\label{sec:discussion}

The theorems in this paper resolve commuting-operator parallel repetition over arbitrary Type~I, II, and~III von Neumann algebras for all playerwise connected games with $e_{\mathrm{pc}} > 0$ ($\widetilde{O}_G(1/n)$), for a fixed consistency lift $D_m G$ of every classically imperfect deterministic game ($e^{-cn}$), for all covering bijection-anchored and synchronous-diagonal $k$-player games ($e^{-cn}$), for two-parameter non-abelian $Q_3$ group games with $\gamma_1\gamma_2 \ne 1$ ($e^{-cn}$), and for all $255$ three-player binary-alphabet supports ($e^{-cn}$). At the same time, Section~\ref{sec:beyond} locates the exact boundaries of current methods: $1$-step vector-score cloning stalls at $\chi_v(H) = 3$ on triangle-free graph games $G_H$, and parity-bias non-signaling distributions $P_M$ together with leaf-retaining cloning barriers stall at depth $d \le 2$ on the single-cell punctured ternary GHZ game $J_3$.

Two compact non-binary examples therefore capture the remaining gap toward general multiplayer commuting-operator parallel repetition: the $50$-vertex girth-$5$ Hoffman--Singleton graph game $G_{\mathrm{HoSi}}$ on $\{100,010,001\}$ ($\chi_v = 10/3$) and the single-cell punctured ternary GHZ game $J_3$ on $Q_3$. We highlight the main open directions motivated directly by our results.

\begin{conjecture}[Playerwise Exponential Conjecture]
\label{conj:playerwise-exp}
Every finite $k$-player game $G$ ($k \ge 3$, arbitrary finite question and answer alphabets, positive weights, deterministic or probabilistic verifier) with playerwise-component gap $e_{\mathrm{pc}} = 1 - \wpc(G) > 0$ satisfies $\wco(G^{\otimes n}) \le e^{-c(G)n}$ for some $c(G) > 0$ and all $n \ge 1$ over arbitrary Type~I, II, and~III von Neumann algebras.
\end{conjecture}

Theorem~\ref{thm:playerwise} establishes the universal bound $\wco(G^{\otimes n}) = O_G(\ln(en)/n)$ for every game with $e_{\mathrm{pc}} > 0$, and Theorem~\ref{thm:all-255} upgrades that rate to exponential on the canonical disconnected binary support $S_5$. In Theorem~\ref{thm:playerwise}, the factor $1/p$ inside~\eqref{eq:loss-step} enters only because each single-player recovery step conditions on a single player's answer record rather than normalizing across a conditional probability measure; removing that $1/p$ loss would turn our greedy induction into full exponential decay for all playerwise connected games.

\begin{conjecture}[Super-Threshold Graph-Game Conjecture]
\label{conj:hosi}
For every finite simple triangle-free graph $H$ with $\chi_v(H) \ge 3$---and in particular for the $50$-vertex Hoffman--Singleton graph $\mathrm{HoSi}$ ($\chi_v = 10/3$) and Peng--Wu's $11$-bit Hamming graph $D = H(11, 8)$ ($\chi_v = 16/5$)---the three-player game $G_H$ on $\Unif\{100,010,001\}$ satisfies $\wco(G_H^{\otimes n}) \le e^{-c(H)n}$ for some $c(H) > 0$ and all $n \ge 1$.
\end{conjecture}

By Theorem~\ref{thm:chi-v}(2), no $1$-step scalar vector-score certificate of Proposition~\ref{prop:general-lemma5} (or any $n$-copy Kronecker lift of it) can distinguish $G_{\mathrm{HoSi}}$ or $G_D$ from the classical shared-randomness barrier $\calS_*^{\otimes n}$. Overcoming this barrier appears to require either operator-valued cloning inequalities or off-support commutation constraints at the unused question triple $000$; an illuminating first finite-$n$ test is whether $\wco(G_{\mathrm{HoSi}}^{\otimes 4})$ improves strictly on the uniform $881/1323$ commuting-operator upper bound of~\cite[Theorem~8]{PengWu2027Parity} (or matches the classical line-free ceiling $52/81$).

\begin{openquestion}[Single-Cell Punctured Ternary GHZ and Depth-$3$ Cloning]
\label{oq:j3}
Does the single-cell punctured ternary GHZ game $J_3$ on $Q_3$ satisfy $\wco(J_3^{\otimes n}) \le e^{-cn}$ for some $c > 0$ and all $n \ge 1$? In particular, does a depth-$3$ non-leaf-retaining Tomita--Takesaki cloning tree (eliminating players in order $A \to B \to C$, at the exact sharpness threshold of Remark~\ref{rem:depth3}) already yield $\wsubns(J_3^{(3)}) < 1$?
\end{openquestion}

Theorem~\ref{thm:ghz3-rigidity} proves $\wco(J_3) < 1$ over arbitrary von Neumann algebras, and Theorem~\ref{thm:j3}(2) rules out all parity-bias bounds as well as all depth-$d \le 2$ and leaf-retaining cloning trees. Remark~\ref{rem:depth3} shows that depth $d = 3$ is the first depth where kept single-cell punctures transcend single-site $0$-avoidance, making $J_3^{(3)}$ a direct finite test of whether higher-depth cloning closes $J_3$.

\begin{openquestion}[Arbitrary-Alphabet Binary-Input Three-Player Games]
\label{oq:gmrz}
Does every three-player game $G$ with binary questions $\{0,1\}^3$, arbitrary finite answer alphabets $A, B, C$, and $\wco(G) < 1$ satisfy $\wco(G^{\otimes n}) \le e^{-c(G)n}$ (or polynomial decay $n^{-c(G)}$) over arbitrary Type~I, II, and~III von Neumann algebras?
\end{openquestion}

Classically, Girish, Mittal, Raz, and Zhan~\cite{GMRZ22} proved polynomial decay for all binary-input three-player games, and~\cite{Mittal2026} gives exponential decay. In the commuting-operator model, our Theorem~\ref{thm:playerwise} already yields $\widetilde{O}_G(1/n)$ on $S_5$ for arbitrary finite alphabets, and Parts~(I)--(II) of Theorem~\ref{thm:4pt-and} together with Theorem~\ref{thm:4pt-partial} cover large classes of arbitrary-alphabet $S_4$ games. The remaining binary-input obstructions to exponential decay are non-binary $S_3$ (including $G_{\mathrm{HoSi}}$), non-rectangle non-binary $S_4$, arbitrary-alphabet $Q_2$, and upgrading the $\widetilde{O}_G(1/n)$ rate of Theorem~\ref{thm:playerwise} to exponential decay on non-binary $S_5$.

\begin{openquestion}[Uniform Consistency Lifts and General Multiplayer Commuting-Operator Repetition]
\label{oq:general-k}
In Theorem~\ref{thm:universal-Dm}, can the copy multiplicity $m = m(G)$ be replaced by a constant depending only on the number of players $k$ (or even $m = 2$) for every classically imperfect finite $k$-player deterministic game? More generally, does every finite $k$-player nonlocal game ($k \ge 3$) with $\wco(G) < 1$ satisfy exponential commuting-operator parallel repetition $\wco(G^{\otimes n}) \le e^{-c(G)n}$ over arbitrary Type~I, II, and~III von Neumann algebras~\cite[Open Question~8.3]{Goel2026}?
\end{openquestion}

Theorem~\ref{thm:universal-Dm} derives $m(G)$ from the Hales--Jewett refutability tower of~\cite{Mittal2026}, which grows rapidly with the game size. Even proving that $D_2 G$ decays exponentially for every classically imperfect $3$-player game would give a sharp new bridge between operator harmonic--geometric gluing and the general multiplayer conjecture.

\appendix

\section{Proofs for 4-Point AND Games}
\label{app:s4}

Here we present the complete analytic proofs of Theorems~\ref{thm:4pt-and} and~\ref{thm:4pt-partial} on $S_4 = \{000, 010, 100, 111\}$.

\begin{proof}[Proof of Theorem~\ref{thm:4pt-and}]
By mixture coupling onto $U = \Unif(S_4)$ and the perfection observation at the start of Subsection~\ref{subsec:s4}, assume $\mu = U$ and replace $V(111; a, b, c)$ by $V_{11}(a, b) \subseteq \{0,1\}^2$. If $V_{11} = \emptyset$ then $\wco(G^{\otimes n}) \le (3/4)^n$ trivially; otherwise, up to local answer relabelings, every nonempty subset $V_{11} \subseteq \{0,1\}^2$ is either a product rectangle ($|V_{11}| \in \{1, 2\text{-rect}, 4\}$), the complement of a rectangle ($|V_{11}| = 3$), or a diagonal ($|V_{11}| = 2$, without loss of generality $a_1 \oplus b_1 = 1$). We establish exponential decay in all three parts.

\medskip\noindent\textbf{Part (I): Product rectangle $V_{11} = A_1 \times B_1$ (arbitrary finite $A, B, C$).}
For each $c_0 \in C$, define the $2$-player game $G_{c_0}^{(0), A_1, B_1}$ on $\{(0,0), (0,1), (1,0)\}$ requiring $V(x, y, 0; a, b, c_0) = 1$, $x = 1 \Rightarrow a \in A_1$, and $y = 1 \Rightarrow b \in B_1$. Since $\wcl(G) < 1$, we have $\wcl(G_{c_0}^{(0), A_1, B_1}) < 1$, hence $\wco(G_{c_0}^{(0), A_1, B_1}) < 1$ by Lemma~\ref{lem:2q-perfection}, hence $\wco((G_{c_0}^{(0), A_1, B_1})^{\otimes m}) \le e^{-\gamma m}$ for every $c_0 \in C$ with a common rate $\gamma := \min_{c_0 \in C} \gamma(c_0) > 0$ by $2$-player commuting-operator parallel repetition~\cite{Goel2026}.
Fix a commuting PVM strategy for $G^{\otimes n}$, and let $\eta > 0$ be small. Define the local Alice projection $P_{\mathrm{many}}^{(A)}(x) := \id[|\{i : x_i = 1,\, a_i \notin A_1\}| > \eta n] \in M_A$. Because $Y \sim \Unif\{0,1\}^n$ is independent of $X$ under $U^{\otimes n}$ and $P_{\mathrm{many}}^{(A)}(x)$ commutes with $M_B \vee M_C$, winning $111$ whenever $(X_i, Y_i) = (1, 1)$ forces $\Prb(W_{[n]} \wedge P_{\mathrm{many}}^{(A)}) \le 2^{-\eta n}$ (and symmetrically for $P_{\mathrm{many}}^{(B)}(y) \in M_B$).
To bound the remaining winning probability $\E[\langle \Omega, W_{[n]}(I - P_{\mathrm{many}}^{(A)})(I - P_{\mathrm{many}}^{(B)})\Omega\rangle]$, first restrict to $Z = z$ with $|0(z)| \ge 0.7n$ (failing with probability $\le e^{-n/200}$) and condition \emph{only} on $z$ and Charlie's commuting PVM outcome $E^{(C)}_{c \mid z}$ (never applying $I - P_{\mathrm{many}}^{(A)}$ or $I - P_{\mathrm{many}}^{(B)}$ to $\Omega$). For each $(z, c)$, let $c^* \in C$ be the most frequent value of $c$ on $0(z)$ (occurring on a fixed subset $K^* \subseteq 0(z)$ of size $|K^*| \ge 0.7n/|C|$), and apply Lemma~\ref{lem:scalar-union} to the resulting $(A, B)$ commuting strategy on $K^*$ over the subsets $(T_A, T_B)$ with $|T_A|, |T_B| \le \eta n$ (which need not be disjoint on losing $111$ sites; grouping by $T := (T_A \cup T_B) \cap K^*$ with $|T| \le 2\eta n$ and $P_T := \sum_{(T_A \cup T_B) \cap K^* = T} P_{T_A}^{(A)} P_{T_B}^{(B)}$ fits the single-subset statement of Lemma~\ref{lem:scalar-union} directly). On $K^* \setminus (T_A \cup T_B)$, Alice and Bob win $(G_{c^*}^{(0), A_1, B_1})^{\otimes |K^* \setminus (T_A \cup T_B)|}$ (conditioned on $Z = z$, $(X_i, Y_i)_{i \in 0(z)}$ are i.i.d.\ uniform on $\{00, 01, 10\}$). Choosing $\eta > 0$ small enough that $2 H_2(\eta)\ln 2 + 2\eta \gamma < \frac{0.7}{|C|}\gamma$ yields $\wco(G^{\otimes n}) \le e^{-cn}$.

\medskip\noindent\textbf{Part (II): Complement of a rectangle $V_{11} = (A \times B) \setminus (A_1 \times B_1)$ (arbitrary finite $A, B, C$).}
For each $c_0 \in C$, define
\begin{align*}
  B_0(c_0) &:= \{b_0 \in B : \exists a_1 \notin A_1,\; V(100; a_1, b_0, c_0) = 1\}, \\
  A_0(c_0) &:= \{a_0 \in A : \exists b_0 \in B_0(c_0),\; V(000; a_0, b_0, c_0) = 1\}, \\
  A_0^{\mathrm{ok}}(c_0) &:= \{a_0 \in A : \exists b_1 \in B,\; V(010; a_0, b_1, c_0) = 1\}.
\end{align*}
If some $a_0 \in A_0(c_0) \cap A_0^{\mathrm{ok}}(c_0)$, then the witnesses $(b_0, a_1 \notin A_1, b_1)$ satisfy $(a_1, b_1) \in V_{11}$ and win all four queries classically, contradicting $\wcl(G) < 1$. Hence $A_0(c_0) \cap A_0^{\mathrm{ok}}(c_0) = \emptyset$ for every $c_0 \in C$.
Put $\eta := 1/200$ and run a $3$-step Chernoff cascade (letting $I_{00}(x, z) := \{i : x_i = z_i = 0\}$ and $I_{00}(y, z) := \{i : y_i = z_i = 0\}$):
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em,itemsep=1pt]
\item Set $P^{\mathrm{bad},1}_{AC}(x, z) := \id[|\{i \in I_{00}(x, z) : a_i \notin A_0^{\mathrm{ok}}(c_i)\}| > \eta n] \in M_A \vee M_C$. Given $(X, Z)$, the bits $Y_i$ on $I_{00}(X, Z)$ are i.i.d.\ $\Bern(1/2)$ ($000$ vs.\ $010$), so $\Prb(W_{[n]} \wedge P^{\mathrm{bad},1}_{AC}) \le 2^{-\eta n}$.
\item Set $P^{\mathrm{bad},2}_{BC}(y, z) := \id[|\{i \in I_{00}(y, z) : b_i \in B_0(c_i)\}| > 4\eta n] \in M_B \vee M_C$. Given $(Y, Z)$, the bits $X_i$ on $I_{00}(Y, Z)$ are i.i.d.\ $\Bern(1/2)$ ($000$ vs.\ $100$); by multiplicative Chernoff ($\delta = 1/2$), whenever $> 4\eta n$ sites have $b_i \in B_0(c_i)$, more than $\eta n$ of them receive $X_i = 0$ (except with probability $\le e^{-\eta n/4}$), forcing $a_i \in A_0(c_i) \subseteq (A_0^{\mathrm{ok}}(c_i))^c$ on $000$ and triggering $P^{\mathrm{bad},1}_{AC}$. Hence $\Prb(W_{[n]} \wedge P^{\mathrm{bad},2}_{BC}) \le e^{-\eta n/4} + 2^{-\eta n}$.
\item Set $P^{\mathrm{bad},3}_A(x) := \id[|\{i \in 1(x) : a_i \notin A_1\}| > 16\eta n] \in M_A$. Given $X$, $Y_i$ on $1(X)$ are i.i.d.\ $\Bern(1/2)$ ($100$ vs.\ $111$); by Chernoff, $> 4\eta n$ sites receive $Y_i = 0$ (missing probability $\le e^{-\eta n}$), forcing $b_i \in B_0(c_i)$ on $100$ and triggering $P^{\mathrm{bad},2}_{BC}$. Hence $\Prb(W_{[n]} \wedge P^{\mathrm{bad},3}_A) \le e^{-\eta n} + e^{-\eta n/4} + 2^{-\eta n}$.
\end{enumerate}
By symmetry ($A \leftrightarrow B$), the same bound holds for $P^{\mathrm{bad},3}_B(y) := \id[|\{i \in 1(y) : b_i \notin B_1\}| > 16\eta n] \in M_B$. On $(I - P^{\mathrm{bad},3}_A)(I - P^{\mathrm{bad},3}_B)$, whenever $|1(X) \cap 1(Y)| > 32\eta n = 0.16n$ (missing probability $\le e^{-n/200}$), some $i \in 1(X) \cap 1(Y)$ has $(a_i, b_i) \in A_1 \times B_1$, losing $111$ with probability~$1$. Thus $\wco(G^{\otimes n}) \le 7 e^{-n/800}$ (a universal constant independent of $|A|, |B|, |C|$), and tensorization removes the factor~$7$.

\medskip\noindent\textbf{Part (III): Diagonal $V_{11} = \{(0,1), (1,0)\}$ ($a_1 \oplus b_1 = 1$, binary $A = B = C = \{0,1\}$).}
For each $c_0 \in \{0,1\}$, let $R(c_0) \subseteq \{(0,0), (1,1)\}$ be the set of $(a_1, b_1)$ pairs achievable by classical winning strategies of the $3$-query game $G_{c_0}^{(0)}$ on $\{000,010,100\}$ (clearly $R(c_0) \cap V_{11} = \emptyset$ since $\wcl(G) < 1$). Up to swapping $c_0 \leftrightarrow 1 - c_0$ and relabeling $(a, b) \leftrightarrow (1-a, 1-b)$, there are four exhaustive subcases:

\emph{Subcase 1 ($R(0), R(1) \subseteq \{(1,1)\}$):} Enlarging $V_{11}$ to $\{0,1\}^2 \setminus \{(1,1)\}$ preserves $\wcl < 1$ and reduces directly to Part~(II), giving $e^{-cn}$.

\emph{Subcase 2 ($R(0) = \{(0,0)\}$ and $R(1) = \{(1,1)\}$):} Fix a fresh small $\eta > 0$. Running Steps~1--2 of Part~(II) with a single combined bad test depending on Charlie's outcome $c_i$ (forbidding $a_1 = 1 - c_i$ on $100$ and symmetrically $b_1 = 1 - c_i$ on $010$) yields commuting projections $P^{\mathrm{bad},2}_{BC}(y, z) \in M_B \vee M_C$ and $P^{\mathrm{bad},2'}_{AC}(x, z) \in M_A \vee M_C$ (commuting with each other because both depend on $M_C$ only through the same PVM $\{E^{(C)}_{c \mid z}\}$, and each having winning probability $\le e^{-\eta n/4} + 2^{-\eta n}$) on whose complement at most $8\eta n$ coordinates violate $(100: a_1 = c_0)$ or $(010: b_1 = c_0)$, decomposing $(I - P^{\mathrm{bad},2}_{BC})(I - P^{\mathrm{bad},2'}_{AC})$ into pairwise orthogonal projections $P_T$ indexed by $T = T_{BC} \cup T_{AC}$ ($|T| \le 8\eta n$). Applying Lemma~\ref{lem:scalar-union} (Scalar Fixed-Subset Union Bound) drops the multi-player projections pointwise and bounds the remaining winning probability by $\binom{n}{\le \lfloor 8\eta n\rfloor}\wco((G^{K_2}_{\mathrm{pad}})^{\otimes (n - \lfloor 8\eta n\rfloor)})$, where $G^{K_2}_{\mathrm{pad}}$ ($100: a_1 = c_0$, $010: b_1 = c_0$, $111: a_1 \oplus b_1 = 1$, $000$: accept) decays as $e^{-\gamma_0 m}$ by mixture coupling onto $\{100,010,111\}$ (which maps to $S_3$ upon flipping the first two input bits) and Theorem~\ref{thm:binary-s3}. Choosing $\eta > 0$ small yields $e^{-cn}$.

\emph{Subcase 3 ($R(0) = R(1) = \{(0,0), (1,1)\}$):} For each $c_0 \in \{0,1\}$, $R(c_0)$ is the composition of three binary relations on $\{0,1\}$ ($E_{10}(c_0), E_{00}(c_0), E_{01}(c_0)$) whose composition equals the identity bijection $\{(0,0),(1,1)\}$; hence all six relations are bijections ($a_0 \oplus b_0 = \alpha(c_0)$, $a_1 \oplus b_0 = \beta(c_0)$, $a_0 \oplus b_1 = \gamma(c_0)$ with $\alpha \oplus \beta \oplus \gamma = 0$), making both Alice and Bob forced-reply on all four queries. Normalizing $\alpha(0)=\beta(0)=\gamma(0)=0$, the four possibilities for $(\alpha(1), \beta(1), \gamma(1))$ are:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $(0,0,0)$: $2$-player CHSH $\implies e^{-cn}$;
\item $(1,0,1)$ (and symmetrically $(1,1,0)$): $1$-step Tomita--Takesaki cloning~\cite[Lemma~2]{PengWu2027Parity} eliminating Alice enforces $c_0 = c'_0$ on $(00;00)$ (where both $x=0$ and $x=1$ occur, transferring $c_0 = c'_0$ to $(00;10)$ by $(C, C')$-NS), $b_0 \oplus b'_1 = 0$ on $(00;10)$, and $b_0 \oplus b'_1 = 1$ on $(00;11)$---an immediate $(B, B')$ sub-NS contradiction, hence $e^{-cn}$ by Lemma~\ref{lem:sub-ns};
\item $(0,1,1)$: $1$-step cloning eliminating Alice enforces $c_0 = c'_0$ on $(00;00)$ (and hence on $(00;10)$ by $(C, C')$-NS), $b_0 \oplus b'_1 \oplus c'_0 = 0$ on $(00;10)$, and $b_0 \oplus b'_1 \oplus c_0 = 1$ on $(00;11)$---an immediate $(B, C, B')$ sub-NS contradiction, hence $e^{-cn}$ by Lemma~\ref{lem:sub-ns}.
\end{itemize}

\emph{Subcase 4 ($R(0) = \{(0,0),(1,1)\}$ and $R(1) \subseteq \{(1,1)\}$---Master Game $G^*$):} Normalizing $c_0 = 0$ to $a_0 = b_0, a_1 = b_0, a_0 = b_1$ and running Steps~1--2 of Part~(II) on $c_0 = 1$ coordinates alone, Lemma~\ref{lem:scalar-union} reduces $G^{\otimes n}$ to the single master game $G^*$ with predicates:
\[
  000:\; (c_0 = 1) \vee (a_0 = b_0), \qquad
  100:\; (c_0 = 0 \wedge a_1 = b_0) \vee (c_0 = 1 \wedge a_1 = 1),
\]
\[
  010:\; (c_0 = 0 \wedge a_0 = b_1) \vee (c_0 = 1 \wedge b_1 = 1), \qquad
  111:\; a_1 \oplus b_1 = 1.
\]
We prove that $G^*$ has a $1$-step single-cut (Alice) vector-score certificate via Proposition~\ref{prop:lemma5-dual} (fixing the Bob and Charlie cut vectors, scalars, and centered tests to zero in Proposition~\ref{prop:general-lemma5}, which drops the $j = B, C$ constraints from the dual and leaves~\eqref{eq:psd-dual} at $j = A$ alone): suppose $(P, Q_A)$ satisfies~\eqref{eq:psd-dual} for cut~$A$. Divide both sides of~\eqref{eq:psd-dual} by $\mu_A(x) = \frac{1}{2}$ so that $\widetilde{Q}_A(x) := Q_A(x)/\mu_A(x)$ and $\widetilde{Q}_A^{\mathrm{ind}}(x) := Q_A^{\mathrm{ind}}(x)/\mu_A(x)$ carry conditional probability masses (omitting zero-mass $a$ in the sum). Set $\alpha_{00} := \Prb_P[b_0 = 0, c_0 = 0]$, $\alpha_{10} := \Prb_P[b_0 = 1, c_0 = 0]$, and $\sigma := \Prb_P[c_0 = 1]$ ($\alpha_{00} + \alpha_{10} + \sigma = 1$). By $000$, $\Prb_P[a_0 = 0, c_0 = 0] = \alpha_{00}$; by $100$ and $010$, $\Prb_P[a_1 = 1] = \Prb_P[b_1 = 1] = 1 - \alpha_{00}$; by $111$ ($a_1 + b_1 = 1$), $2(1 - \alpha_{00}) = 1$, hence $\alpha_{00} = \frac{1}{2}$ and $\alpha_{10} + \sigma = \frac{1}{2}$.
Test $\widetilde{Q}_A(1) \succeq \widetilde{Q}_A^{\mathrm{ind}}(1)$ on $v_1(00; b_0, c_0) := 2\id_{(b_0, c_0)=(0,0)} - 1$ and $v_1(11; b_1, c_1) := -(-1)^{b_1}$. Since $v_1(r) = (-1)^{a_1}$ a.s.\ under $P$ conditional on $x = 1$, $v_1^\top \widetilde{Q}_A^{\mathrm{ind}}(1) v_1 = 1 = \E_{\widetilde{Q}_A(1)}[v_1^2]$, forcing $v_1(r) = v_1(r')$ a.s.\ on $\widetilde{Q}_A(1)$. Thus:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item On $(00; 11)$: $(b_0, c_0) = (0,0) \iff b'_1 = 1$, giving $p_{11} := \Prb[b_0 = 1, b'_1 = 1] = 0$, $p_{01} := \Prb[b_0 = 0, b'_1 = 1] = \frac{1}{2}$ (transferred to $(00;10)$ by $(B, B')$-NS), and $\Prb[b'_1 = 1, c_0 = 1] = 0$ (transferred to $(10;10)$ by $(B', C)$-NS).
\item On $(00; 00)$: $(b_0, c_0) = (0,0) \iff (b'_0, c'_0) = (0,0)$.
\end{itemize}
On $(10; 10)$, $c'_0 = 1 \Rightarrow b'_1 = 1$ together with $\Prb[b'_1 = 1, c_0 = 1] = 0$ forces $\Prb[c_0 = 1, c'_0 = 1] = 0$ (transferred to $(00;00)$ by $(C, C')$-NS). Hence on $(00; 00)$, $c_0 = 1$ can only pair with $(b'_0, c'_0) = (1, 0)$, forcing $\sigma \le \alpha_{10} = \frac{1}{2} - \sigma$, so $\sigma \le \frac{1}{4}$.
Finally, test $\widetilde{Q}_A(0) \succeq \widetilde{Q}_A^{\mathrm{ind}}(0)$ on $v_0(00; b_0, c_0) := (-1)^{b_0}\id_{c_0 = 0}$ and $v_0(10; b_1, c_0) := (-1)^{b_1}\id_{c_0 = 0}$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item By Cauchy--Schwarz (over $a_0 \in \{0,1\}$ with $P(a_0 \mid x=0) > 0$),
  \[
    v_0^\top \widetilde{Q}_A^{\mathrm{ind}}(0) v_0 \;=\; \sum_{a_0} \frac{P(a_0, c_0 = 0 \mid x=0)^2}{P(a_0 \mid x=0)} \;\ge\; (1 - \sigma)^2 \;\ge\; \frac{9}{16}.
  \]
\item On $\widetilde{Q}_A(0)$: $\E_{(00;00)}[v_0 v'_0], \E_{(10;10)}[v_0 v'_0] \le 1 - 2\sigma$ (since $\Prb[c_0 = 1, c'_0 = 1] = 0$). On $(00; 10)$, the value $v_0 v'_0 = +1$ occurs only on $(b_0, c_0, b'_1, c'_0) \in \{(0,0,0,0), (1,0,1,0)\}$; since $p_{11} = 0$ eliminates $(1,0,1,0)$ and $p_{00} = \Prb[b_0 = 0, b'_1 = 0] = 1 - p_{01} - \Prb[b_0 = 1] \le \frac{1}{2} - \alpha_{10} = \sigma$ bounds $(0,0,0,0)$, we have $\Prb[v_0 v'_0 = +1] \le \sigma$. Moreover, $v_0 v'_0 = 0$ occurs iff $c_0 = 1$ or $c'_0 = 1$, which has probability at most $2\sigma$. Therefore
\[
  \E_{(00; 10)}[v_0 v'_0] \;=\; 2\Prb[v_0 v'_0 = +1] + \Prb[v_0 v'_0 = 0] - 1 \;\le\; 4\sigma - 1.
\]
\end{itemize}
Averaging the four equiprobable blocks $(00;00), (10;10), (00;10), (10;00)$ of $\widetilde{Q}_A(0)$ yields
\[
  v_0^\top \widetilde{Q}_A(0) v_0 \;\le\; \frac{2(1 - 2\sigma) + 2(4\sigma - 1)}{4} \;=\; \sigma \;\le\; \frac{1}{4} \;<\; \frac{9}{16} \;\le\; v_0^\top \widetilde{Q}_A^{\mathrm{ind}}(0) v_0,
\]
a contradiction. Thus Proposition~\ref{prop:general-lemma5} gives $\wco((G^*)^{\otimes m}) \le e^{-c^* m}$, closing Subcase~4 and completing Theorem~\ref{thm:4pt-and}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:4pt-partial}]
Apply Lemma~\ref{lem:anchored-cloning} eliminating Alice with covering anchor set $\calA = \{000, 100\}$. In $G_{A, \calA}^{(1)}$, retain the challenges $(000,000), (100,100), (000,010), (100,111)$ and merge $P_1 := (B, C)$ to form a $3$-player game $H^*$ on $(P_1, B', C')$ with support $\{(00,0,0), (00,1,0), (00,1,1)\}$ (placing the probabilistic verifier $\frac{1}{2}W_{(000,000)} + \frac{1}{2}W_{(100,100)}$ at $(00,0,0)$). This support is single-letter-flip connected: $(00,0,0) - (00,1,0) - (00,1,1)$. If $H^*(\overline{V})$ had a perfect commuting strategy, conditioning on any $(b_0, c_0)$ with $E^{(P_1)}_{(b_0,c_0)\mid 00}\Omega \ne 0$ gives a perfect $2$-player $2$-question strategy for $(B', C')$ on $\{(0,0), (1,0), (1,1)\}$, hence by Lemma~\ref{lem:2q-perfection} a classical winning $(b'_0, b'_1, c'_0, c'_1)$; by forced-reply in Alice on $000$ and $100$, the unique $a_0$ winning $(000; b_0, c_0)$ also wins $(000; b'_0, c'_0)$ and $(010; b'_1, c'_0)$, and the unique $a_1$ winning $(100; b_0, c_0)$ also wins $(100; b'_0, c'_0)$ and $(111; b'_1, c'_1)$, contradicting $\wcl(G) < 1$. Thus $\wco(H^*(\overline{V})) < 1$, and combining~\cite[Theorem~1.1]{PengWu2027LocId}, Lemma~\ref{lem:prob-reduction}, mixture coupling, and Lemma~\ref{lem:anchored-cloning} yields $\wco(G^{\otimes n}) \le e^{-cn}$.
\end{proof}

\section{Elementary Binary \texorpdfstring{$\overline{Q_2}$}{Q2bar} GHZ Rigidity and \texorpdfstring{$S_5$}{S5} Reductions}
\label{app:s5-analytic}

This appendix gives the elementary $3$-qubit analytic proof of Lemma~\ref{lem:q2bar-ghz} and the self-contained proofs of the four $S_5$ reductions in Theorem~\ref{thm:s5-tools}.

\begin{proof}[Proof of Lemma~\ref{lem:q2bar-ghz}]
This perfect-table classification is already established in~\cite[Theorem~1]{PengWu2027Parity} via finite classification data; we give a short, purely analytic proof.

\emph{Step 1 (Irreducible $3$-qubit pure state).} Since $C^*(\mathbb{Z}_2 * \mathbb{Z}_2)$ is nuclear and subhomogeneous of degree at most~$2$, the commuting tensor product $C^*(\mathbb{Z}_2 * \mathbb{Z}_2)^{\otimes 3}$ has all irreducible representations on $\mathbb{C}^{d_A} \otimes \mathbb{C}^{d_B} \otimes \mathbb{C}^{d_C}$ with $d_A, d_B, d_C \in \{1, 2\}$. By Krein--Milman, $\wco(H) = 1$ is attained by an extremal pure state $|\psi\rangle = \sum_{ijk \in \{0,1\}^3} \psi_{ijk} |ijk\rangle$ on $\mathbb{C}^{d_A} \otimes \mathbb{C}^{d_B} \otimes \mathbb{C}^{d_C}$. If any $d_\alpha = 1$, or any measurement is deterministic, or any $1$-vs-$2$ unfolding matrix $M_\alpha$ of $|\psi\rangle$ has rank~$1$, then $H$ reduces to a $2$-player $2$-question game and Lemma~\ref{lem:2q-perfection} gives $\wcl(H) = 1$, contradiction. Choose each qubit's $0$-measurement eigenbasis so that $A_0 = B_0 = C_0 = Z$, and then apply diagonal phase rotations so that the $1$-measurement eigenbases are real: $|0\rangle_{\alpha_1} = c_\alpha |0\rangle + s_\alpha |1\rangle$, $|1\rangle_{\alpha_1} = -s_\alpha |0\rangle + c_\alpha |1\rangle$ with $c_\alpha, s_\alpha > 0$, $c_\alpha^2 + s_\alpha^2 = 1$, and let $S \subseteq V(H)$ be the output support of $|\psi\rangle$ (so $\wcl(S) < 1$).

\emph{Step 2 (Full $Z$-support and forced-reply on $100, 010, 001$).} Write $L_A(j, k) := \{a_1 : (a_1, j, k) \in S_{100}\}$ (and similarly $L_B, L_C$). Suppose some $(i, j, k)$ has $\psi_{ijk} \ne 0$ and $L_A(j, k) = \{0, 1\}$ (which holds automatically if $\psi_{\bar{i}jk} = 0$, since $c_A, s_A > 0$). By local bit flips assume $(i, j, k) = (0, 0, 0)$. Because $\wcl(S) < 1$, every $(b_1, c_1) \in L_B(0,0) \times L_C(0,0)$ must satisfy $|b_1 c_1\rangle_{B_1 C_1} \in \ker(M_A)$ ($\dim \ker(M_A) = 2$):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item If two distinct pairs $|b_1 c_1\rangle_{B_1 C_1}$ lie in $\ker(M_A)$: sharing a bit makes $B_1$ or $C_1$ deterministic; being antipodal (without loss of generality $|01\rangle, |10\rangle \in \ker(M_A)$) forces $|\psi\rangle = |\alpha_0\rangle |00\rangle_{B_1 C_1} + |\alpha_1\rangle |11\rangle_{B_1 C_1}$. Picking $a_1$ with $\langle a_1|_{A_1}|\alpha_0\rangle \ne 0$ gives $(a_1, 0, 0) \in S_{111}$ and some $(a_1, b_0, c_0) \in S_{100}$; picking $a_0$ with $\langle a_0|\alpha_0\rangle \ne 0$ gives $(a_0, 0, c_0) \in S_{010}$ and $(a_0, b_0, 0) \in S_{001}$ (since $c_B, s_B, c_C, s_C > 0$), winning $S$ classically, contradiction.
\item Thus $|L_B(0,0)| = |L_C(0,0)| = 1$ (without loss of generality $L_B(0,0) = L_C(0,0) = \{0\}$ and $|00\rangle_{B_1 C_1} \in \ker(M_A)$). Then $\psi_{010} = \frac{s_B}{c_B}\psi_{000}$, $\psi_{001} = \frac{s_C}{c_C}\psi_{000}$, and $\langle 0|_{A_0}\langle 0|_{B_1}\langle 0|_{C_1}|\psi\rangle = 0$ forces
  \[
    \psi_{011} \;=\; -\frac{c_C^2 + c_B^2 s_C^2}{s_B s_C c_B c_C}\psi_{000} \;\ne\; 0,
    \qquad \frac{\psi_{011}}{\psi_{001}} \;=\; -\frac{c_B}{s_B} - \frac{c_C^2}{s_B s_C^2 c_B} \;<\; -\frac{c_B}{s_B}.
  \]
  Hence $L_B(0,1) = \{0,1\}$ and symmetrically $L_C(0,1) = \{0,1\}$. At $(0,1,1)$ (where $\psi_{011} \ne 0$), picking any $a_1 \in L_A(1,1)$, $\wcl(S) < 1$ forces $(a_1, b_1, c_1) \notin S_{111}$ for all $(b_1, c_1) \in \{0,1\}^2$, making $A_1$ deterministic, contradiction.
\end{itemize}
Therefore all eight entries $\psi_{ijk}$ are nonzero and every edge of $100, 010, 001$ is forced-reply in $S$.

\emph{Step 3 (Face consistency forces exact GHZ).} Write $t_\alpha := s_\alpha / c_\alpha > 0$. By Step~2, the edge ratios satisfy $\rho_A(j, k) := \psi_{1jk}/\psi_{0jk} = (-1)^{f(j,k)} t_A^{1 - 2f(j,k)}$ (and similarly $\rho_B(i, k)$ with $g(i, k), t_B$, and $\rho_C(i, j)$ with $h(i, j), t_C$) for Boolean functions $f, g, h : \{0,1\}^2 \to \{0,1\}$. None of $f, g, h$ is constant (else $\mathrm{rank}(M_\alpha) = 1$). On the six faces of $\{0,1\}^3$, consistency $\rho_A(0,k)\rho_B(1,k) = \rho_B(0,k)\rho_A(1,k)$ (and cyclic permutations) splits into sign and log-magnitude equations:
\begin{align*}
  f(0,k) \oplus f(1,k) = g(0,k) \oplus g(1,k), &\qquad (f(1,k) - f(0,k))\ln t_A = (g(1,k) - g(0,k))\ln t_B, \\
  f(j,0) \oplus f(j,1) = h(0,j) \oplus h(1,j), &\qquad (f(j,1) - f(j,0))\ln t_A = (h(1,j) - h(0,j))\ln t_C, \\
  g(i,0) \oplus g(i,1) = h(i,0) \oplus h(i,1), &\qquad (g(i,1) - g(i,0))\ln t_B = (h(i,1) - h(i,0))\ln t_C.
\end{align*}
Every non-constant Boolean function $f$ on $\{0,1\}^2$ falls into one of three exhaustive cases (up to permuting players and flipping bits, which flips outputs and replaces $t_\alpha \leftrightarrow t_\alpha^{-1}$):
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=1pt]
\item \emph{Odd weight ($f(j,k) = j \wedge k$):} The sign equations give $g(i,k) = ik \oplus dk \oplus e$ and $h(i,j) = ij \oplus dj \oplus e'$ ($d, e, e' \in \{0,1\}$); flipping $i$ (if $d=1$) and output labels normalizes $g(i,k) = i \wedge k$ and $h(i,j) = i \wedge j$, and the magnitude equations force $t_A = t_B = t_C = t = s/c > 0$, giving $|\psi_t\rangle \propto c^{-3}|0\rangle_1^{\otimes 3} - (t^3 + t)|111\rangle$. Then $\langle 000|_1 |\psi_t\rangle \propto c^{-3}(1 - s^4) > 0$, so $(0,0,0) \in S_{111}$ and $(a_0,b_0,c_0,a_1,b_1,c_1) = (0,0,0,0,0,0)$ wins $S$ classically, contradiction.
\item \emph{Even weight, $1$-variable ($f(j,k) = j$):} The sign equations give $g(i,k) = i \oplus dk \oplus e$ and $h(i,j) = dj \oplus e'$ with $d = 1$ by nonconstancy of $h$; normalizing flips and comparing magnitudes yields $h(i,j) = j$, $g(i,k) = i \oplus k$, and $t_A = t_B = t_C = 1$, giving $|\psi\rangle = \frac{1}{\sqrt{2}}(|+\rangle|0\rangle|+\rangle + |-\rangle|1\rangle|-\rangle)$, whose $S_{111} = \{a_1 = c_1\}$ is classically winnable, contradiction.
\item \emph{Even weight, $2$-variable ($f(j,k) = j \oplus k$):} After excluding case~(b), both $g$ and $h$ must depend on both variables, forcing (up to flips) $g(i,k) = i \oplus k$, $h(i,j) = i \oplus j$, and $t_A = t_B = t_C = t = \tan\phi > 0$ ($\phi \in (0, \pi/2)$), yielding the $1$-parameter state
  \[
    |\psi_t\rangle \;\propto\; \frac{1}{2c}\Bigl(e^{-i\phi}(|0\rangle + i|1\rangle)^{\otimes 3} + e^{i\phi}(|0\rangle - i|1\rangle)^{\otimes 3}\Bigr).
  \]
  In the $\{|0\rangle_1, |1\rangle_1\}$ basis, $\langle a_1 b_1 c_1 | \psi_t \rangle \propto \frac{1}{c}\operatorname{Re}(i^{a_1 + b_1 + c_1} e^{2i\phi})$. Since $\sin(2\phi) > 0$, every odd-parity triple lies in $S_{111}$, and if $\phi \ne \pi/4$ then $\cos(2\phi) \ne 0$ puts all $8$ triples into $S_{111}$ (making $S$ classically winnable). Hence $\phi = \pi/4$ ($t = 1$), so $S$ is exact GHZ.
\end{enumerate}
Finally, for any three of the four GHZ equations, every deterministic solution satisfies the fourth equation with the opposite parity and can realize any prescribed triple of that opposite parity; thus adding any single extra legal triple on any query yields a classical winning strategy, forcing $V(H) = S = \mathrm{GHZ}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:s5-tools}]
Reweight $\mu$ to $\Unif(S_5)$ by mixture coupling.
For~(1): the three local projections $P_{\mathrm{many}}^{(A)}(x)$, $P_{\mathrm{many}}^{(B)}(y)$, and $P_{\mathrm{many}}^{(C)}(z)$ (each of winning probability $\le 2^{-\eta n}$ since $111$ occurs conditionally with probability $1/2$ given $x_i = 1$, etc.) followed by Lemma~\ref{lem:scalar-union} (applied on the \emph{same} $5$-point law $\Unif(S_5)$) reduce $G^{\otimes n}$ to the $5$-point padded game $G_{\mathrm{pad}}^{A_1, B_1, C_1}$ on $\Unif(S_5)$ in which $111$ is vacuous (accepts every triple) and $\{000,100,010,001\}$ enforce $a_1 \in A_1, b_1 \in B_1, c_1 \in C_1$. On the $4$-point single-letter-flip connected restriction $G_{\mathrm{conn}}^{A_1, B_1, C_1}$ on $\{000,100,010,001\}$, $\wcl(G) < 1$ implies $\wcl(G_{\mathrm{conn}}^{A_1, B_1, C_1}) < 1$, and the same commuting-PVM argument as in Proposition~\ref{prop:s3-perfect} (picking $(a_0^*, b_0^*, c_0^*)$ with $E^{(A)}_{a_0^*\mid 0} E^{(B)}_{b_0^*\mid 0} E^{(C)}_{c_0^*\mid 0}\Omega \ne 0$) shows $\wco(G_{\mathrm{conn}}^{A_1, B_1, C_1}) < 1$, whence~\cite[Theorem~1.1]{PengWu2027LocId} yields $\wco((G_{\mathrm{conn}}^{A_1, B_1, C_1})^{\otimes r}) \le e^{-\gamma r}$ ($\gamma > 0$). Mixture reveal onto $\{000,100,010,001\}$ (mass $4/5$ per coordinate) gives $\wco((G_{\mathrm{pad}}^{A_1, B_1, C_1})^{\otimes m}) \le (\frac{1}{5} + \frac{4}{5}e^{-\gamma})^m = e^{-\gamma' m}$, whence choosing $\eta > 0$ small yields $\wco(G^{\otimes n}) \le e^{-cn}$.

For~(2): define $U^{\mathrm{noC}}_{AB} := \{(a_0, b_0) : \nexists c_1 \in C,\; V(001; a_0, b_0, c_1) = 1\}$ (and symmetrically $U^{\mathrm{noB}}_{AC}$ on $010$ and $U^{\mathrm{noA}}_{BC}$ on $100$), and define $E_A := \{(b_0, c_0) : \exists a_1 \notin A_1,\; V(100; a_1, b_0, c_0) = 1\}$ (and symmetrically $E_B, E_C$). Because $\wcl(G) < 1$, every $(a_0, b_0, c_0)$ winning $000$ with $(b_0, c_0) \in E_A$ must satisfy $(a_0, c_0) \in U^{\mathrm{noB}}_{AC}$ or $(a_0, b_0) \in U^{\mathrm{noC}}_{AB}$. Put $\eta := 1/1000$ and run the $3$-step Chernoff cascade of Theorem~\ref{thm:4pt-and} Part~(II):
(i) $P^{\mathrm{noC}}_{AB}(x, y) := \id[|\{i : x_i = y_i = 0,\, (a_i, b_i) \in U^{\mathrm{noC}}_{AB}\}| > \eta n] \in M_A \vee M_B$ (and symmetrically $P^{\mathrm{noB}}_{AC}, P^{\mathrm{noA}}_{BC}$) each satisfy $\Prb(W_{[n]} \wedge P^{\mathrm{noC}}_{AB}) \le 2^{-\eta n}$;
(ii) $P^{\mathrm{EA}}_{BC}(y, z) := \id[|\{i : y_i = z_i = 0,\, (b_i, c_i) \in E_A\}| > 8\eta n] \in M_B \vee M_C$ hits $000$ on $> 2\eta n$ sites with missing probability $\le e^{-\eta n/2}$, where pigeonhole triggers $P^{\mathrm{noB}}_{AC}$ or $P^{\mathrm{noC}}_{AB}$;
(iii) $P^{\mathrm{bad}}_A(x) := \id[|\{i : x_i = 1,\, a_i \notin A_1\}| > 32\eta n] \in M_A$ hits $100$ on $> 8\eta n$ sites with missing probability $\le e^{-2\eta n}$, triggering $P^{\mathrm{EA}}_{BC}$ (and symmetrically for $P^{\mathrm{bad}}_B \in M_B$, $P^{\mathrm{bad}}_C \in M_C$).
On the range of $(I - P^{\mathrm{bad}}_A)(I - P^{\mathrm{bad}}_B)(I - P^{\mathrm{bad}}_C)$, at most $96\eta n = 0.096n$ coordinates can win $111$, whereas $|111| \le 0.096n$ occurs with probability $\le e^{-0.027n} < e^{-n/2000}$. Taking a union bound over the three level-1, three level-2, three level-3, and one $|111|$-concentration events gives $\wco(G^{\otimes n}) \le 3\cdot 2^{-n/1000} + 3 e^{-n/2000} + 3 e^{-n/500} + e^{-0.027n} \le 10 e^{-n/2000}$.

For~(3): if $V_{111} \subseteq \{c_1 = 0\}$, let $P_{\mathrm{many}}^{(C)}(z) := \id[|\{i : z_i = 1,\, c_i = 1\}| > \eta n] \in M_C$ (winning probability $\le 2^{-\eta n}$), and let $P^{\mathrm{bad}}_{AB}(x, y) := \id[|\{i : x_i = y_i = 0,\, (a_i, b_i) \notin V_{001}^{(0)}\}| > 4\eta n] \in M_A \vee M_B$ (where $V_{001}^{(0)} = \{(a_0, b_0) : V(001; a_0, b_0, 0) = 1\}$; given $(X, Y)$ on $x_i = y_i = 0$, $Z_i \sim \Bern(1/2)$ hits $001$ so $\Prb(W_{[n]} \wedge P^{\mathrm{bad}}_{AB}) \le e^{-\eta n/4} + 2^{-\eta n}$). Define the $5$-point padded game $\widehat{G}$ on $\Unif(S_5)$ in which $001$ is vacuous (accepts every triple), $000$ is strengthened to $V'_{000} := V_{000} \wedge V_{001}^{(0)}$, and $\{100, 010, 111\}$ are unchanged. Applying Lemma~\ref{lem:scalar-union} on the range of $(I - P_{\mathrm{many}}^{(C)})(I - P^{\mathrm{bad}}_{AB})$ (with the \emph{same} $5$-point law $\Unif(S_5)$) bounds the remaining winning probability by $\sum_{t=0}^{\lfloor 5\eta n\rfloor} \binom{n}{t} \wco(\widehat{G}^{\otimes (n - t)})$. Since any classically perfect strategy for the $4$-point restriction $\widetilde{G} := \widehat{G}|_{\{000,100,010,111\}}$ satisfies $V_{111} \subseteq \{c_1 = 0\}$ and $V'_{000} \subseteq V_{001}^{(0)}$, setting $c_1 = 0$ would win all five rows of $G$, contradicting $\wcl(G) < 1$; thus $\wcl(\widetilde{G}) < 1$, Theorem~\ref{thm:4pt-and} yields $\wco(\widetilde{G}^{\otimes r}) \le e^{-\gamma r}$ ($\gamma > 0$), and mixture reveal onto $\{000,100,010,111\}$ (mass $4/5$ per coordinate) gives $\wco(\widehat{G}^{\otimes m}) \le (\frac{1}{5} + \frac{4}{5}e^{-\gamma})^m = e^{-\gamma' m}$. Choosing $\eta > 0$ small yields $\wco(G^{\otimes n}) \le e^{-cn}$.

For~(4): each single pruning step violates the newly imposed restriction on a coordinate set $T_{\mathrm{bad}}$ determined by a projection in $M_I$ ($I \in \{\{B,C\}, \{A,C\}, \{A,B\}, \{A\}, \{B\}, \{C\}\}$) whose complementary question hits the pruning partner independently with probability $1/2$ per bad coordinate; thus $\Prb(W_{[n]} \wedge |T_{\mathrm{bad}}| > \eta n) \le 2^{-\eta n}$. On $|T_{\mathrm{bad}}| \le \eta n$, Lemma~\ref{lem:scalar-union} gives $\binom{n}{\le \eta n}\wco((G^{(t+1)})^{\otimes (n - \lfloor\eta n\rfloor)}) \le e^{-c' n}$ for small $\eta > 0$. Since $G$ is finite, fixed-point pruning terminates in finitely many steps and preserves exponential decay.
\end{proof}

\section{Exact Integer Enumeration and Rational Certificate\texorpdfstring{\protect\\*}{ } Verification on \texorpdfstring{$S_5$}{S5}}
\label{app:s5-certs}
To establish the exhaustive Branch-$2$ coverage claim in exact integer and rational arithmetic, we first prove an exact geometric characterization of on-support non-signaling perfection on binary $S_5$. For any binary $S_5$ game $G = (V_{111}, V_{100}, V_{010}, V_{001}, V_{000})$ and every $t = (a_0, b_0, c_0) \in \{0,1\}^3$, let
\begin{align*}
  B(t) &\;:=\; \{a_1 : (a_1, b_0, c_0) \in V_{100}\} \times \{b_1 : (a_0, b_1, c_0) \in V_{010}\} \times \{c_1 : (a_0, b_0, c_1) \in V_{001}\}, \\
  U &\;:=\; \bigcup_{t \in V_{000}} B(t).
\end{align*}
Then $\wcl(G) = 1 \iff U \cap V_{111} \ne \emptyset$, while on-support non-signaling perfection is characterized exactly by
\begin{equation}
\label{eq:s5-conv-ns}
  \wsubns(G) = 1 \;\Longleftrightarrow\; \operatorname{conv}(U) \cap \operatorname{conv}(V_{111}) \ne \emptyset \quad \text{in } \mathbb{R}^3.
\end{equation}
Indeed, if $P$ is a perfect on-support NS law on $S_5$, sampling $t \sim P(\cdot \mid 000)$ and drawing $(a_1, b_1, c_1)$ independently from the three conditional laws $P(\cdot \mid 100; b_0, c_0)$, $P(\cdot \mid 010; a_0, c_0)$, $P(\cdot \mid 001; a_0, b_0)$ produces a distribution supported on $U$ whose three coordinate means match the single-player input-$1$ marginals of $P(\cdot \mid 111)$ (by pair consistency across $000$ and the three unit rows, and singleton consistency with $111$), placing that mean vector in $\operatorname{conv}(U) \cap \operatorname{conv}(V_{111})$. Conversely, given a matching pair of convex combinations on $U$ and $V_{111}$ with identical coordinate means, attaching to each vertex of $U$ a witnessing $t \in V_{000}$ defines a joint law on $(a_0, b_0, c_0, a_1, b_1, c_1)$ whose marginals on $\{000,100,010,001\}$ agree on all pairs and whose single-bit input-$1$ means (which uniquely determine binary single-bit marginals) agree with the chosen mixture on $V_{111}$ (empty $U$ or $V_{111}$ is trivial). In particular, whenever an integer vector $w \in \mathbb{Z}^3$ strictly separates $U$ from $V_{111}$ ($\max_{u \in U} w \cdot u < \min_{v \in V_{111}} w \cdot v$),~\eqref{eq:s5-conv-ns} certifies $\wsubns(G) < 1$ in pure integer arithmetic.

Moreover, for any inclusion-maximal $\wcl$-imperfect binary $S_5$ game $G$, maximality forces two exact structural invariants: (a) $V_{000} = \{t \in \{0,1\}^3 : B(t) \cap V_{111} = \emptyset\}$, and (b) $U = \{0,1\}^3 \setminus V_{111}$ (else an uncovered cell of $\{0,1\}^3 \setminus V_{111}$ could be added to $V_{111}$ without creating a classical strategy), while every missing cell in $V_{100}, V_{010}, V_{001}$ must be blocked by some $t \in V_{000}$. Notice also that the full symmetry group on $S_5$ is the semidirect product $S_3 \ltimes \mathbb{Z}_2^6$ (as player permutations act on the six local answer-flip indices), and that fixed-point pruning $(G') \mapsto (G')^{\mathrm{fp}}$ can delete dead cells and hence need not preserve inclusion maximality of the pruned representative.

Table~\ref{tab:s5-classes} records the exact Branch-$2$ counts across one canonical representative for each of the $13$ non-box, non-complement-of-box, non-face-contained $V_{111}$ symmetry classes ($26{,}036$ pre-pruning inclusion-maximal $\wcl$-imperfect Branch-$2$ games passing the five $4$-point preliminary tests defined below, collapsing after fixed-point pruning, $4$-point/bipartition/on-support-NS filtering, and $S_3 \ltimes \mathbb{Z}_2^6$ canonicalization to exactly $80$ non-anchored and $71$ anchored pruned canonical orbits).

\begin{table}[t!]
\centering
\caption{Exact Branch-$2$ maximal-game enumeration across all $13$ non-box, non-complement-of-box, non-face-contained binary $V_{111}$ classes on $S_5$. All $80$ non-anchored orbits and $70$ of the $71$ anchored orbits are certified in exact rational arithmetic via Proposition~\ref{prop:general-lemma5}; the remaining anchored game $G_{54}$ is proved algebraically in Section~\ref{subsec:s5}.}
\label{tab:s5-classes}
\vspace{2pt}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r l r r r@{}}
\toprule
$|V_{111}|$ & Canonical $V_{111}$ representative & Maximal games & Non-anchored NS (orbits) & Anchored NS (orbits) \\
\midrule
$2$ & $\{011, 100\}$ & $3{,}152$ & $744$ ($12$) & $968$ ($8$) \\
$3$ & $\{001, 010, 100\}$ & $864$ & $144$ ($5$) & $96$ ($2$) \\
$3$ & $\{000, 011, 100\}$ & $2{,}360$ & $352$ ($20$) & $580$ ($20$) \\
$4$ & $\{000, 001, 010, 100\}$ (star) & $1{,}040$ & $0$ ($0$) & $0$ ($0$) \\
$4$ & $\{000, 001, 011, 100\}$ & $1{,}968$ & $368$ ($18$) & $116$ ($4$) \\
$4$ & $\{001, 010, 011, 100\}$ & $1{,}792$ & $288$ ($15$) & $304$ ($12$) \\
$4$ & $\{010, 011, 100, 101\}$ & $1{,}376$ & $0$ ($0$) & $0$ ($0$) \\
$4$ & $\{000, 011, 101, 110\}$ (even parity) & $1{,}224$ & $0$ ($0$) & $112$ ($2$, incl.\ $G_{54}$) \\
$5$ & $\{000, 001, 010, 011, 100\}$ & $1{,}912$ & $0$ ($0$) & $0$ ($0$) \\
$5$ & $\{000, 010, 011, 100, 101\}$ & $2{,}232$ & $84$ ($7$) & $344$ ($8$) \\
$5$ & $\{000, 001, 011, 101, 110\}$ & $2{,}544$ & $32$ ($2$) & $868$ ($12$) \\
$6$ & $\{000, 001, 010, 011, 101, 110\}$ & $3{,}460$ & $0$ ($0$) & $0$ ($0$) \\
$6$ & $\{001, 010, 011, 100, 101, 110\}$ & $2{,}112$ & $16$ ($1$) & $444$ ($3$) \\
\midrule
\textbf{Total} & \textbf{13 symmetry classes} & $\mathbf{26{,}036}$ & $\mathbf{2{,}028}$ ($\mathbf{80}$) & $\mathbf{3{,}832}$ ($\mathbf{71}$) \\
\bottomrule
\end{tabular}
\end{table}

Both parts of the computer-assisted Branch-$2$ verification are specified below and use exact integer and rational arithmetic only (the complete rational certificate archive, documentation, and checksums are posted in the \href{https://github.com/david44hello/paper_multiplayer_commuting_operator_parallel_repetition/tree/v1/certificates}{companion GitHub repository}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Exact integer enumeration and coverage check:} Symmetry breaking is applied \emph{only} to $V_{111}$: we fix one canonical representative for each of the $13$ non-box, non-complement-of-box, non-face-contained $S_3 \ltimes \mathbb{Z}_2^3$ orbits of $V_{111}$, and enumerate \emph{all} tuples $(V_{100}, V_{010}, V_{001})$ (parameterized by the four $2$-bit masks $A_1(b_0, c_0), B_1(a_0, c_0), C_1(a_0, b_0) \subseteq \{0,1\}$, with exact lossless $C_1$-maximality decoupling per $(a_0, b_0)$ pair) satisfying: (i) $V_{000} = \{t \in \{0,1\}^3 : B(t) \cap V_{111} = \emptyset\}$; (ii) full coverage $U = \{0,1\}^3 \setminus V_{111}$ (enforcing $V_{111}$-maximality) and inclusion-maximality of $V_{100}, V_{010}, V_{001}$ subject to $\wcl(G) < 1$; and (iii) the five $4$-point preliminary classical-winnability tests, namely $\wcl = 1$ on $\overline{Q_2}$, on the star $\{000,100,010,001\}$, and on the three $4$-Point AND subgames $\{000,100,010,111\}$, $\{000,100,001,111\}$, and $\{000,010,001,111\}$ (with no symmetry breaking on $V_{100}, V_{010}, V_{001}$ before post-pruning canonicalization). This exact specification produces the $26{,}036$ maximal games listed in Table~\ref{tab:s5-classes}. On each game we apply exact integer fixed-point pruning, box/co-box/face checks, all five $4$-point and three bipartition classical checks, and exact integer hyperplane separation ($w \in \{-2,-1,0,1,2\}^3$) via~\eqref{eq:s5-conv-ns} (retaining every non-separated game as a survivor), and then canonicalize the surviving predicates under $S_3 \ltimes \mathbb{Z}_2^6$. The resulting survivor orbit set matches identically the $150$ archived predicates ($80$ non-anchored and $70$ anchored certificates) together with the explicit Section~\ref{subsec:s5} predicate for $G_{54}$, confirming every entry of Table~\ref{tab:s5-classes}.
\item \textbf{Exact rational certificate schema and verification:} Under $\mu = \Unif(S_5)$ ($\mu \equiv \frac{1}{5}$), for each cut $j \in \{0, 1, 2\}$ (eliminating player $A, B, C$ and retaining $(B, C), (A, C), (A, B)$ respectively), the retained question pairs are ordered as $(00, 10, 01)$ when $x_j = 0$ (copied law $\nu_j = \frac{1}{15}$ across $3 \times 3 = 9$ copied contexts) and $(00, 11)$ when $x_j = 1$ (copied law $\nu_j = \frac{1}{10}$ across $2 \times 2 = 4$ copied contexts); pairing each retained question pair with the four lexicographic binary answer pairs $(00, 01, 10, 11)$ gives $m_0 = 12$ records at $x_j = 0$, $m_1 = 8$ records at $x_j = 1$, and $3(12^2 + 8^2) = 624$ copied cells. Each of the $150$ archived certificates ($80$ non-anchored and $70$ anchored) specifies: (a) up to $8$ rank-$1$ cut terms, each carrying cut index $j \in \{0,1,2\}$, question $x \in \{0,1\}$, a positive rational weight $w_s \in \mathbb{Q}_{>0}$ (stored under the field \texttt{d} in each cut entry of the companion archive), and dyadic coordinate vectors $u^{(s)} \in (\frac{1}{64}\mathbb{Z})^2$, $v^{(s)} \in (\frac{1}{64}\mathbb{Z})^{m_x}$ (with retained record index $4\cdot\mathrm{idx}(q_{p_1}, q_{p_2}) + 2 a_{p_1} + a_{p_2}$); defining the weighted inner product $\langle u, v \rangle_w := \sum_s w_s u^{(s)} v^{(s)}$ and squared norm $\|u\|_w^2 := \langle u, u \rangle_w$ over the rank-$1$ terms at $(j, x)$ avoids square roots in rational arithmetic, while scaling coordinate~$s$ by $\sqrt{w_s}$ yields ordinary Euclidean vectors in Proposition~\ref{prop:general-lemma5}; (b) exact rational scalars $h_{j, r} \in [-1, 1] \cap \mathbb{Q}$ (indexed identically); (c) explicit finite sums $L_0$ of $\mu$-centered tests and $L_j$ ($j \in \{0, 1, 2\}$) of $\nu_j$-centered tests, each test stored as a sorted player subset $I$ ($I \subsetneq \{0,1,2\}$ for $L_0$; $I \subseteq \{0,1,2,3\}$ for $L_j$, including $I = \emptyset$), visible tuple $(q_I, a_I)$, and exact rational values on every supported context matching $q_I$ (contributing that value whenever $(q|_I, a|_I) = (q_I, a_I)$); and (d) an exact rational gap $g > 0$. Every certificate is verified directly in exact rational arithmetic by checking: (1) exact counts ($80$ non-anchored, $70$ anchored), pairwise distinct canonical orbits, dyadic $\frac{1}{64}\mathbb{Z}$ coordinates, and exact unit-ball bounds $\|u_{j,x,a}\|_w^2 \le 1$, $\|v_{j,r}\|_w^2 \le 1$, $|h_{j,r}| \le 1$; (2) full-domain $\mu$-centering of every term in $L_0$; (3) full-domain $\nu_j$-centering of every term in $L_j$ ($j \in \{0,1,2\}$); (4) all $624$ copied-cell inequalities $\Psi_j \le L_j$; and (5) all legal original-cell inequalities $2\sum_j \Phi_j - L_0 \ge g > 0$, attaining minimum exact rational gap $g_{\min} = \frac{16151}{409600000000} \approx 3.943 \times 10^{-8} > 0$.
\end{enumerate}

\section{Proofs of Noncommutative Decoupling, Traciality Collapse, and the POVM Counterexample}
\label{app:obstructions}

We collect the complete proofs of Propositions~\ref{prop:nc-tracial} and~\ref{prop:povm-counterexample}.

\begin{proof}[Proof of Proposition~\ref{prop:nc-tracial}]
For~(1), fix $x \in \{0,1\}^n$ and write $E := E_1(x)$ and $A := A(x)$. Since $-E \le A \le E$, we have $A = E A E$ with $\|A\|_\infty \le 1$. By H\"older's inequality in Haagerup $L^p(M)$ ($1 < p \le 2$, with $\frac{1}{p} = \frac{1}{2p} + \frac{1}{\infty} + \frac{1}{2p}$),
\[
  \|\iota_p(A)\|_{L^p(M)} \;=\; \bigl\|(h_\omega^{\frac{1}{2p}} E) A (E h_\omega^{\frac{1}{2p}})\bigr\|_{L^p(M)} \;\le\; \bigl\|E h_\omega^{1/p} E\bigr\|_{L^p(M)}.
\]
Because $p > 1$, the function $t \mapsto t^{1/p}$ on $[0, \infty)$ is both operator concave and operator monotone with $0^{1/p} = 0$. Letting $S_N := h_\omega e([0, N])$ be the bounded positive spectral truncations of $h_\omega$ in the crossed product $\mathcal{N} = M \rtimes_{\sigma^\omega} \mathbb{R}$ ($0 \le S_N \le h_\omega$), Hansen--Pedersen operator Jensen and L\"owner--Heinz operator monotonicity give
\[
  E S_N^{1/p} E \;\le\; (E S_N E)^{1/p} \;\le\; (E h_\omega E)^{1/p}
\]
in the positive measurable-operator order affiliated with $\mathcal{N}$. Letting $N \to \infty$ (where $E S_N^{1/p} E$ is monotone increasing) yields $0 \le X := E h_\omega^{1/p} E \le Y := (E h_\omega E)^{1/p}$ in $L^p(M)_+$; extending the contraction $Y^{1/2}\xi \mapsto X^{1/2}\xi$ by continuity and by zero on $(\operatorname{ran} Y^{1/2})^\perp$ yields a supported contraction $D$ (invariant under the dual action by equal homogeneity of $X, Y$, hence $D \in M$) with $X = Y^{1/2} D^* D Y^{1/2}$, and Haagerup H\"older gives $\|\iota_p(A)\|_{L^p(M)}^p \le \|X\|_{L^p(M)}^p \le \|Y\|_{L^p(M)}^p = \tr(E h_\omega E) = \omega(E)$.
Applying Ricard--Xu's noncommutative $2$-uniform convexity~\cite[Theorems~1, 2 and Corollary~4]{RicardXu2016} (extending~\cite[Theorem~1]{BallCarlenLieb1994} to arbitrary von Neumann algebras) directly to successive Boolean coordinate conditional expectations on $L^p(L^\infty(\{0,1\}^n) \bar{\otimes} M) \cong L^p(\{0,1\}^n; L^p(M))$ gives $\sum_u (p-1)^{|u|} \|\iota_p(\widehat{A}(u))\|_p^2 \le \alpha^{2/p}$. Monotonicity $\|\iota_1(T)\|_1 \le \|\iota_p(T)\|_p$ (by Haagerup H\"older against $h_\omega^{(1 - 1/p)/2}$), choosing $p - 1 = \ell / (2\ln(1/\alpha))$ when $\ell \le 2\ln(1/\alpha)$ (and $p = 2$ / Parseval otherwise), and Cauchy--Schwarz over $\binom{n}{\ell} \le n^\ell$ give the bound.

For~(2), pass to the GNS representation of $(M, \tau)$ so $\tau$ is a faithful tracial state on $M$, and let $a \in M_A$. By definition $\Phi_A(a) \in N_A := M_A' \cap M$. Moreover, for any $y, z \in N_A$, traciality of $\tau$ and $[a, N_A] = 0$ give
\[
  \tau\bigl(y \Phi_A(a) z\bigr) \;=\; \tau\bigl(z y \Phi_A(a)\bigr) \;=\; \tau(z y a) \;=\; \tau(a z y) \;=\; \tau(z a y) \;=\; \tau\bigl(z \Phi_A(a) y\bigr) \;=\; \tau\bigl(\Phi_A(a) y z\bigr).
\]
By faithfulness of $\tau$ on $N_A$, $\Phi_A(a)$ commutes with every $y \in N_A$. Since $\Phi_A(a) \in N_A \subseteq M_A'$ commutes with $M_A$, and $M_B \vee M_C \subseteq N_A$ so $\Phi_A(a)$ also commutes with $M_B$ and $M_C$, it commutes with all of $M = M_A \vee M_B \vee M_C$, i.e.\ $\Phi_A(a) \in Z(M)$ (and symmetrically $\Phi_B(b), \Phi_C(c) \in Z(M)$). Consequently $\tau(abc) = \tau(\Phi_A(a)bc) = \tau(\Phi_A(a)\Phi_B(b)c) = \tau(\Phi_A(a)\Phi_B(b)\Phi_C(c))$ factors through the unital completely positive maps $\Phi_\alpha|_{M_\alpha} : M_\alpha \to Z(M)$ into the single commutative von Neumann algebra $Z(M)$, hence is classical.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:povm-counterexample}]
Setting $E_i := N\widetilde{E}_i$, since $v_1 v_1^\top + v_3 v_3^\top = \mathrm{diag}(1 + \cos(2\alpha), 1 - \cos(2\alpha)) = \mathrm{diag}(1 - \frac{\sqrt{2}}{2}, 1 + \frac{\sqrt{2}}{2})$, adding $\sqrt{2}|0\rangle\langle 0|$ yields $E_1 + E_2 + E_3 = N I_2$, so $\{\widetilde{E}_1, \widetilde{E}_2, \widetilde{E}_3\}$ is an exact qubit POVM. Next, $|\langle + | v_1 \rangle|^2 = \frac{1}{2}(1 + \sin(2\alpha)) = \frac{N}{2}$ and $|\langle + | 0 \rangle|^2 = \frac{1}{2}$, so $\tau((\widetilde{E}_1 + \widetilde{E}_2) h_1) = \tau((\widetilde{E}_2 + \widetilde{E}_3) h_2) = \frac{2 + 3\sqrt{2}}{8N} = \frac{2\sqrt{2} - 1}{4}$ (using $J h_a J \Omega = h_a^\top \Omega = h_a \Omega$ as $h_a$ is real symmetric), giving $\mathrm{LHS} = (\sqrt{2} - \frac{1}{2})^2 = \frac{9 - 4\sqrt{2}}{4}$. On the right-hand side, only $(1, 3)$ and $(3, 1)$ fail to share an $S_a$, and $|\langle v_1 | v_3 \rangle|^2 = \cos^2(2\alpha) = \frac{1}{2}$, so $\mathrm{RHS} = 1 - 2\tau(\widetilde{E}_1 \widetilde{E}_3) = 1 - \frac{1}{2N^2} = 1 - (3 - 2\sqrt{2}) = 2(\sqrt{2} - 1)$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}